\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array,longtable,enumitem,microtype,xcolor,caption,needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,
 urlcolor=blue!45!black,bookmarksnumbered=true,pdfstartview=FitH]{hyperref}
\usepackage{bookmark}

\usepackage[electronic]{knowledge}
\knowledgeconfigure{notion}
\knowledgestyle{notion}{color=blue!45!black}
\knowledgestyle{intro notion}{emphasize,color=black}
\DeclareRobustCommand{\term}[2]{\kl[#1]{#2}}
\DeclareRobustCommand{\termdef}[2]{\AP\intro[#1]{#2}\label{notion:#1}}
\DeclareRobustCommand{\resultref}[2]{%
  \hyperref[#2]{\textcolor{blue!45!black}{#1~\ref*{#2}}}%
}
\knowledge{signature}{notion}
\knowledge{arity}{notion}
\knowledge{structure}{notion}
\knowledge{homomorphism}{notion}
\knowledge{template}{notion}
\knowledge{instance}{notion}
\knowledge{constraint}{notion}
\knowledge{scope}{notion}
\knowledge{local-solution}{notion}
\knowledge{assignment}{notion}
\knowledge{global-solution}{notion}
\knowledge{list}{notion}
\knowledge{list-bound}{notion}
\knowledge{decision-reduction}{notion}
\knowledge{logspace}{notion}
\knowledge{search-reduction}{notion}
\knowledge{decoder}{notion}
\knowledge{complete-graph}{notion}
\knowledge{minion}{notion}
\knowledge{operation}{notion}
\knowledge{coordinate-set}{notion}
\knowledge{coordinate-map}{notion}
\knowledge{minor}{notion}
\knowledge{surjective-minor}{notion}
\knowledge{function-minion}{notion}
\knowledge{power}{notion}
\knowledge{polymorphism}{notion}
\knowledge{polymorphism-minion}{notion}
\knowledge{projection}{notion}
\knowledge{projection-minion}{notion}
\knowledge{essential-coordinate}{notion}
\knowledge{dummy-coordinate}{notion}
\knowledge{minor-chain}{notion}
\knowledge{subchain}{notion}
\knowledge{face}{notion}
\knowledge{transport}{notion}
\knowledge{surjective-chain}{notion}
\knowledge{set-chain}{notion}
\knowledge{minion-homomorphism}{notion}
\knowledge{precomposition}{notion}
\knowledge{postcomposition}{notion}
\knowledge{exact-homomorphism}{notion}
\knowledge{d-homomorphism}{notion}
\knowledge{bk-homomorphism}{notion}
\knowledge{compatible-pair}{notion}
\knowledge{partial-assignment-system}{notion}
\knowledge{variable-set-graph}{notion}
\knowledge{edge-coloring}{notion}
\knowledge{edge-pivot}{notion}
\knowledge{rank-question}{notion}
\knowledge{injective-list-solution}{notion}
\knowledge{m-solution}{notion}
\knowledge{coordinate-marks}{notion}
\knowledge{injective-minion-homomorphism}{notion}
\knowledge{injective-exact-homomorphism}{notion}
\knowledge{injective-d-homomorphism}{notion}
\knowledge{injective-bk}{notion}
\knowledge{injective-variant}{notion}
\knowledge{injective-chain}{notion}
\knowledge{injective-chain-homomorphism}{notion}
\knowledge{injective-chain-consistency}{notion}
\knowledge{injective-babypcp}{notion}
\knowledge{unate-operation}{notion}
\knowledge{increasing-operation}{notion}
\knowledge{linear-threshold-operation}{notion}
\knowledge{symmetric-threshold}{notion}
\knowledge{block-symmetric-operation}{notion}
\knowledge{direction-certificate}{notion}
\knowledge{substitute}{notion}
\knowledge{injective-layered-choice}{notion}
\knowledge{consistency-pruning}{notion}
\knowledge{consistency-reduction}{notion}
\knowledge{minion-level}{notion}
\knowledge{chain-homomorphism}{notion}
\knowledge{face-list-intersection}{notion}
\knowledge{chain-condition}{notion}
\knowledge{chain-consistency}{notion}
\knowledge{chain-list}{notion}
\knowledge{unpruned-construction}{notion}
\knowledge{separated-subsets}{notion}
\knowledge{matching-faces}{notion}
\knowledge{selected-face}{notion}
\knowledge{face-occurrence}{notion}
\knowledge{coordinate-projection}{notion}
\knowledge{gadget-reduction}{notion}
\knowledge{union-composition}{notion}
\knowledge{self-dual-function}{notion}
\knowledge{threshold-minion}{notion}
\knowledge{datalog-program}{notion}
\knowledge{datalog-interpretation}{notion}
\knowledge{datalog-unions}{notion}
\knowledge{sort}{notion}
\knowledge{surjective-minor-homomorphism}{notion}
\knowledge{support-construction}{notion}
\knowledge{support}{notion}
\knowledge{surjective-chain-condition}{notion}
\knowledge{arc-consistency}{notion}
\knowledge{surjective-bk}{notion}
\knowledge{surjective-chain-homomorphism}{notion}
\knowledge{approximate-coloring}{notion}
\knowledge{list-assignment}{notion}
\knowledge{tight-cycle}{notion}
\knowledge{coloring-template}{notion}
\knowledge{grid-order}{notion}
\knowledge{row-depth}{notion}
\knowledge{nearby-color-predictor}{notion}
\knowledge{prediction-witness}{notion}
\knowledge{parameter-star}{notion}
\knowledge{star-arm}{notion}
\knowledge{star-product-cell}{notion}
\knowledge{arm-completion}{notion}
\knowledge{rotation-equivariance}{notion}
\knowledge{path-box}{notion}
\knowledge{vertex-opening}{notion}
\knowledge{pivotal-coordinate}{notion}

\setlist{itemsep=2pt,topsep=4pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem*{basicdefinition}{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\M}{\mathscr M}
\newcommand{\N}{\mathscr N}
\newcommand{\PP}{\mathscr P}
\DeclareMathAlphabet{\minioncal}{U}{dutchcal}{m}{n}
\newcommand{\LipMin}{\minioncal{Lipshitz}}
\newcommand{\HH}{\mathscr H}
\newcommand{\QQ}{\mathscr Q}
\newcommand{\Pol}{\operatorname{Pol}}
\newcommand{\PCSP}{\operatorname{PCSP}}
\newcommand{\CSP}{\operatorname{CSP}}
\newcommand{\BK}{\operatorname{BK}}
\newcommand{\Ch}{\operatorname{Ch}}
\newcommand{\ICh}{\Ch^{\mathrm{inj}}}
\newcommand{\sBK}{\BK^{\mathrm{surj}}}
\newcommand{\sCh}{\Ch^{\mathrm{surj}}}

\newcommand{\Hom}{\operatorname{Hom}}

\newenvironment{contributors}
  {\abstract}
  {\endabstract}

\newenvironment{aidisclosure}
  {\abstract}
  {\endabstract}

  \newenvironment{parallelwork}
  {\abstract}
  {\endabstract}

\title{Approximate Coloring Is a Promise CSP}
\author{}
\date{}

\hypersetup{
 pdftitle={Approximate Coloring Is a Promise CSP},
 pdfauthor={}
}

\newcommand{\NAE}{\operatorname{NAE}}
\newcommand{\CYCLE}{\operatorname{CYCLE}}

\newcommand{\LO}{\operatorname{LO}}
\newcommand{\cyc}[1]{\vec C_{#1}}
\newcommand{\al}{\operatorname{al}}
\newcommand{\reach}{\rightsquigarrow}
\newcommand{\Z}{\mathbb Z}
\begin{document}
\maketitle

\begin{abstract}
\noindent The contribution contains:
\begin{enumerate}[leftmargin=*,topsep=.4\baselineskip,itemsep=.25\baselineskip,parsep=0pt]
\item A direct reduction from 3-SAT to approximate coloring without
using the PCP theorem. For each fixed $n\geq3$, the task is to find an
$n$-coloring of a graph promised to be $3$-colorable.
\item A new notion of minion homomorphism that explains this reduction. The
polymorphism minions of 3-SAT and approximate coloring admit such maps
in both directions. Soundness follows from an extension of the
Barto--Kozik baby PCP theorem.
\item A combination of existing and new reductions that prove a dichotomy for
promise CSPs on pairs of finite digraphs without sources or sinks.
\item An unconditional dichotomy for finite Boolean promise CSPs
whose polymorphisms are unate. The tractable cases admit block-symmetric
polymorphisms on two arbitrarily large blocks. The hardness proof uses
an injective extension of the new baby PCP theorem.
\item NP-hardness for seven families of promise CSPs studied in
the literature.
\end{enumerate}
\end{abstract}

\begin{contributors}
\noindent Joshua Brakensiek (UC Berkeley), Venkatesan Guruswami (UC Berkeley), Marcin Kozik (Jagiellonian University), and Xuandi Ren (UC Berkeley)
\end{contributors}

\begin{aidisclosure}
\noindent The vast majority of the proofs in this paper were devised by
ChatGPT-6 Astra or in close collaboration with it. We carefully (and painfully)
simplified and verified some of these proofs before presenting them here.
We verified others without simplifying them. Some still await both verification
and simplification. Future versions of this paper will clarify the presentation.
\end{aidisclosure}

\begin{parallelwork}
\noindent In parallel work, Yuwen
Zhou~\cite[Corollary~1.2]{zhou-circle} proved that for every fixed odd cycle $C$
and fixed $0<\delta<1/3$, it is NP-hard to distinguish graphs mapping to $C$
from graphs with independence ratio below $\delta$.
\end{parallelwork}
\section*{Introduction}
For a fixed integer $n\geq3$, \termdef{approximate-coloring}{approximate graph coloring}
asks for an $n$-coloring of a graph promised to be $3$-colorable.
We give a direct \term{logspace}{LOGSPACE} reduction from 3-SAT to this
problem, together with a \term{logspace}{LOGSPACE}
\term{decoder}{search decoder}. Thus a satisfying assignment produces
a $3$-coloring of the output graph, and any $n$-coloring of that graph
can be decoded into a satisfying assignment. The parameters of the
reduction depend on $n$, which remains fixed.

Fei, Minzer and Wang proved NP-hardness of this decision problem for
every fixed $n\ge3$~\cite[Corollary~1.7]{fmw}.
The starting point is the coordinate-\term{list}{list} argument in
OpenAI's proof of hardness for finding large independent sets in
three-colorable graphs~\cite{paper}. We seek an algebraic condition
that captures the part of that argument needed for coloring and
supplies a general reduction theorem for promise
\term{constraint}{constraint} satisfaction problems.
The conclusion here is the reduction to $\PCSP(K_3,K_n)$; we do not
recover the stronger independent-set density conclusion of~\cite{paper}.
Brakensiek and Guruswami conjectured decision hardness for every pair
of finite loopless undirected graphs $G\to H$ with $G$ nonbipartite%
~\cite[Conjecture~1.2]{bg-pcsp}.

A \term{chain-homomorphism}{chain homomorphism} assigns a bounded list of
operations to each short \term{minor-chain}{minor chain}. On a chain with one
more position, the lists of its \term{face}{faces} have a common value after
\term{transport}{transport} to the last coordinate set. The graph-coloring
application satisfies this condition on every chain. For Boolean
applications we also assign bounded \term{coordinate-marks}{coordinate marks}
to each operation. We require the same intersection on every
\term{injective-chain}{injective chain}, where successive maps preserve
distinctness on all marks accumulated so far. This gives an
\term{injective-chain-homomorphism}{injective chain homomorphism}.

The reduction evaluates the face lists on local solutions. Its soundness
requires a global solution even when some restrictions identify marked
local assignments. Two distinct assignments can be kept distinct by
retaining one variable on which they differ. The difficulty is that the
upper scope determines these variables, whereas the lower tests must
already fit inside that scope. At each lower level of our
\term{injective-babypcp}{injective baby PCP theorem}, an
\term{edge-coloring}{edge-coloring} records which lists of tuples agree
on a small set of variables. If one level has no \term{edge-pivot}{pivot},
ordinary baby PCP recovers a solution on that level. Otherwise we fix
one \term{edge-pivot}{pivot} per level. Sampling the prospective lower
scopes in advance lets us retain the variables needed for injectivity
while avoiding all earlier lists. When lists depend on whole subchains,
the same matrix argument is applied at the splits of a binary tree.
Ramsey's theorem then forces a pair of matching faces. The instance map uses \term{logspace}{logspace}. Reconstruction
is polynomial-time in general and uses logspace in the ordinary case.

Our hardness source pairs a \term{tight-cycle}{tight cycle} with the relation of
nonconstant $p$-tuples of colors. The continuous proof represents each
\term{polymorphism}{polymorphism} by an equivariant Lipschitz map from a
power of the circle to a sphere. For graphs, taking a minor changes a
value by at most a right angle. For odd primes, it preserves the
minimizing phases in each color column. These conditions keep the
convex hull of the row values on a common input away from zero.

To choose a \term{chain-list}{face list}, turn one terminal coordinate by
$1/p$ and measure the mean change in the row values. Only boundedly many
coordinates have appreciable effect. If the face lists had empty intersection,
assign every terminal coordinate to a face missing it. The cyclic
Borsuk--Ulam argument forces one such block to have appreciable effect,
and a Lipschitz estimate then finds a selected coordinate in that block.
The combinatorial proof works directly with a finite clock and uses cyclic
covering to force a color on every rotation of a cell.

The source maps to a cyclic relation exactly when the corresponding
modular equations on ordered faces are inconsistent. For graphs these
are the bipartiteness equations. This gives the approximate graph-coloring
dichotomy, the smooth-digraph dichotomy through auxiliary constructions,
and seven hypergraph-coloring applications. In each hypergraph application,
a short periodic word supplies the required tight-cycle homomorphism.
For Boolean templates whose polymorphisms are
\term{unate-operation}{unate}, the tractable case has
\term{block-symmetric-operation}{block-symmetric polymorphisms} on blocks of
sizes $t,t+1$ for every $t$. A missing width gives a bounded
\term{direction-certificate}{direction certificate} at every polymorphism.
An \term{injective-chain}{injective chain} transports these certificates
and allows the increasing operations to supply the tight-cycle obstruction.
This gives a PCP-free hardness proof covering both monotone polymorphisms
and signed linear thresholds.

Section~\ref{sec:reductions} places the algebraic condition among
existing reduction criteria and proves the reduction theorem in
Section~\ref{sec:chain}. Section~\ref{sec:coloring} states the tight-cycle
source, proves the sandwich characterization, and derives the applications.
Appendix~\ref{app:tight-cycle} proves the source theorem. The following
appendices contain the auxiliary hypergraph results, the smooth-digraph constructions,
and the comparison, composition, and separation results.
\section*{Preliminaries}
We write $[m]=\{1,\ldots,m\}$ and $\mathcal P_k(X)=\{U\subseteq X:|U|=k\}$.
A \termdef{signature}{relational signature} is a collection of relation symbols, each with
a specified \termdef{arity}{arity} (number of arguments). All \term{signature}{relational signatures} in
this paper are finite, and all relation symbols have positive \term{arity}{arity}. Unless stated otherwise, domains are
finite and nonempty.

For a tuple $x$ indexed by $I$ and $J\subseteq I$, write $x|_J$ for
restriction to $J$. For a set $S$ of such tuples, its
\termdef{coordinate-projection}{coordinate projection} onto $J$ is
$S|_J=\{x|_J:x\in S\}$.

\begin{basicdefinition}[\term{structure}{Relational structures} and promise problems]
A \termdef{structure}{relational structure} $\mathbf A$ consists of a set $A$ and a relation
$R^{\mathbf A}\subseteq A^r$ for each $r$-ary relation symbol $R$.
A \termdef{homomorphism}{homomorphism} $u:\mathbf A\to\mathbf B$ is a map $u:A\to B$ that sends
every tuple in $R^{\mathbf A}$ to a tuple in $R^{\mathbf B}$, for every
$R$. We write $\mathbf A\to\mathbf B$ when such a map exists.

A \termdef{template}{promise template} is a pair $(\mathbf A,\mathbf B)$ of \term{structure}{relational structures}
in the same \term{signature}{relational signature} with $\mathbf A\to\mathbf B$.
An input to $\PCSP(\mathbf A,\mathbf B)$ is a finite
\term{structure}{relational structure} $\mathbf X$ in the same
\term{signature}{signature}, represented by its domain and lists of relation
tuples; the template is fixed. The decision problem asks one to distinguish
$\mathbf X\to\mathbf A$ from $\mathbf X\not\to\mathbf B$, with no
requirement on inputs satisfying neither condition.
The search problem asks for a \term{homomorphism}{homomorphism}
$\mathbf X\to\mathbf B$ under the promise $\mathbf X\to\mathbf A$.
We write $\CSP(\mathbf A)=\PCSP(\mathbf A,\mathbf A)$.
\end{basicdefinition}

We identify an input \term{structure}{relational structure} with a \termdef{instance}{instance}:
its elements are variables, and a tuple in one of its relations is a
\termdef{constraint}{constraint}. The \termdef{scope}{constraint scope} of a \term{constraint}{constraint} is the set of variables occurring
in its tuple. For an \term{instance}{instance} $\Phi$ over a value set $B$, an
\termdef{assignment}{assignment} on $U$ is a map $U\to B$.
It is a \termdef{local-solution}{local solution} if it satisfies every
\term{constraint}{constraint} whose \term{scope}{constraint scope} is
contained in $U$; a \termdef{global-solution}{global solution} is a solution
on all variables. In particular, a \term{local-solution}{local $\mathbf A$-solution}
on $U\subseteq X$ is a \term{homomorphism}{homomorphism}
$\mathbf X[U]\to\mathbf A$, where the induced
\term{structure}{relational structure} $\mathbf X[U]$ retains exactly
the relation tuples contained in $U$.
A \termdef{list}{list} is a finite set of candidate \term{operation}{operations} or \term{assignment}{assignments}; it is
unordered, and its \termdef{list-bound}{list bound} is an upper bound on its cardinality.
A \termdef{list-assignment}{list assignment} is a rule assigning a \term{list}{list} to each \term{operation}{operation} or \term{minor-chain}{minor chain}
in its domain. When enumerating a \term{list}{list}, we specify any repeated entries
or extra padding symbols explicitly.
A polynomial-time \termdef{decision-reduction}{decision reduction} from
$\PCSP(\mathbf A,\mathbf B)$ to $\PCSP(\mathbf C,\mathbf D)$ is a
polynomial-time map $T$ on \term{instance}{instances} such that
\[
 \mathbf X\to\mathbf A\ \Longrightarrow\ T(\mathbf X)\to\mathbf C,
 \qquad
 T(\mathbf X)\to\mathbf D\ \Longrightarrow\ \mathbf X\to\mathbf B.
\]
A \termdef{logspace}{LOGSPACE} \term{decision-reduction}{decision reduction} is such an \term{instance}{instance} map computable by a
deterministic \term{logspace}{logspace} transducer: on an input of length $N$, its work
tapes use $O(\log N)$ workspace, with read-only input and write-only output.
A \termdef{search-reduction}{search reduction} additionally
provides a polynomial-time procedure
that constructs $\mathbf X\to\mathbf B$ from a given
$T(\mathbf X)\to\mathbf D$. This procedure is the \termdef{decoder}{search decoder}.
The \termdef{complete-graph}{complete graph} $K_c$ has vertex set $[c]$ and edge relation
$\{(i,j):i\ne j\}$. Thus a \term{homomorphism}{homomorphism} to $K_c$ is a proper $c$-coloring.

\begin{basicdefinition}[\term{minion}{Minions}]
A \termdef{minion}{minion} $\M$ consists of sets $\M(I)$, indexed by finite
nonempty sets $I$ and not all empty, together with maps $f\mapsto f^\pi$ from $\M(I)$ to $\M(J)$
for every map $\pi:I\to J$, satisfying
\[
 f^{\mathrm{id}_I}=f,\qquad (f^\pi)^\rho=f^{\rho\circ\pi}.
\]
An element of $\M(I)$ is called an $I$-ary \termdef{operation}{operation}. Its \termdef{coordinate-set}{coordinate
set} is $I$, its \term{arity}{arity} is $|I|$, and a map $\pi:I\to J$ is a \termdef{coordinate-map}{coordinate
map}. The \term{operation}{operation} $f^\pi$ is its \termdef{minor}{minor} along $\pi$. A \termdef{surjective-minor}{surjective minor}
is one whose \term{coordinate-map}{coordinate map} is surjective.

For functions $f:A^I\to B$, the \term{minor}{minor} is defined by
$f^\pi(x)=f(x\circ\pi)$ for $x\in A^J$.
A \termdef{function-minion}{function minion} is a nonempty family of such functions closed under
all \term{minor}{minors}. Its \term{operation}{operations} are not required to be closed under
composition.
\end{basicdefinition}

The \termdef{power}{power} $\mathbf A^I$ has domain $A^I$ and coordinatewise relations.
A \termdef{polymorphism}{polymorphism} of $(\mathbf A,\mathbf B)$ with \term{coordinate-set}{coordinate set} $I$
is a \term{homomorphism}{homomorphism} $\mathbf A^I\to\mathbf B$. The \termdef{polymorphism-minion}{polymorphism minion}
of a \term{template}{promise template} is
\[
 \Pol(\mathbf A,\mathbf B)(I)
   =\{f:\mathbf A^I\to\mathbf B:f\text{ is a \term{homomorphism}{homomorphism}}\}.
\]
We abbreviate $\Pol(\mathbf A,\mathbf A)$ to $\Pol(\mathbf A)$.
A \termdef{projection}{projection} is the function $e_i(x)=x_i$. The \termdef{projection-minion}{projection minion}
$\PP$ has one element $e_i$ for each $i\in I$,
with $e_i^\pi=e_{\pi(i)}$; it may be realized by coordinate \term{projection}{projections}
on $\{0,1\}$. Accordingly, a subset of $\PP(I)$ will also be regarded
as a subset of $I$.

For a function $f:A^I\to B$, $i\in I$ is an \termdef{essential-coordinate}{essential coordinate} if
there are two inputs differing only at $i$ on which $f$ has different
values. A coordinate that is not an \term{essential-coordinate}{essential coordinate} is a \termdef{dummy-coordinate}{dummy coordinate}.
The \term{minor}{minors} of a family of functions form the \term{minion}{minion}
generated by that family.

\begin{basicdefinition}[\term{minor-chain}{Minor chains} and \term{transport}{transport}]
A \termdef{minor-chain}{minor chain} of length $r$ is a sequence
\[
 C=(f_0\xrightarrow{\pi_{01}}f_1
          \xrightarrow{\pi_{12}}\cdots
          \xrightarrow{\pi_{r-1,r}}f_r),
 \qquad f_i\in\M(I_i),
\]
where $f_{i+1}=f_i^{\pi_{i,i+1}}$.
For $i<j$ let $\pi_{ij}$ be the composite of the intervening maps,
and put $\pi_{ii}=\mathrm{id}_{I_i}$. Repetitions and identity maps
are allowed; repeated \term{operation}{operations} still occupy distinct positions.
A \termdef{subchain}{subchain} retains a specified set of positions,
together with their \term{operation}{operations} and the corresponding
composite maps. A \term{minor-chain}{minor chain} with $h$ \term{operation}{operations} has $h$ positions
and $h-1$ arrows. A \termdef{face}{face} is a \term{subchain}{subchain} obtained by deleting one
position. More generally, an $h$-\term{face}{face} retains exactly $h$ positions.
We also write $E\subseteq C$ for a selection of positions in a
\term{minor-chain}{minor chain} and the resulting \term{subchain}{subchain};
then $\min E$ and $\max E$ refer to position indices.
For a set, an $h$-\term{face}{face} likewise means an $h$-element subset.

For $L\subseteq\N(I)$ put $L^\pi=\{g^\pi:g\in L\}$.
If a \term{subchain}{subchain} $F$ of $C$ ends at position $j$ and
$L\subseteq\N(I_j)$, its \termdef{transport}{transport} to the end of $C$ is
$L\downarrow_C=L^{\pi_{jr}}$.
A \termdef{surjective-chain}{surjective minor chain} is a \term{minor-chain}{minor chain} in which all \term{coordinate-map}{coordinate maps} are surjections.
A \termdef{set-chain}{set chain} is a sequence of distinct sets ordered by strict inclusion;
we order its sets from largest to smallest. \term{subchain}{Subchains} and \term{face}{faces} of \term{set-chain}{set chains} are
defined by retaining or deleting positions in the same way.
\end{basicdefinition}

\begin{basicdefinition}[\term{injective-chain}{Injective chains}]\label{def:injective-chain}\label{def:injective-variant}
Given a sequence $I_0\to\cdots\to I_r$ of coordinate sets and maps,
with specified subsets $S_i\subseteq I_i$, call it an
\termdef{injective-chain}{injective chain} for these subsets if, for each $i<r$,
the next map $\pi_{i,i+1}$ is injective on
\[
                \bigcup_{j=0}^{i}\pi_{ji}(S_j).
\]
Thus coordinates from different rows that are distinct at position $i$
must also stay distinct at position $i+1$. Every subchain is injective
for its retained subsets: their images belong to the tested union at
every intervening position.

For a minion, a choice of \termdef{coordinate-marks}{coordinate marks}
assigns a set $S(f)\subseteq I$ to each $f\in\M(I)$, of size at most
one fixed constant and possibly empty. On a minor chain use $S_i=S(f_i)$.
The \termdef{injective-variant}{injective variant} of a minor-preservation
condition asks for one choice of \term{coordinate-marks}{coordinate marks}
and tests the same condition on all \term{injective-chain}{injective chains}.
For a single arrow $f\xrightarrow{\pi}g$ this means testing precisely the
maps $\pi$ injective on $S(f)$. Empty marks recover the test on all chains.
One may independently require each coordinate map to be surjective onto
its full codomain.
\end{basicdefinition}

All bounds on \term{list}{list} size, lengths of \term{minor-chain}{minor chains} and \term{set-chain}{set chains}, and the sizes of local variable sets are constants
independent of \term{arity}{arity} and \term{instance}{instance} size. In statements about reductions
we use the notation
\begin{equation}\label{eq:direction}
 \M=\Pol(\mathbf C,\mathbf D),\qquad
 \N=\Pol(\mathbf A,\mathbf B),\qquad
 \PCSP(\mathbf A,\mathbf B)\longrightarrow\PCSP(\mathbf C,\mathbf D).
\end{equation}
We assume that the target problem has a NO \term{instance}{instance}, that is, some
finite \term{structure}{relational structure} has no \term{homomorphism}{homomorphism} to $\mathbf D$.
Statements involving arbitrary \term{minion}{minions} do not implicitly assert that
those \term{minion}{minions} are \term{polymorphism-minion}{polymorphism minions} of finite \term{template}{promise templates}.

\clearpage
{\small\tableofcontents}
\clearpage
\section{Algebraic reductions and the \term{chain-condition}{chain condition}}
\label{sec:reductions}
In this section we prove the reduction theorem for
\term{injective-chain-homomorphism}{injective chain homomorphisms} between finite
promise templates. Its combinatorial input reconstructs a solution from
bounded lists of partial assignments even when restrictions may
identify selected local assignments and only the
\term{injective-chain}{injective chains} are tested.

\begin{center}
\begin{tikzpicture}[
  x=1cm,y=1cm,>=Latex,
  entry/.style={inner sep=3pt,minimum width=1.15cm,minimum height=.62cm},
  result/.style={entry,draw=teal!60!black,fill=teal!7,rounded corners=2pt},
  flow/.style={->,semithick,draw=black!65},
  group/.style={font=\small\bfseries,align=center}]
\node[group] (any) at (5.0,1.75) {Arbitrary coordinate maps};
\node[group] (onto) at (10.4,1.75) {Surjective coordinate maps};
\draw[flow] (any) -- (onto);
\foreach \x/\txt in {3.8/All chains,6.2/Injective chains,9.2/All chains,11.6/Injective chains}
  \node[font=\footnotesize] at (\x,1.10) {\txt};
\newcommand{\criterionrow}[7]{%
  \node[anchor=east,font=\small] at (2.65,-#1) {\term{#2}{#3}};
  \ifnum#1=4 \tikzset{cell/.style={result}}\else\tikzset{cell/.style={entry}}\fi
  \node[cell] (a#1) at (3.8,-#1) {\term{#2}{$#4$}};
  \node[cell] (b#1) at (6.2,-#1) {\term{#5}{$#4^{\mathrm{inj}}$}};
  \node[cell] (c#1) at (9.2,-#1) {\hyperref[#6]{$#4^{\mathrm{surj}}$}};
  \node[cell] (d#1) at (11.6,-#1) {\hyperref[#7]{$#4^{\mathrm{surj,inj}}$}};
  \draw[flow] (a#1) -- (b#1);
  \draw[flow] (c#1) -- (d#1);}
\criterionrow{0}{minion-homomorphism}{Minion homomorphism}{\Hom}{injective-minion-homomorphism}{sec:arc}{sec:surj-chain}
\criterionrow{1}{exact-homomorphism}{Exact set-valued}{\operatorname{Ex}_d}{injective-exact-homomorphism}{sec:surj-chain}{sec:surj-chain}
\criterionrow{2}{d-homomorphism}{$d$-homomorphism}{\BK_{d,1}}{injective-d-homomorphism}{sec:surj-bk}{sec:surj-chain}
\criterionrow{3}{bk-homomorphism}{Barto--Kozik}{\BK_{d,r}}{injective-bk}{sec:surj-bk}{sec:surj-chain}
\criterionrow{4}{chain-homomorphism}{Chain homomorphism}{\Ch_{h,d}}{injective-chain-homomorphism}{sec:surj-chain}{sec:surj-chain}
\foreach \i/\j in {0/1,1/2,2/3,3/4}
  \foreach \col in {a,b,c,d}
     \draw[flow] (\col\i) -- (\col\j);
\node[result] (cr) at (10.4,-5.10)
   {\term{consistency-reduction}{Consistency reduction}};
\draw[flow] (d4) -- (cr);
\end{tikzpicture}
\end{center}

Each entry asserts existence from $\M$ to $\N$ for some finite parameters,
in the reduction direction~\eqref{eq:direction}. Here $\operatorname{Ex}_d$
denotes an \term{exact-homomorphism}{exact $d$-set-valued homomorphism}.
Each downward arrow weakens the condition on the lists. Within each panel
the horizontal arrows allow bounded \term{coordinate-marks}{coordinate marks};
the arrow between panel headings restricts every corresponding test to
surjective maps. These restrictions are independent. The final arrow is
\resultref{Theorem}{thm:surj-minion-reduction}.

The first three downward implications in the all-chains column for
arbitrary maps are strict (\resultref{Examples}{ex:meet-two},
\ref{ex:maj}, and~\ref{ex:quorum}). For minion homomorphisms, restriction
to surjections can also be strict (\resultref{Example}{ex:surj-not-ordinary}).
At the Barto--Kozik row, the \term{threshold-minion}{minion $\mathrm{ST}$} separates the test
on all chains from its injective variant
(\resultref{Example}{ex:st}). Even the bottom-right condition is
strictly stronger than a consistency reduction for finite templates
(\resultref{Example}{ex:consistency-separation}).

Ordinary minion homomorphisms characterize \term{gadget-reduction}{gadget reductions}
(Section~\ref{sec:ordinary}), surjective-minor homomorphisms characterize
the \term{arc-consistency}{arc-consistency construction}
(\resultref{Theorem}{thm:arc}), and consistency reductions characterize
\term{datalog-unions}{Datalog-with-unions reductions}
(\resultref{Theorem}{thm:consistency-characterization}).

\subsection{\term{minion-homomorphism}{Minion homomorphisms} and \term{gadget-reduction}{gadget reductions}}\label{sec:ordinary}
\term{minion-homomorphism}{Minion homomorphisms} are the \term{minor}{minor}-preserving maps used by Barto,
Bul\'in, Krokhin, and Opr\v{s}al~\cite{bbko} to characterize \term{gadget-reduction}{gadget
reductions} between finite \term{template}{promise templates}.

\begin{definition}[\term{minion-homomorphism}{Minion homomorphism}]\label{def:ordinary}
A \termdef{minion-homomorphism}{minion homomorphism} $\xi:\M\to\N$ is a family of maps
$\xi_I:\M(I)\to\N(I)$ satisfying
\[
 \xi_J(f^\pi)=\xi_I(f)^\pi
 \qquad(f\in\M(I),\ \pi:I\to J).
\]
An \termdef{injective-minion-homomorphism}{injective minion homomorphism}
chooses bounded \term{coordinate-marks}{coordinate marks} and requires this equality
whenever $\pi$ is injective on the marks of $f$.
We usually omit the coordinate-set subscripts. We write $\Hom(\M,\N)$
for the assertion that a \term{minion-homomorphism}{minion homomorphism} exists.
\end{definition}

\termdef{precomposition}{Precomposition} of a \term{list-assignment}{list assignment} $\Xi:\M\to\N$ by a \term{minion-homomorphism}{minion
homomorphism} $\alpha:\mathscr L\to\M$ means applying $\Xi$ to
the images under $\alpha$ of its inputs. \termdef{postcomposition}{Postcomposition} by a \term{minion-homomorphism}{minion
homomorphism} $\beta:\N\to\mathscr Q$ means applying $\beta$ to
every output \term{operation}{operation}. Ordinary function composition
preserves the defining equality and has the identity maps as units.
A map to $\PP$ selects one coordinate of each \term{operation}{operation}
compatibly with every minor.

A \termdef{gadget-reduction}{gadget reduction} replaces each variable by
a copy of a fixed finite structure with a distinguished tuple. Each
relation has a fixed finite gadget with one distinguished tuple per
argument. For every input constraint, glue a fresh copy of its gadget
to the corresponding variable copies along these tuples. For the
finite templates in~\eqref{eq:direction}, such a reduction exists
exactly when $\Hom(\M,\N)$ holds~\cite[Theorem~4.12]{bbko}.

\subsection{\term{consistency-reduction}{Consistency reductions}}\label{sec:consistency}
Dalmau and Opr\v{s}al~\cite{do} introduced
\term{consistency-reduction}{consistency reductions} by pruning
\term{local-solution}{local solutions} and gluing the corresponding
\term{power}{powers}. Barto, Hadek, and Zhuk~\cite{bhz} characterize
when this construction is sound by a
\term{minion-homomorphism}{minion homomorphism}.

\begin{definition}[$k$-consistency construction]\label{def:consistency}
Fix $k\geq1$ and an input \term{structure}{relational structure} $\mathbf X$ with domain $V$.
For each $U\subseteq V$ of size at most $k$, initially put
$F_U=\Hom(\mathbf X[U],\mathbf A)$, the set of all
\term{local-solution}{local $\mathbf A$-solutions} on $U$.
\termdef{consistency-pruning}{Consistency pruning} means repeatedly deleting
an \term{assignment}{assignment} if one of its restrictions is absent from a smaller
family, or if it has no extension in a larger family under consideration.
The process stops at the largest subfamilies satisfying
\begin{equation}\label{eq:onto}
 \{s|_W:s\in F_U\}=F_W
 \qquad(W\subseteq U,\ |U|\leq k).
\end{equation}
Let $\rho_{UW}:F_U\to F_W$ be restriction.
Take the disjoint union of the \term{power}{powers} $\mathbf C^{F_U}$ and identify
$x\in C^{F_W}$ with $x\circ\rho_{UW}\in C^{F_U}$ for every such
inclusion. Relations on the quotient are the images of the relations
on these \term{power}{powers}. Empty families are allowed:
$\mathbf C^\varnothing$ is the one-element \term{structure}{structure}
with every relation full. Denote the quotient by $T_k(\mathbf X)$.

We say that a \termdef{consistency-reduction}{consistency reduction} exists in~\eqref{eq:direction}
if $T_k$ is a \term{decision-reduction}{decision reduction} for some fixed $k$.
\end{definition}

For fixed templates and $k$, the construction is polynomial-time
computable and satisfies
$\mathbf X\to\mathbf A\Longrightarrow T_k(\mathbf X)\to\mathbf C$
(\resultref{Proposition}{prop:consistency-completeness}).
Thus the condition required for a reduction is soundness:
\begin{equation}\label{eq:consistency-soundness}
 T_k(\mathbf X)\to\mathbf D
 \quad\Longrightarrow\quad
 \mathbf X\to\mathbf B
 \qquad\text{for every input }\mathbf X.
\end{equation}
The algebraic characterization uses the
\term{support-construction}{support construction} $\omega(\M)$
of~\eqref{eq:omega} and the
\term{minion-level}{level construction} $\mathrm{lvl}_{\ell}$
recalled in \resultref{Definition}{def:minion-level}.

\begin{theorem}[Barto--Hadek--Zhuk]\label{thm:consistency-algebraic}
For the finite templates in~\eqref{eq:direction}, a
\term{consistency-reduction}{consistency reduction} exists if and only if
\[
 \Hom\bigl(\mathrm{lvl}_{\ell}(\omega(\M)),\N\bigr)
 \qquad\text{for some }\ell\geq1.
\]
\end{theorem}
This is~\cite[Theorem~6.14]{bhz}. Their formulation uses saturated
powers; \cite[Theorem~6.7]{bhz} compares these with families of
\term{local-solution}{local solutions}. The comparison may change the
level, so the $k$ in $T_k$ and the $\ell$ in the theorem need not agree.

All the algebraic conditions in the diagram imply a
\term{consistency-reduction}{consistency reduction} for finite templates.
Pruning makes the restriction maps surjective; \resultref{Theorem}{thm:surj-minion-reduction}
applies the injective chain argument to those maps. With arbitrary maps,
the instance construction also works without pruning and uses
\term{logspace}{logspace} (\resultref{Theorem}{thm:minion-reduction}).
Consistency reductions compose by the Datalog characterization in
\resultref{Theorem}{thm:consistency-characterization}.

\begin{example}[Arc-digraph construction]\label{ex:arc-digraph}
For a digraph $\mathbf X$, its arc digraph $\delta\mathbf X$ has
vertices $E^{\mathbf X}$ and arcs
\[
 (x,y)\longrightarrow(y,z)
 \qquad\text{whenever }(x,y),(y,z)\in E^{\mathbf X}.
\]
An edgeless input can be sent to the one-vertex edgeless graph.
Put $b(t)=\binom{t}{\lfloor t/2\rfloor}$. For a symmetric digraph
$\mathbf X$ and $t\geq2$,
\[
 \delta\mathbf X\to K_t
 \quad\Longleftrightarrow\quad
 \mathbf X\to K_{b(t)}
\]
by~\cite[Lemma~4.15]{kowz}. Consequently, for $2\leq c\leq d$, the
arc-digraph construction gives a reduction
\[
 \PCSP(K_{b(c)},K_{b(d)})
 \longrightarrow
 \PCSP(K_c,K_d).
\]
This is the specialization
$(\mathbf A,\mathbf B,\mathbf C,\mathbf D)
 =(K_{b(c)},K_{b(d)},K_c,K_d)$ of~\eqref{eq:direction}.
For example, $c=4$ and $d=5$ give
$\PCSP(K_6,K_{10})\to\PCSP(K_4,K_5)$.
An arbitrary input relation may first be made symmetric by adding
every reversed edge; this preserves its
\term{homomorphism}{homomorphisms} to every $K_t$.

To see why this is covered by
\term{consistency-reduction}{consistency reductions}, express the
arc construction by the rules
\[
 V'(x,y)\leftarrow E(x,y),\qquad
 E'(x,y,y,z)\leftarrow E(x,y)\wedge E(y,z).
\]
These rules, together with symmetrization, form a
\term{datalog-interpretation}{Datalog interpretation}.
To enforce nonempty output domains, add an isolated copy of the input
domain as a second \term{sort}{sort} and take the disjoint union of the
two sorts. This preserves the existence of a homomorphism to each
nonempty \term{complete-graph}{complete graph} and gives a
\term{datalog-unions}{Datalog-with-unions reduction}.
The logical characterization therefore gives a
\term{consistency-reduction}{consistency reduction} between the same
templates. This is the line-digraph example
of~\cite[Examples~3.4 and~4.4]{do}; the coloring reduction is
\cite[Lemma~4.16]{kowz}.
\end{example}

\subsection{\term{exact-homomorphism}{Exact set-valued homomorphisms}}\label{sec:exact}
Replacing a single output by a bounded nonempty set gives the
following relaxation of a \term{minion-homomorphism}{minion homomorphism}.
The set is still required to commute exactly with every
\term{minor}{minor}.

\begin{definition}[\term{exact-homomorphism}{Exact set-valued homomorphism}]\label{def:exact}
Let $d\geq1$. An \termdef{exact-homomorphism}{exact $d$-set-valued homomorphism} $\xi:\M\to\N$
assigns to every $f\in\M(I)$ a set
$\varnothing\ne\xi(f)\subseteq\N(I)$ of size at most $d$, and satisfies
\[
 \xi(f^\pi)=\xi(f)^\pi
 \qquad(f\in\M(I),\ \pi:I\to J).
\]
An \termdef{injective-exact-homomorphism}{injective exact $d$-set-valued homomorphism}
requires this set equality on the arrows injective on the source marks.
An exact list assignment is a \term{minion-homomorphism}{minion homomorphism} to the \term{minion}{minion}
\[
 \mathcal P_{\leq d}(\N)(I)
   =\{L\subseteq\N(I):1\leq|L|\leq d\},
\]
whose \term{minor}{minors} are taken elementwise.
\end{definition}

Singleton lists recover ordinary minion homomorphisms.
For bounded \term{list-assignment}{list assignments} $\xi:\M\to\N$ and $\eta:\N\to\mathscr L$,
their \termdef{union-composition}{union composition} is
\[
 (\eta\star\xi)(f)=\bigcup_{g\in\xi(f)}\eta(g).
\]
Bounds $d$ and $e$ give bound $de$. Unions are associative, and
$f\mapsto\{f\}$ is the identity. For exact lists, taking a minor
commutes with each list assignment and hence with the union.
Boolean conjunction on at most two coordinates shows that exact lists
are strictly more general than singleton lists (\resultref{Example}{ex:meet-two}).

\subsection{The \term{d-homomorphism}{\texorpdfstring{$d$}{d}-homomorphism} condition}\label{sec:multiple}
We next require only that the transported set intersect the set
assigned to the \term{minor}{minor}. This is the one-arrow case of the
\term{bk-homomorphism}{Barto--Kozik condition}~\cite{bk}.

\begin{definition}[\term{d-homomorphism}{$d$-homomorphism}]\label{def:multiple}
Let $d\geq1$. A \termdef{d-homomorphism}{$d$-homomorphism} $\xi:\M\to\N$ assigns to every
$f\in\M(I)$ a nonempty set $\xi(f)\subseteq\N(I)$ of size at most $d$
such that
\[
 \xi(f)^\pi\cap\xi(f^\pi)\ne\varnothing
 \qquad(f\in\M(I),\ \pi:I\to J).
\]
\end{definition}

An \termdef{injective-d-homomorphism}{injective $d$-homomorphism} requires
this intersection on every arrow injective on the source marks.

Equal nonempty lists intersect, and intersecting singletons coincide.
Thus exact lists give $d$-homomorphisms, and $d=1$ recovers ordinary
minion homomorphisms. \term{union-composition}{Union composition} again works. Given
$f\to f^\pi$, choose $g\in\xi(f)$ with $g^\pi\in\xi(f^\pi)$, then
$u\in\eta(g)$ with $u^\pi\in\eta(g^\pi)$. The entry $u^\pi$ witnesses
the intersection for the composite.
Boolean majority gives a $3$-homomorphism to $\PP$ and admits no exact
set-valued homomorphism to $\PP$ (\resultref{Example}{ex:maj}).

\subsection{\term{bk-homomorphism}{Barto--Kozik homomorphisms}}\label{sec:bk}
Barto and Kozik~\cite[Definition~3]{bk} introduced the following relaxation of \term{minor}{minor}
preservation, in which a \term{compatible-pair}{compatible pair} may occur anywhere along
a \term{minor-chain}{minor chain} of a fixed length.

\begin{definition}[\term{bk-homomorphism}{Barto--Kozik homomorphism}]\label{def:bk}
Let $d,r\geq1$. A $(d,r)$-\termdef{bk-homomorphism}{Barto--Kozik homomorphism} from $\M$ to $\N$ assigns
to each $f\in\M(I)$ a nonempty \term{list}{list} $\xi(f)\subseteq\N(I)$ of
size at most $d$, such that every \term{minor-chain}{minor chain}
$f_0\to\cdots\to f_r$ has a \termdef{compatible-pair}{compatible pair}: positions $i<j$ with
\begin{equation}\label{eq:bk}
 \xi(f_i)^{\pi_{ij}}\cap\xi(f_j)\ne\varnothing.
\end{equation}
Write $\BK_{d,r}(\M,\N)$ for existence of such a \term{list-assignment}{list assignment} and
$\BK(\M,\N)$ for existence with some finite $d,r$.
The intersection in
\eqref{eq:bk} is taken at $I_j$, not only at the terminal \term{coordinate-set}{coordinate set} of the \term{minor-chain}{minor chain}.
\end{definition}

An \termdef{injective-bk}{injective Barto--Kozik homomorphism}
chooses bounded \term{coordinate-marks}{coordinate marks} on the source
and requires~\eqref{eq:bk} on every \term{injective-chain}{injective chain} of $r$ arrows.
The mark bound may differ from the list bound $d$.

The case $r=1$ is a \term{d-homomorphism}{$d$-homomorphism}.
For finite templates, the Barto--Kozik combinatorial gap theorem gives
the polynomial-time reduction in~\eqref{eq:direction} for every fixed
$d,r$~\cite[Theorem~12]{bk}. These maps compose by union
(\resultref{Proposition}{prop:bk-composition}).
\resultref{Example}{ex:quorum} gives a $(1,2)$-Barto--Kozik homomorphism
where no $d$-homomorphism exists for any $d$.

For example, $\Pol(K_3,K_5)$ has a Barto--Kozik homomorphism to $\PP$.
Writing $\mathbf H_c$ for the structure on $[c]$ with the nonconstant triples as its relation,
there is a minion homomorphism $\Pol(K_3,K_5)\to\Pol(\mathbf H_2,\mathbf H_c)$
for some finite $c$~\cite[Theorem~6.2 and Lemma~6.4]{bbko}.
Wrochna's coordinate lists give the \term{bk-homomorphism}{Barto--Kozik homomorphism}
$\Pol(\mathbf H_2,\mathbf H_c)\to\PP$~\cite[Lemmas~4--5 and the argument preceding Theorem~6]{wrochna}.
The composition is recorded in \cite[Examples~5.6--5.7]{ko}.

\subsection{Injective baby PCP}\label{sec:injective}
We prove the layered gap theorem by \term{edge-coloring}{edge-coloring}. If one lower level has
no \term{edge-pivot}{pivot}, ordinary baby PCP recovers an assignment from that level alone.
If every lower level has a \term{edge-pivot}{pivot}, we construct one injective chain
on which every pair of lists disagrees.

Let $V$ be a finite set of variables and $B$ any nonempty set of values.%
\footnote{Ordinary baby PCP also permits infinite variable sets.} A \termdef{partial-assignment-system}{partial assignment system}
of arity $p$ gives a nonempty list $L(U)\subseteq B^U$ on every $p$-subset
$U$ of $V$. An \termdef{m-solution}{$m$-solution} of a family of partial
assignments is a map $b:V\to B$ such that for every $m$-set $X$ there
is a member of the family whose domain contains $X$ and whose restriction
to $X$ equals $b|_X$. For a system the family consists of all its list entries.

On each scope $U$ we may also mark at most $s$ assignments on $U$, with
values in an auxiliary set common to all scopes. Apply
the definition of an \term{injective-chain}{injective chain} to the restriction maps on these
assignments. Thus on $U_0\supset\cdots\supset U_r$ the map to $U_{i+1}$
must distinguish all distinct assignments on $U_i$ obtained by restricting
marks from positions $0,\ldots,i$.
Banakh and Kozik's \termdef{injective-layered-choice}{injective layered choice}
is the \term{injective-bk}{injective Barto--Kozik condition} with target $\PP$ in which the
coordinate list itself is marked~\cite[Section~1, condition \emph{Injective layered choice}]{banakh}.
For this target, both lists consist of coordinates. Adjoining the marked
coordinates to the choice list and marking the union preserves every
required compatible pair.

\begin{theorem}[Injective baby PCP]\label{thm:injective-babypcp}
\AP\phantomintro{injective-babypcp}
Fix integers $r,m,k\ge1$ and $s\ge0$. There are arities
$d_0>\cdots>d_r\ge m$ with the following property for every finite
$V$ with $|V|\ge d_0$ and every nonempty value set $B$.
On level $i$, let $L_i$ be a \term{partial-assignment-system}{partial
assignment system} of arity $d_i$, with at most $k$ entries and $s$ marks
per scope. Suppose every \term{injective-chain}{injective chain}
$U_0\supset\cdots\supset U_r$, $|U_i|=d_i$, has a pair $j<i$ with
\[
                   L_j(U_j)|_{U_i}\cap L_i(U_i)\ne\varnothing .
\]
Then some $L_i$, $1\le i\le r$, has an \term{m-solution}{$m$-solution}.
For fixed parameters, a level and a solution can be found in polynomial
time from the explicit lists.
\end{theorem}

\paragraph{Edge-coloring on nested scopes.}
For $p\ge q$, the \termdef{variable-set-graph}{Variable-Set graph}
$G_{p,q}(V)$ has left vertices $W\in\mathcal P_q(V)$, right vertices
$Z\in\mathcal P_p(V)$, and an edge $(W,Z)$ precisely when $W\subseteq Z$.
For a finite nonempty set $C$ of colors, an \termdef{edge-coloring}{edge-coloring}
is a map $\Lambda:E(G_{p,q}(V))\to 2^C$.
A color $\gamma$ is allowed on $(W,Z)$ if $\gamma\in\Lambda(W,Z)$.
We also use questions indexed by a finite set $Q$, with a map
$\sigma:Q\to V$ giving the variable of each question. In this case
the left vertices are $W\in\mathcal P_q(Q)$ and $(W,Z)$ is an edge
precisely when $\sigma(W)\subseteq Z$. Taking $Q=V$ and $\sigma$ the
identity gives the \term{variable-set-graph}{Variable-Set graph} above.

\begin{lemma}[\term{edge-coloring}{Edge-coloring} on nested scopes]
\label{lem:chain-edge-coloring}
Fix integers $r\ge1$, $e\ge q\ge1$, $h\ge0$ and a finite nonempty set $C$.
There are $p_0>\cdots>p_r\ge e$ with the following property.
Let $V,Q$ be finite, $|V|\ge p_0$, $|Q|\ge e$, and $\sigma:Q\to V$.
For $1\le i\le r$, give the edges $(W,Z)$ with $|W|=q$, $|Z|=p_i$
and $\sigma(W)\subseteq Z$ an \term{edge-coloring}{edge-coloring} $\Lambda_i$.
At least one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For some $i\ge1$ one can choose $f(W)\in C$ for every
$W\in\mathcal P_q(Q)$ so that each $X\in\mathcal P_e(Q)$ has a
$Z\in\mathcal P_{p_i}(V)$ containing $\sigma(X)$ with
$f(W)\in\Lambda_i(W,Z)$ for all $W\in\mathcal P_q(X)$.
\item There are fixed $W_1,\ldots,W_r\in\mathcal P_q(Q)$ and a
$p_0$-set $U_0$ containing all their images. At step $i=1,\ldots,r$,
after any choice of $\gamma_i\in C$ and $S_i\subseteq U_{i-1}$,
$|S_i|\le h$, one can choose $U_i\in\mathcal P_{p_i}(U_{i-1})$
so that
\[
 S_i\cup\bigcup_{j=i}^r\sigma(W_j)\subseteq U_i,
 \qquad \gamma_i\notin\Lambda_i(W_i,U_i).
\]
The choice of $U_i$ works for all subsequent requests.
\end{enumerate}
For fixed parameters, if \textup{(ii)} is impossible, $i,f$ and the
sets $Z$ in \textup{(i)} can be found in polynomial time on explicit input.
\end{lemma}

For $r=1$ the usual local hypothesis on $G_{p_1,q}(V)$ rules out
\textup{(ii)}. Indeed, if every $p_0$-set $U$ and $q$-set $W\subseteq U$
admit $\gamma\in C$ and $S\subseteq U$, $|S|\le h$, with $\gamma$
allowed whenever $W\cup S\subseteq Z\subseteq U$ and $|Z|=p_1$,
use this request at $U_0,W_1$. Thus \textup{(i)} gives the
two-level \term{edge-coloring}{edge-coloring} conclusion.

\begin{proof}[Proof of \resultref{Lemma}{lem:chain-edge-coloring}]
Put $b=\binom eq$ and $\delta=1/(2b)$. For a sufficiently large integer
$n$, take $p_r=n$ and $p_{i-1}=n^2p_i$ for $i=r,\ldots,1$.
Put $a_i=\lfloor p_i/(2b)\rfloor$ for $i\ge1$.
Then $e+q+b a_i\le p_i$.
Order $V$, let $F_i$ consist of its first $p_i$ variables, and write
$E_i(B)$ for $B$ filled to size $p_i$ in this order.

At each $i\ge1$, $W\in\mathcal P_q(Q)$ and $\gamma\in C$ use the
matrix with rows $S\subseteq V$, $|S|\le a_i$, and columns
$T\subseteq V$, $|T|\le p_i-q-a_i$. Its entry is one if
\[
 \gamma\notin\Lambda_i\bigl(W,E_i(\sigma(W)\cup S\cup T)\bigr).
\]
Apply the finite matrix alternative (\resultref{Lemma}{lem:edge-matrix}
in Appendix~\ref{app:implementation}). It returns either a distribution
on rows giving the ones in every column mass less than $\delta$, or a
distribution on columns giving the ones in every row mass at least
$\delta/4$. Call $W$ a \termdef{edge-pivot}{pivot} at level $i$ if no
color $\gamma$ at $W$ admits such a row distribution. At a pivot every
color therefore admits the stated column distribution.

\smallskip\noindent\emph{No \term{edge-pivot}{pivot} at one level.}
At such a level $i$, choose for every $W$ a color $f(W)$ for which the
row distribution exists. Fix $X\in\mathcal P_e(Q)$, choose a row
$S_W$ independently from each of the $b$ distributions for
$W\in\mathcal P_q(X)$, and put
$Z=E_i(\sigma(X)\cup\bigcup_W S_W)$. With all other rows fixed,
$T=\sigma(X)\cup\bigcup_{W'\ne W} S_{W'}$ is a column, since its size
is at most $e+(b-1)a_i\le p_i-q-a_i$. The probability that $Z$
forbids $f(W)$ is less than $\delta$. Since $b\delta<1$, some $Z$
allows every chosen color. This gives \textup{(i)}.

\smallskip\noindent\emph{A \term{edge-pivot}{pivot} at every level.}
Choose one such $W_i$ at each $i\ge1$. Sample $n$ columns from each
of the corresponding column
distributions, with all samples independent. For $0\le i\le r$ let
$R_i$ be the union, over $j>i$, of $\sigma(W_j)$, $F_j$, and all
columns sampled at level $j$. Thus $R_r=\varnothing$, and for $i<r$,
$|R_i|=O(n p_{i+1})=O(p_i/n)$. In particular $|R_0|\le p_0$ and
$|R_i|+h\le a_i$ for $i\ge1$. Set $U_0=E_0(R_0)$.

We claim that the samples can be chosen so that for each $i,\gamma$
and each $S\subseteq U_0$ of size at most $h$, some column sampled for
$(i,\gamma)$ has a one in row $R_i\cup S$.
Each vertex of $U_0$ can be named by a position in $F_0$, in a fixed
$\sigma(W_j)$, or in a sampled column ordered as in $V$.
There are $O(p_0)$ possible positions. Fix $i,\gamma$ and at most
$h$ positions. Reveal all samples at other levels and the samples at
level $i$ named by these positions. This fixes $R_i$ and, if all
positions exist, the set $S$ they name. At least $n-h$ samples for
$(i,\gamma)$ remain independent. Each has a one in that row with
probability at least $\delta/4$. The probability that all miss it is
at most $(1-\delta/4)^{n-h}$. There are $O(p_0^h)$ descriptions and
only $r|C|$ choices of $i,\gamma$. Their total failure probability
tends to zero, since $p_0=n^{2r+1}$. Fix samples with the claimed property.

When $\gamma_i,S_i$ are requested, take an answering column $T$ and put
\[
 U_i=E_i\bigl(\sigma(W_i)\cup R_i\cup S_i\cup T\bigr).
\]
$U_{i-1}$ contains $R_{i-1}$, hence $\sigma(W_i)$, $R_i$, $T$ and
$F_i$. It also contains $S_i$. Thus $U_i\subseteq U_{i-1}$,
$U_i$ contains $S_i$ and $\sigma(W_j)$ for $j\ge i$, and
$\gamma_i\notin\Lambda_i(W_i,U_i)$ by the choice of $T$.
The claim applies at every step because $S_i\subseteq U_0$.
This gives \textup{(ii)}.

For the algorithm, run \resultref{Lemma}{lem:edge-matrix} on the
polynomially many matrices, each of polynomial size. If at one level
the output supplies a row distribution at every $W$, read off $i,f$
and enumerate the $p_i$-sets to find the witnesses $Z$. Otherwise the
output supplies, at every level, a $W_i$ with a column distribution
for every color. These are all the second case uses to prove \textup{(ii)}.
\end{proof}

\paragraph{Ordinary overlap.}
The public combinatorial gap theorem reconstructs an $m$-solution from
ordinary overlap for each fixed alphabet in polynomial time~\cite[Theorem~8]{bk}.
The following two-level version has alphabet-independent arities and a
logspace decoder. Its pivot proof is included in Appendix~\ref{app:ordinary-baby-proof}.
\begin{theorem}[Barto--Kozik {\cite[Theorem~3.1 and Appendices~A--B]{bk-unpublished}}]\label{inst:thm:bk}
For $m,D\ge1$ there are $p>q\ge m$ and $n\ge p$ such that the following
holds on any variable set $V$ of size at least $n$. Give every $p$-set
$Z$ and $q$-set $W$ nonempty lists $J(Z)$ and $K(W)$, respectively,
of at most $D$ assignments on that set. If
$J(Z)|_W\cap K(W)\ne\varnothing$ whenever $W\subseteq Z$,
then one of the two systems has an $m$-solution. One may take $n=p$. The parameters are
independent of the value set. On finite explicit input a solution can
be output in \term{logspace}{LOGSPACE}.
\end{theorem}

\paragraph{Arbitrary value sets.}
For Boolean values we apply ordinary baby PCP directly to the tuples
read on a set of variables. For general $B$ we read Boolean comparisons
at those variables. Fix a finite family of input rows. At each $v\in V$,
order the distinct values appearing there as $b_{v,1},\ldots,b_{v,t_v}$.
If none occurs, use a one-element list from $B$ and set $t_v=1$.
A \termdef{rank-question}{rank question} $(v,j)$ asks whether the value
at $v$ has rank at least $j$, for $1\le j\le t_v$. Let $Q$ be the set of questions and let $\sigma(v,j)=v$.
For $X\subseteq Q$ write $\sigma(X)$ for its underlying variables and
$\tau_X(u)$ for the bit tuple answered by a row $u$ defined on $\sigma(X)$.
Use the same notation for the set of tuples answered by a list.

\begin{lemma}\label{lem:rank-questions}
Suppose $|Q|\ge2m$. If a Boolean assignment on $Q$ agrees on every
$2m$ \term{rank-question}{rank questions} with one row of a family
$\mathcal F$ of input rows, then $\mathcal F$ has an
\term{m-solution}{$m$-solution} on $V$.
\end{lemma}
\begin{proof}
Support on at most $2m$ questions follows by extending to exactly $2m$.
At each $v$ the first answer is yes, and support on pairs forces the yes
answers to form an initial segment. Choose the value at its last yes.
On an $m$-set of variables, ask for the last yes at each variable and
the next answer whenever it exists. A single supporting row answers
these at most $2m$ questions, hence takes all the chosen values.
\end{proof}

\begin{proof}[Proof of \resultref{Theorem}{thm:injective-babypcp}]
For Boolean values take $Q=V$, take $\sigma$ to be the identity, and
let $\tau_X$ be restriction to $X$. For arbitrary $B$ use the
\term{rank-question}{rank questions} for all input lists.
Take $e>q\ge2m$ from \resultref{Theorem}{inst:thm:bk} for a
$2m$-solution and list bound $rk$. Fix an order on $Q$. Let $C$ be
the set of all nonempty lists of at most $rk$ Boolean $q$-tuples,
read in that order. Apply \resultref{Lemma}{lem:chain-edge-coloring} with $r$ lower
levels and request bound $rs$. Write $d_i=p_i$ for the arities it supplies.
The ordinary theorem applies on $Q$, since $|Q|\ge |V|\ge d_0\ge e$.
At level $i\ge1$ the edges are the pairs $(W,Z)$ with $|W|=q$,
$|Z|=d_i$ and $\sigma(W)\subseteq Z$. Use the \term{edge-coloring}{edge-coloring}
\[
        \Lambda_i(W,Z)=\{\gamma\in C:\ \gamma\cap\tau_W(L_i(Z))\ne\varnothing\}.
\]

\emph{No \term{edge-pivot}{pivot} at one lower level.}
Let $i$ be the level and $f$ its choice of colors in the first
alternative. At each $e$-set $X$ of questions choose its common right
vertex $Z_X$ and give $X$ the list $\tau_X(L_i(Z_X))$.
At each $q$-set $W$ take $f(W)$, keeping only tuples realized by
some $L_i(Z)$ with $\sigma(W)\subseteq Z$. For every $W\subseteq X$
the two lists still meet after restriction to $W$: the overlap given by
$\Lambda_i(W,Z_X)$ survives this deletion. Both lists are nonempty,
have size at most $rk$, and every listed tuple comes from level $i$.
The ordinary theorem gives a $2m$-solution in one of these two systems.
It is supported on every $2m$ questions by an actual row of $L_i$.
This gives an \term{m-solution}{$m$-solution} of $L_i$ directly for
Boolean values and by \resultref{Lemma}{lem:rank-questions} for general $B$.

\emph{A \term{edge-pivot}{pivot} at every lower level.}
Take the fixed question sets $W_1,\ldots,W_r$ and the initial scope
$U_0$ of the second alternative. Just before choosing $U_i$,
all preceding scopes contain $\sigma(W_i)$. Request the color
\[
               \gamma_i=\bigcup_{j<i}\tau_{W_i}(L_j(U_j)).
\]
It has at most $ik\le rk$ tuples. On $U_{i-1}$ there are at most
$is\le rs$ distinct restrictions of marks from levels $0,\ldots,i-1$.
Choose at most $rs$ variables that distinguish them: while two
restrictions coincide on the variables chosen so far, add one on
which they differ. Each addition increases the number of distinct
traces. Request these variables with $\gamma_i$. The returned $U_i$
keeps them, so restriction to $U_i$ is injective on the accumulated
marks. It also rejects $\gamma_i$. Thus no row in $L_i(U_i)$ agrees on
$\sigma(W_i)$ with a row from any earlier list. After $r$ steps the
chain is injective and has no agreeing pair, a contradiction.

The \term{edge-coloring}{edge-coloring} procedure therefore finds the first alternative.
Enumerate the values occurring at each variable in order of first
occurrence in the input, and hence enumerate the questions. All arities are fixed. The
support tests and the search for each $Z_X$ take polynomial time.
Apply the ordinary decoder. For general $B$, read off the last yes at each variable.
\end{proof}

\paragraph{Layered Label Cover.}
A layered functional Label Cover instance has vertex layers
$X_0,\ldots,X_r$. Each vertex $x$ has a finite label set $A_x$, and
each edge from $x$ to a vertex $y$ of the next layer carries a map
$A_x\to A_y$. A solution assigns one label to each vertex and satisfies
every edge map. An \termdef{injective-list-solution}{injective $k$-solution}
assigns each vertex a nonempty set $D(x)\subseteq A_x$ of at most $k$
labels. On a path $x_0,\ldots,x_r$ let $\pi_{ji}$ be the composite from
$x_j$ to $x_i$, with $\pi_{ii}$ the identity. Whenever the path is an
\term{injective-chain}{injective chain} for these lists, meaning that
each $\pi_{i,i+1}$ is injective on $\bigcup_{j\le i}\pi_{ji}(D(x_j))$,
we require
\[
           \pi_{ji}(D(x_j))\cap D(x_i)\ne\varnothing
                            \qquad\text{for some }0\le j<i\le r .
\]
For $r=1$ this requires a matching pair exactly on edges whose map is
injective on the chosen upper labels.

\begin{corollary}[Layered injective baby PCP]\label{cor:layered-injective-gap}
For fixed $r,k\ge1$ there is a bound $N(r,k)$ on label-set size for
which it is NP-hard to distinguish solvable instances on $r+1$ layers
from those admitting no \term{injective-list-solution}{injective $k$-solution}.
The reduction from 3-SAT uses logarithmic space.
\end{corollary}
\begin{proof}
Take the arities of \resultref{Theorem}{thm:injective-babypcp} with
$m=3$ and $s=k$. Pad the variable set $V$ with unused variables to size
at least $d_0$. Layer $i$ consists of the $d_i$-subsets of $V$.
A label on $U$ is a Boolean assignment satisfying every clause with
variables in $U$. Edges are inclusions between consecutive layers,
and their maps are restrictions. Thus $N(r,k)=2^{d_0}$ suffices.
A satisfying assignment labels all scopes by restriction. Conversely,
an \term{injective-list-solution}{injective $k$-solution} supplies
the lists and marks in the theorem. Its lower-level $3$-solution
satisfies every clause, since its variables extend to a $3$-set.

If some scope has no label, return the same construction on a fixed
odd cycle of length greater than $d_0$, with Boolean disequality on
each edge. Every scope then has a label, since every proper induced
subgraph is a forest. The cycle has no Boolean solution, so the same
soundness argument gives a NO instance. For fixed $r,k$ we can
enumerate all scopes, labels and inclusions and check the clauses by
rescanning the formula in logarithmic work space.
\end{proof}

\subsection{Chain homomorphisms on injective chains}\label{sec:chain}\label{sec:extraction}
In this section we allow each list to depend on a short
\term{minor-chain}{minor chain}. A chain with one additional position
tests whether the lists on its faces have a common entry.

\begin{definition}[Chain homomorphisms]\label{def:chain}\label{def:injective-chain-hom}
Fix $h,d\ge1$ and \term{coordinate-marks}{coordinate marks} for $\M$.
An \termdef{injective-chain-homomorphism}{injective $(h,d)$-chain homomorphism}
from $\M$ to $\N$ assigns to each $h$-term minor chain $F$ in $\M$
a nonempty \termdef{chain-list}{chain list} $\Xi(F)$ of at most $d$
operations of $\N$ at its terminal coordinate set. Every
\term{injective-chain}{injective chain} $C$ with $h+1$ positions must satisfy
\begin{equation}\label{eq:chain}
 \bigcap_{i=0}^{h}\bigl(\Xi(C\setminus\{i\})\downarrow_C\bigr)
       \ne\varnothing .
\end{equation}
This \termdef{face-list-intersection}{intersection of face lists} uses
\term{transport}{transport} to the terminal coordinate set of $C$.
The integers $h,d$ are the height and \term{list-bound}{list bound}.
Write $\ICh_{h,d}(\M,\N)$ if such lists and uniformly bounded marks
exist, and $\ICh(\M,\N)$ if some $h,d$ suffice.

With empty marks the same definition gives an ordinary
\termdef{chain-homomorphism}{$(h,d)$-chain homomorphism}. Write
$\Ch_{h,d}(\M,\N)$ and $\Ch(\M,\N)$ for this
\termdef{chain-condition}{chain condition}. Restricting the coordinate maps to surjections gives the \term{surjective-chain-condition}{surjective chain condition} and its injective variant in Appendix~\ref{sec:surj-chain}.
\end{definition}

\subsubsection{The reduction theorem}
In this section we glue powers indexed by all local solutions.
The restriction maps between these index sets may be arbitrary.
The injectivity test concerns only the marked local solutions.

\begin{definition}[\term{unpruned-construction}{Unpruned local-power construction}]\label{def:unpruned}
Fix $k\geq1$ and an input \term{structure}{relational structure} $\mathbf X$ with domain $V$.
For each $U\subseteq V$ of size at most $k$, put
$F_U=\Hom(\mathbf X[U],\mathbf A)$, retaining every \term{local-solution}{local solution}.
If some $F_U$ is empty, output a fixed \term{structure}{relational structure}
$\mathbf Z\not\to\mathbf D$.
\AP\phantomintro{unpruned-construction}Otherwise use these unpruned families in the gluing construction
of \resultref{Definition}{def:consistency}: identify $x\in C^{F_W}$ with
$x\circ\rho_{UW}\in C^{F_U}$, where $\rho_{UW}:F_U\to F_W$ is restriction,
and take the images of the relations on the \term{power}{powers}.
Denote the resulting quotient, including the empty-family case,
by $\widetilde T_k(\mathbf X)$.
\end{definition}

\begin{theorem}[Reduction from injective chain homomorphisms]\label{thm:minion-reduction}
For finite promise templates as in~\eqref{eq:direction}, suppose
$\ICh(\Pol(\mathbf C,\mathbf D),\Pol(\mathbf A,\mathbf B))$.
For some fixed $k$ the \term{unpruned-construction}{unpruned local-power construction}
$\widetilde T_k$ gives a \term{logspace}{LOGSPACE} \term{decision-reduction}{decision reduction}
from $\PCSP(\mathbf A,\mathbf B)$ to $\PCSP(\mathbf C,\mathbf D)$.
A homomorphism $\widetilde T_k(\mathbf X)\to\mathbf D$ can be decoded
to a homomorphism $\mathbf X\to\mathbf B$ in polynomial time.
For a \term{chain-homomorphism}{chain homomorphism} with empty marks the decoder runs in \term{logspace}{LOGSPACE}.
\end{theorem}

An \term{m-solution}{$m$-solution} supported by local solutions satisfies
every constraint of arity at most $m$, provided $|V|\ge m$: extend its
scope to an $m$-set and take a witnessing list entry.

\Needspace{12\baselineskip}
\begin{theorem}[Injective chain consistency]\label{thm:chain-gap}
Fix positive integers $a,h,d$ and $c\ge0$.
There are $k_1>\cdots>k_t\ge a$ and $N_0\ge k_1$ with the following
property for every nonempty value set $B$. Let $\Phi$ be an instance over $B$ of constraint arity at most
$a$ on a finite set $V$, $|V|\ge N_0$. Mark at most $c$ auxiliary
assignments on each scope of a prescribed size. For each decreasing
$h$-term chain $F$ at those sizes give a nonempty list $L(F)$ of at
most $d$ local solutions on $\min F$. Assume
\termdef{injective-chain-consistency}{injective chain consistency}, meaning that every
\term{injective-chain}{injective} $(h+1)$-term chain $C$ at those sizes satisfies
\[
           \bigcap_{U\in C}L(C\setminus\{U\})|_{\min C}\ne\varnothing.
\]
Then $\Phi$ has a global solution, computable in polynomial time from the
explicit lists. With empty marks this is ordinary
\termdef{chain-consistency}{chain consistency}. In that case existence also holds for infinite
variable sets, and finite explicit input admits a \term{logspace}{LOGSPACE} decoder.
\end{theorem}

\begin{proof}[Proof of \resultref{Theorem}{thm:minion-reduction}]
Fix an \term{injective-chain-homomorphism}{injective $(h,d)$-chain homomorphism}
$\Xi$ with mark bound $c$. Apply \resultref{Theorem}{thm:chain-gap} to
$B$ and the constraint arity bound $a$ of $\mathbf A,\mathbf B$, and
choose $k\ge\max(k_1,N_0,a)$.
\emph{Completeness.}
If $s:\mathbf X\to\mathbf A$, then $s|_U\in F_U$ for every $U$.
Thus every family is nonempty, and evaluation at $s|_U$ gives a
\term{homomorphism}{homomorphism} $\mathbf C^{F_U}\to\mathbf C$.
These evaluations agree on the defining identifications, and hence
induce $\widetilde T_k(\mathbf X)\to\mathbf C$.

\emph{Soundness.}
Let $q:\widetilde T_k(\mathbf X)\to\mathbf D$. Every $F_U$ is nonempty,
since the empty-family case outputs $\mathbf Z\not\to\mathbf D$.
Composing $q$ with the canonical map from each \term{power}{power} to the quotient
gives
\[
 f_U\in\Pol(\mathbf C,\mathbf D)(F_U),\qquad
 f_U^{\rho_{UW}}=f_W\quad(W\subseteq U),
\]
because the quotient identifies $x\in C^{F_W}$ with
$x\circ\rho_{UW}\in C^{F_U}$.
Thus a decreasing \term{set-chain}{set chain} $C$ of variable sets gives a \term{minor-chain}{minor chain}
$\widehat C$. Restrictions compose, so taking a \term{face}{face} commutes with
this correspondence. Fix one enumeration of each $F_U$ and apply $\Xi$
and its marking in these coordinates throughout. Mark on $U$ the local
assignments corresponding to the marked coordinates of $f_U$.
Consequently every injective set chain gives an injective minor chain,
including the test on marks transported from different positions.

For $g\in\Pol(\mathbf A,\mathbf B)(F_U)$, define
\[
 b_g(v)=g\bigl((s(v))_{s\in F_U}\bigr)\qquad(v\in U).
\]
This is a \term{local-solution}{local $\mathbf B$-solution}: for a \term{constraint}{constraint}
$R(v_1,\ldots,v_m)$ contained in $U$, every $s\in F_U$ gives a tuple
in $R^{\mathbf A}$, and preservation by $g$ gives
$(b_g(v_1),\ldots,b_g(v_m))\in R^{\mathbf B}$. Moreover,
\[
 b_{g^{\rho_{UW}}}=b_g|_W,
\]
since $\rho_{UW}(s)(v)=s(v)$ for $v\in W$.
For each $h$-term chain $F$ of the prescribed sizes give it the list
$L(F)=\{b_g:g\in\Xi(\widehat F)\}$. It has size at most $d$. On an
injective $(h+1)$-term chain the common face entry in~\eqref{eq:chain}
evaluates to a common restricted assignment. Thus
\resultref{Theorem}{thm:chain-gap} gives $\mathbf X\to\mathbf B$ for
$|X|\ge N_0$. For $|X|<N_0\le k$, a member of $F_X$ composed with
the promise map $\mathbf A\to\mathbf B$ gives the desired solution.

\emph{Complexity.} \resultref{Proposition}{prop:unpruned-logspace}
implements the instance map in \term{logspace}{LOGSPACE}. The operations
on the enumerated coordinate sets and their minor maps have bounded
tables, so all chain lists at height $h$ can be fixed in the decoder. Given the output homomorphism, evaluating
the indicated operations computes the local lists in polynomial time and
even in \term{logspace}{LOGSPACE}. Now apply the decoder of
\resultref{Theorem}{thm:chain-gap}. Appendix~\ref{app:chain-logspace}
gives the space bound in the ordinary case.
\end{proof}

\subsubsection{Proof of \resultref{Theorem}{thm:chain-gap}}\label{sec:certificate}
We prove the theorem from \term{injective-chain-consistency}{injective
chain consistency}. Here a list may depend on an entire face. At a split we must
therefore avoid matches between all designated upper and lower subchains.
The next lemma uses the same row and column alternatives as
\resultref{Lemma}{lem:chain-edge-coloring}. Its requests also record
which variables must survive later choices within a child.

\paragraph{Retaining variables.}
Split an interval of positions recursively into two nonempty consecutive
intervals. In each child designate a nonempty collection of nonempty subsets
of its positions. Each designated subset selects a subchain $F$ and carries a
nonempty list $L(F)$ of at most $d$ assignments on its last scope $\min F$.
The list may depend on all scopes in $F$. Two
\termdef{separated-subsets}{separated subchains} $F<G$ (all positions of $F$
precede those of $G$) \termdef{matching-faces}{match} if
$L(F)|_{\min G}\cap L(G)\ne\varnothing$.

\begin{lemma}[Retaining variables]\label{lem:retain-variables}
Fix the splits and designated subsets, integers $m,d\ge1$ and a request
bound $g\ge0$. There are strictly decreasing scope sizes, all at least $m$,
such that for every finite $V$ of at least the largest size, every nonempty
value set $B$ and every system of lists as above, one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For some right child, the family of entries on its designated subchains,
over all choices of scopes, has an \term{m-solution}{$m$-solution}.
\item The builder can choose the scopes successively so that no designated
subchains on opposite sides of any split match. After each choice the
opponent may request up to $g$ variables of that scope. Every later scope
must contain all variables requested so far.
\end{enumerate}
For fixed parameters, a child and solution in \textup{(i)} or a strategy in
\textup{(ii)} can be found in polynomial time from explicit lists.
\end{lemma}

\begin{proof}
Use the \term{rank-question}{rank questions} $Q$, their support map $\sigma$ and the bit traces
$\tau_W$ of \resultref{Lemma}{lem:rank-questions} for the family of all listed
entries. At each split let $D_0$ bound the total number of designated entries
in either child in one play. Take $e>q\ge 2m$ and the threshold $n$ from
\resultref{Theorem}{inst:thm:bk} for diameter $2m$ and list bound $D_0$.
Take the initial size floor at least $m$ and every such $n$.
Thus $|Q|\ge |V|\ge n$ at every split.

For an interval with size floor $k$, seed budget $w$ and request bound $g$,
the builder must retain a given seed $S\subseteq V$, $|S|\le w$, throughout.
We obtain \textup{(i)} or a random reserve $R\subseteq V$, independent of
$S$, such that for each fixed $S$ the builder can win inside $S\cup R$
with probability $1-o(1)$. Winning means honoring the requests and
preventing all matches across splits in the interval. The error tends to
zero in one integer $N$, uniformly in $V$, the lists and the seed. All
scope sizes and reserve bounds are polynomial in $N$.
At a leaf of length $l$, use consecutive sizes ending at $\max(k,w+lg)$.
A fixed reserve of the largest size suffices.

At a split let $U,D$ be the left and right children, $l=|U|$,
$b=\binom eq$, $\delta=1/(2b)$ and $w'=w+lg$. Prescribe $D$ first,
with floor $k$, seed budget $e+bw'$ and request bound $bg$.
Let $M_D$ bound its reserve size, $k_D$ its largest scope size, and put
$t=e+bw'+M_D$. There are $K$ subsets of $\{0,1\}^q$ of size at most $D_0$.
Prescribe $U$ with floor $k_D+1$, seed budget $w+q+KNt$ and request bound
$g$. If either child gives \textup{(i)}, we are done.

Fix $W\in\mathcal P_q(Q)$ and $\gamma\subseteq\{0,1\}^W$ of size at most $D_0$.
Form a zero--one matrix with rows $S_0\subseteq V$ of size at most $w'$
and columns $T\subseteq V$ of size at most $t$. Its entry is one if the
builder can play $D$ inside $\sigma(W)\cup S_0\cup T$, retaining
$\sigma(W)\cup S_0$, honoring $g$ requests per position, preventing the
internal matches and ensuring $\tau_W(a)\notin \gamma$ for every designated
entry $a$ of $D$. Apply \resultref{Lemma}{lem:edge-matrix} with $\delta$.
At a \term{edge-pivot}{pivot} $W$, no color admits the row distribution,
so each $\gamma$ admits a column distribution with
\begin{equation}\label{eq:retain-test}
 \Pr_T[(S_0,T)\text{ has entry one}]\ge\delta/4
 \qquad\text{for every row }S_0.
\end{equation}

\smallskip\noindent\emph{No \term{edge-pivot}{pivot}.}
For each $W$ take a $\gamma_W$ and a row distribution giving the ones in each
column mass less than $\delta$. Given $X\in\mathcal P_e(Q)$, independently
draw a row $S_W$ for each $W\in\mathcal P_q(X)$ and the reserve $R_D$.
Set $S_*=\sigma(X)\cup\bigcup_W S_W$. For the game at $W$ use the column
\[
 T_W=\sigma(X)\cup R_D\cup\bigcup_{W'\ne W}S_{W'} .
\]
It is independent of $S_W$. The probability that some entry is one or
the strategy for $D$ fails for seed $S_*$ is at most $b\delta+o(1)<1$.
Fix draws for which all entries are zero and the strategy succeeds.
Every one of the $b$ games has this same playing area. Run one winning
opponent from each game against the strategy for $D$, passing it the union
of their requests at each move. It can honor all $bg$ requests and
prevent every internal match. In the resulting common play each opponent
therefore forces a designated entry $a$ with $\tau_W(a)\in \gamma_W$.

Use the traces on $X$ of all designated entries of this play as the upper
list. On $W$ retain from $\gamma_W$ just the realized traces of designated
entries of $D$ whose domains contain $\sigma(W)$. The common play gives
ordinary overlap on every inclusion. Both lists have size at most $D_0$,
and each entry comes from $D$. By \resultref{Theorem}{inst:thm:bk}
the same family supports a bit assignment on every $2m$ questions.
\resultref{Lemma}{lem:rank-questions} decodes an $m$-solution in \textup{(i)}.

\smallskip\noindent\emph{A \term{edge-pivot}{pivot}.}
Fix a \term{edge-pivot}{pivot} $W$. Draw $N$ columns for each $\gamma$ using \eqref{eq:retain-test},
all independently, and draw $R_U$ independently. The parent reserve is
$R_U\cup\sigma(W)\cup\bigcup T$, where the union runs over all draws.
Fix $S$. With probability $1-o(1)$ the strategy for $U$ succeeds with
enlarged seed $S\cup\sigma(W)\cup\bigcup T$, by conditioning on the draws.
With probability $1-o(1)$ every set $Z$ of up to $lg$ variables requested
during $U$ and every $\gamma$ have a sampled column for $\gamma$ with a one in row $S\cup Z$.
Indeed, fix $R_U$ and name the variables of $Z$ by positions in $S,R_U$,
$\sigma(W)$ or the sampled columns, ordering each set in advance.
There are polynomially many descriptions in $N$, since $lg$ is fixed.
For a fixed description expose only the samples it names. If all positions
exist, this fixes $S\cup Z$. The remaining at least $N-lg$ independent
draws for $\gamma$ miss that row with probability at most $(1-\delta/4)^{N-lg}$.
The union bound over descriptions and $\gamma$ gives error $o(1)$.

Play $U$ with its enlarged seed. Take $Z$ to be its actual requests
and $\gamma$ the traces on $W$ of its designated entries. A successful
column for this $\gamma$ gives the required play of $D$. Its entire playing
area lies in the last upper scope, which contains the seed, the requests
and all sampled columns. The size floor gives strict inclusion, and
equality of an upper and a lower entry on the lower scope would give
equal traces on $W$. This wins the interval. The recursion for sizes uses
only sums and products by constants or $N$, while the request bounds
are independent of $N$. The tree is fixed, so one sufficiently large $N$
makes all the probability bounds hold. At the root take $w=0$.

For the algorithm evaluate the matrices from the leaves upwards. At fixed
parameters each finite game has a bounded number of moves, each with
polynomially many choices. Backward induction computes its value, and
\resultref{Lemma}{lem:edge-matrix} supplies the distributions. At the
first split whose output gives a row distribution for some color at
every $W$, find the common play for each $X$ by enumerating plays in $D$
retaining $\sigma(X)$ and checking the required hits. Decode the two
lists as above. If there is no such split, at every split the output
supplies a $W$ with column distributions for all colors. The second
case then gives \textup{(ii)}, and backward induction in the root game
supplies the strategy.
\end{proof}

\paragraph{Matching subchains.}
An $h$-face is a subchain at any $h$ selected positions.
An assignment $f$ \termdef{face-occurrence}{occurs} on an $h$-face $G$
if its domain contains $\min G$ and $f|_{\min G}\in L(G)$.

The same matching argument applies to restrictions of assignments and to
minors of operations. In a sequence of sets and maps $S_1\to\cdots\to S_n$,
write $\rho_{ij}:S_i\to S_j$ for the composite from $i$ to $j$, with
$\rho_{ii}$ the identity.

\begin{lemma}[Matching subchains]\label{inst:lem:matching}
Fix $h,d\geq1$ and $t\geq2$. For all sufficiently large $n$, consider any
sequence $S_1\to\cdots\to S_n$. Give each $h$-set $F\subseteq[n]$ a nonempty list
$L(F)\subseteq S_{\max F}$ of size at most $d$. Suppose that for every
$(h+1)$-set $A$ the images of its face lists in $S_{\max A}$ intersect.
Then there are $h$-sets $B_1<\cdots<B_t$ and entries $g_j\in L(B_j)$
such that $\rho_{\max B_j,\max B_{j+1}}(g_j)=g_{j+1}$ for $j<t$.
\end{lemma}
\begin{proof}
Order each list. For each $(h+1)$-set choose one common image and a
preimage in each face list. Color the set by the indices of these
entries, in order of the omitted position. There are at most $d^{h+1}$
colors. By the finite Ramsey theorem~\cite{ramsey} there are $h(t+1)$ positions on
which all $(h+1)$-sets have one color $(a_0,\ldots,a_h)$.
Split these positions into successive $h$-sets $P,B_1,\ldots,B_t$.

Fix $B=B_j$. Start with $P\cup\{\max B\}$ and end with
$\{\min P\}\cup B$, replacing their differing interior positions from
right to left. Each replacement keeps the rank of the changed position.
Deleting that position gives the same face before and after, with the
same entry index. Hence the common image in $S_{\max B}$ stays fixed.
At the start it is the image of entry $a_h$ of $L(P)$, and at the end
it is entry $a_0$ of $L(B)$. Thus all the chosen entries of the
$L(B_j)$ are images of one entry of $L(P)$.
\end{proof}

\begin{proof}[Proof of \resultref{Theorem}{thm:chain-gap}]
Take $Q$ from \resultref{Lemma}{inst:lem:matching} for $h,d$ and two
\term{separated-subsets}{separated} matching faces. Set $H=Q+d\binom Qh$ and $t=h2^H$.
Starting with $t$ positions, split each interval into equal halves until
each leaf has $h$ positions. On each child designate all its $h$-faces.
Use \resultref{Lemma}{lem:retain-variables} with $m=a$ and $g=tc$.

If the first alternative holds, the resulting $a$-solution is supported
by local solutions of $\Phi$ and hence is a global solution. Otherwise
play the second alternative, requesting, after each position, variables
that distinguish all accumulated marks. At most $tc$ variables suffice.
The resulting chain and all its subchains are injective. Hence every
$(h+1)$-subchain has the \term{face-list-intersection}{intersection of face lists} required by
\resultref{Lemma}{inst:lem:matching}. We derive a contradiction.
A block of height zero is a strictly decreasing chain of $h$ variable
sets. A block of height $j+1$ is a strictly decreasing chain $UD$ whose
upper and lower halves $U,D$ are blocks of height $j$, such that no
$h$-face of $U$ \term{matching-faces}{matches} an $h$-face of $D$.
An assignment can therefore \term{face-occurrence}{occur} on $h$-faces
in at most one half. If it occurred on a face in each half, its two
listed restrictions would make those faces match.

The play would be a block of height $H$. To rule this out, select one
position in the upper half and continue in the lower half. For every
\termdef{selected-face}{selected $h$-face} $F$ completed by this position
and every $g\in L(F)$, descend one more level into a half where $g$
has no occurrence. All later positions will lie in that half.
Repeat until $Q$ positions have been selected. The selections use $Q$
levels, and the descents for list entries use at most $d\binom Qh$
more, since each selected $h$-face is completed once. If $F<G$ are
two \term{selected-face}{selected $h$-faces}, every entry of $L(F)$
was excluded before the first position of $G$ was chosen. Hence $F$
and $G$ do not match, contrary to \resultref{Lemma}{inst:lem:matching}.

Thus the polynomial-time decoder of \resultref{Lemma}{lem:retain-variables}
applies. With empty marks the deterministic construction in
Appendix~\ref{app:chain-logspace} gives the stronger value-set and space bounds.
\end{proof}

\subsubsection{Composition and comparison}
\paragraph{Composition.}
\term{chain-homomorphism}{Chain homomorphisms} are closed under
composition: the parameters of a composite depend only on those of
the two given maps. \term{precomposition}{Precomposition} and
\term{postcomposition}{postcomposition} by \term{minion-homomorphism}{minion homomorphisms} preserve the original height and \term{list-bound}{list bound}.
\term{postcomposition}{Postcomposition} is used in the \term{approximate-coloring}{approximate graph coloring} application to pass from the
\term{projection-minion}{projection minion} to an arbitrary target \term{minion}{minion}. Existence of a
\term{chain-homomorphism}{chain homomorphism} is therefore reflexive and transitive.
\resultref{Theorem}{thm:chain-composition} gives the composite. Strict associativity of this construction on individual
\term{chain-homomorphism}{chain homomorphisms} is not established.

For an \term{injective-chain-homomorphism}{injective chain homomorphism},
precomposition and postcomposition by ordinary minion homomorphisms
preserve both the parameters and the mark bound. More generally, the
second map in \resultref{Theorem}{thm:chain-composition} may be any
ordinary chain homomorphism when the first map is injective.

\paragraph{Position in the hierarchy.}
Every $(d,r)$-\term{bk-homomorphism}{Barto--Kozik homomorphism} gives an
$(r,rd)$-\term{chain-homomorphism}{chain homomorphism}. The same implication holds with the same marks for the
\term{injective-variant}{injective variants}. At height one,
\term{chain-homomorphism}{chain homomorphisms} are exactly \term{d-homomorphism}{$d$-homomorphisms}; at \term{list-bound}{list bound} one,
they are exactly \term{minion-homomorphism}{minion homomorphisms}. \resultref{Proposition}{prop:basic} also gives the corresponding two
equivalences when all three conditions use the injective variant.
Whether the \term{chain-condition}{chain condition} implies the
\term{bk-homomorphism}{BK condition} with some finite parameters remains
unresolved. The implication from
\term{chain-homomorphism}{chain homomorphisms} to
\term{consistency-reduction}{consistency reductions} is proper even for
finite templates (\resultref{Example}{ex:consistency-separation}).

\section{Tight-cycle hardness and applications}\label{sec:coloring}
In this section we derive hardness results for coloring from finite \term{tight-cycle}{tight cycles}.
For a cyclic relation of prime arity $p$, a system of equations over $\mathbb F_p$
determines whether a tight cycle of the required length maps to it.
For Boolean templates with \term{unate-operation}{unate polymorphisms}, a missing
\term{block-symmetric-operation}{block symmetry} gives bounded
\term{direction-certificate}{direction certificates}. These allow the same
tight cycle to be used on \term{injective-chain}{injective chains}.
\begin{basicdefinition}[\term{tight-cycle}{Tight cycle} and \term{coloring-template}{coloring template}]
For positive integers $n,q$, write $\Z_n=\Z/n\Z$ and $[q]=\{1,\ldots,q\}$.
Fix an integer $r\ge2$. For $q\ge2$, the \termdef{tight-cycle}{tight cycle}
$\CYCLE_r[q]$ has vertex set $\Z_q$. Its relation consists of all cyclic
rotations of $(t,t+1,\ldots,t+r-1)$ for $t\in\Z_q$.
For $q\ge1$, the \termdef{coloring-template}{coloring template} $\NAE_r[q]$
has vertex set $[q]$ and its relation consists of all nonconstant $r$-tuples.
We also write $\NAE_r[q]$ for this relation.
\end{basicdefinition}
For $r=2$, the neighbors of $x$ in $\CYCLE_2[q]$ are $x-1$ and $x+1$
modulo $q$, and two colors are adjacent in $\NAE_2[q]$ exactly when they differ.
Thus $\CYCLE_2[q]=C_q$ for $q\ge3$,
and $\NAE_2[q]=K_q$ up to naming the vertices.

\begin{theorem}[Tight-cycle source]\label{thm:tight-cycle-chain}
Let $p$ be prime, $L>1$ satisfy $L\equiv1\pmod p$, and suppose
$\CYCLE_p[L]\to\NAE_p[q]$. There is a finite $d=d(p,q,L)$ such that
\[
 \Ch_{q(p-1),d}\bigl(\Pol(\CYCLE_p[L],\NAE_p[q]),\PP\bigr).
\]
Consequently $3\text{-SAT}\le_{\mathrm L}\PCSP(\CYCLE_p[L],\NAE_p[q])$
with a \term{logspace}{LOGSPACE} \term{decoder}{search decoder}.
\end{theorem}
\resultref{Appendix}{app:tight-cycle} gives two proofs for every prime $p$.
Both proofs assign a coordinate list to each face and show that, in
every partition of the terminal coordinates among the faces, some block
meets its own face list. The \hyperref[rel:alternative]{continuous proof}
detects a block by a change in a sphere value. The
\hyperref[tc:combinatorial]{combinatorial proof} detects it by a change
in the distance to a color class on the finite clock.

We can test whether a cyclic relation receives one of these sources by
solving equations over $\mathbb F_p$. For a $p$-ary relation $R$, introduce
one variable $z_{a_1,\ldots,a_{p-1}}$ for each ordered $(p-1)$-tuple that
occurs as an initial or final segment of a tuple of $R$. Let
$\mathcal F_p(R)$ be the system
\begin{equation}\label{eq:face-system}
 z_{a_2,\ldots,a_p}-z_{a_1,\ldots,a_{p-1}}=1
 \quad\text{in }\mathbb F_p,
 \qquad (a_1,\ldots,a_p)\in R.
\end{equation}
For graphs this is precisely the system specifying a bipartition.
For higher arities its variables belong to ordered faces, not vertices.

\Needspace{14\baselineskip}
\begin{theorem}[Cyclic relations]\label{thm:cyclic}
Let $p$ be prime and let $R\subseteq A^p$ be finite, nonempty, and
invariant under the right rotation
$\tau(a_1,\ldots,a_p)=(a_p,a_1,\ldots,a_{p-1})$.
The following conditions are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\mathcal F_p(R)$ has no solution;
\item $\CYCLE_p[L]\to(A;R)$ for some $L>1$ with $L\equiv1\pmod p$;
\item some tuple $a\in R$ can be joined to $\tau a$ by a finite sequence
of tuples of $R$ with at least one step, changing at most one coordinate
at each step; a step may leave the tuple unchanged.
\end{enumerate}
If these conditions hold and $(A;R)\to(B;S)$ is a finite promise template
with $S$ containing no constant tuple, then, for $q=|B|$ and some finite $d$,
\[
 \Ch_{q(p-1),d}\bigl(\Pol((A;R),(B;S)),\PP\bigr).
\]
In particular $3\text{-SAT}\le_{\mathrm L}\PCSP((A;R),(B;S))$ with a
\term{logspace}{LOGSPACE} \term{decoder}{search decoder}.
\end{theorem}
\begin{proof}
Form the digraph whose vertices are the variables of
\eqref{eq:face-system}, with an arc from $(a_1,\ldots,a_{p-1})$ to
$(a_2,\ldots,a_p)$ for each tuple of $R$. Rotation invariance puts every
arc on a closed directed walk of length $p$, so no arc joins different
strongly connected components. The equations are solvable exactly when
every closed directed walk has length divisible by $p$. Indeed, within
one component choose a starting vertex and assign to each vertex the
length modulo $p$ of a directed path to it. A return path shows that this
is well defined under the stated divisibility condition.

A closed directed walk is a periodic word all of whose length-$p$
windows belong to $R$. If its length $\ell$ is not divisible by $p$,
repeat it $k$ times with $k\ell\equiv1\pmod p$, increasing $k$ by a
multiple of $p$ if necessary to obtain $L=k\ell>1$. The resulting word
defines the homomorphism in (ii). Conversely, the image of a \term{tight-cycle}{tight cycle}
of length $L\equiv1\pmod p$ is such a closed walk, which contradicts
solvability of the equations. This proves (i)$\Leftrightarrow$(ii).

For (ii)$\Rightarrow$(iii), write $w_t$ for the images of the vertices,
periodically modulo $L$. Place $w_{t+j}$ in position $t+j\bmod p$,
for $0\le j<p$. These tuples belong to $R$, consecutive tuples differ
only in position $t\bmod p$, and after $L$ steps the tuple has rotated
one place to the right.

Conversely, take a path of $m\ge1$ steps as in (iii). Reserve time slot
$t$ for changing position $t\bmod p$, carry out each change in the next
available slot, and wait in the intervening slots. The changes fit in
$pm$ slots. Pad to $L=pm+1$ slots and repeat the schedule with every
position rotated after each $L$ slots. If $a^t$ is the tuple before
slot $t$, then $a^{t+L}=\tau a^t$. The letters
$w_t=a^t_{t\bmod p}$ therefore have period $L$. Each length-$p$ window
is a rotation of $a^t$: its successive positions have not yet been
updated when their letters are read. Hence $t\mapsto w_t$ gives (ii).

Finally identify $B$ with $[q]$. The source homomorphism gives a sandwich
\[
 \CYCLE_p[L]\longrightarrow(A;R)\longrightarrow(B;S)
                      \longrightarrow\NAE_p[q].
\]
Precomposing polymorphisms with the first map and renaming their outputs
gives an ordinary \term{minion-homomorphism}{minion homomorphism}
$\Pol((A;R),(B;S))\to\Pol(\CYCLE_p[L],\NAE_p[q])$.
Pull back the chain lists from
\resultref{Theorem}{thm:tight-cycle-chain}, then apply
\resultref{Theorem}{thm:minion-reduction}.
\end{proof}

\subsection{Approximate graph colouring}\label{sec:graph-dichotomy}
At arity two, the face equations are exactly the bipartiteness equations,
and the sources are odd cycles.
\begin{theorem}[Graph dichotomy]\label{thm:graph-dichotomy}
Let $G\to H$ be finite undirected graphs, with $H$ loopless. If $G$ is
bipartite, then $\PCSP(G,H)$ is solvable in polynomial time. Otherwise
$3\text{-SAT}\le_{\mathrm L}\PCSP(G,H)$ with a
\term{logspace}{LOGSPACE} \term{decoder}{search decoder}, and for some
finite $d$,
\[
 \Ch_{|V(H)|,d}\bigl(\Pol(G,H),\PP\bigr).
\]
\end{theorem}
\begin{proof}
If $G$ has no edge, test whether the input is edgeless and, if so,
map all its vertices to any vertex of $H$. Otherwise, when
$G$ is bipartite, test and construct a bipartition of the input and map its
two parts to the ends of a fixed edge of $H$. If $G$ is not bipartite,
it contains an odd cycle. Apply \resultref{Theorem}{thm:cyclic} with $p=2$;
the height is $|V(H)|$.
\end{proof}
In particular, hardness of $\PCSP(K_3,K_q)$ for every fixed $q\ge3$
is the case $p=2$, $L=3$ of \resultref{Theorem}{thm:tight-cycle-chain},
since $\CYCLE_2[3]=K_3$ and $\NAE_2[q]=K_q$.

\begin{corollary}[Reduction to \term{approximate-coloring}{approximate graph coloring}]\label{cor:universal-color-reduction}
For every finite \term{template}{promise template} $(\mathbf A,\mathbf B)$ and fixed
$n\geq3$, there is a \term{logspace}{LOGSPACE} \term{decision-reduction}{decision reduction}
\[
 \PCSP(\mathbf A,\mathbf B)\leq_{\mathrm L}\PCSP(K_3,K_n)
\]
with a \term{logspace}{LOGSPACE} \term{decoder}{search decoder}. In particular this gives a
direct \term{logspace}{LOGSPACE} reduction from 3-SAT to \term{approximate-coloring}{approximate graph coloring}.
The \term{polymorphism-minion}{polymorphism minions} of 3-SAT and $\PCSP(K_3,K_n)$
admit \term{chain-homomorphism}{chain homomorphisms} in both directions.
\end{corollary}
\begin{proof}
A fixed $e:\mathbf A\to\mathbf B$ gives the \term{minion-homomorphism}{minion homomorphism}
$\PP\to\Pol(\mathbf A,\mathbf B)$ sending $e_i$ to
$(x_j)_j\mapsto e(x_i)$. \term{postcomposition}{Postcompose} the chain homomorphism of
\resultref{Theorem}{thm:graph-dichotomy} with this map. This preserves
the \term{chain-list}{chain lists}. Apply \resultref{Theorem}{thm:minion-reduction}; $K_{n+1}$ is a target
NO \term{instance}{instance}.

Take the Boolean \term{structure}{structure} $\mathbf S$ for 3-SAT with
the eight signed ternary clause relations. The graphs of conjunction and
negation are definable by conjunctions of clauses of at most three literals,
so every \term{polymorphism}{polymorphism} of $\mathbf S$ preserves both
operations. It is therefore a Boolean algebra homomorphism
$\{0,1\}^I\to\{0,1\}$. Exactly one atom maps to $1$, so the operation is
the \term{projection}{projection} onto that coordinate. Thus $\Pol(\mathbf S)=\PP$.
Now \resultref{Theorem}{thm:graph-dichotomy} gives a
\term{chain-homomorphism}{chain homomorphism} from $\Pol(K_3,K_n)$ to $\PP$.
In the other direction, the inclusion $\iota:K_3\hookrightarrow K_n$
gives the \term{minion-homomorphism}{minion homomorphism}
$\PP\to\Pol(K_3,K_n)$ sending $e_i$ to $(x_j)_j\mapsto\iota(x_i)$.
Its singleton lists form a $(1,1)$-\term{chain-homomorphism}{chain homomorphism}.
\end{proof}
For a 3-CNF input, use $\widetilde T_k$ from
\resultref{Definition}{def:unpruned}: retain all local satisfying \term{assignment}{assignments},
place a \term{power}{power} of $K_3$ at each local variable set, and identify vertices
along restriction maps. No \term{consistency-pruning}{consistency pruning} is performed.
A satisfying \term{assignment}{assignment} gives compatible evaluation coordinates.
An $n$-coloring gives the local \term{list}{lists} decoded by
\resultref{Theorem}{thm:chain-gap}. Use $K_{n+1}$ as the fixed NO \term{instance}{instance},
and also output it if the quotient has a loop; neither case occurs
on a satisfiable input. All bounds depend only on $n$, and the entire \term{instance}{instance} construction,
including the loop check, is in \term{logspace}{LOGSPACE} by
\resultref{Proposition}{prop:unpruned-logspace}.

\subsection{Digraphs with no sources and no sinks}\label{sec:loops}
Barto, Kozik and Niven~\cite[Section~3 and Theorem~8.1]{bkn} classified
the CSPs of finite digraphs without sources or sinks. We consider pairs
\(G\to H\) of such digraphs.

A digraph is \emph{smooth} if every vertex has an
incoming and an outgoing arc. A \emph{weak component} is a component after
forgetting arc directions. A walk may traverse an arc forwards or backwards;
its \emph{algebraic length} is
\[
 \al(W)=\#\{\text{forward steps of }W\}
        -\#\{\text{backward steps of }W\}.
\]
The same convention applies to an oriented path. Vertices may repeat in a walk,
and a closed walk has equal initial and terminal vertices. For a nonempty weak
component \(A\) of a finite smooth digraph, let \(d_A\) be the positive gcd of
the algebraic lengths of its closed walks. Equivalently, these lengths at any
fixed vertex form the subgroup \(d_A\Z\). This number is the
\emph{algebraic length of \(A\)}.

Write \(\cyc d\) for the directed cycle on \(\Z/d\Z\), with arcs
\(i\to i+1\); \(\cyc1\) is a loop. A \emph{cycle sandwich} is a pair of
homomorphisms \(G\to C\to H\), where \(C\) is a finite disjoint union of
directed cycles. For fixed digraphs \(G\to H\), the input to \(\PCSP(G,H)\)
is a finite digraph \(X\), given by its vertices and arcs. The decision problem
distinguishes \(X\to G\) from \(X\not\to H\); the search problem asks for
a homomorphism \(X\to H\), promised \(X\to G\).

The \emph{arc digraph} \(\delta X\) has the arcs of \(X\) as vertices and
arcs \((u,v)\to(v,w)\). Thus vertices of \(\delta^tX\) are directed walks
of length \(t\) in \(X\). We write \(X^{[d]}\) for the digraph on \(V(X)\)
with an arc \(u\to v\) whenever \(X\) has a directed walk of exactly \(d\)
steps from \(u\) to \(v\). Finally, \(K_n\) is the loopless symmetric
digraph on \(n\) vertices.

\begin{theorem}[Smooth-digraph dichotomy]\label{thm:smooth}
Let \(G,H\) be fixed finite nonempty smooth digraphs with \(G\to H\).
If \(H\) has a closed directed walk of length \(d_A\) for every weak
component \(A\) of \(G\), then
\[
 G\longrightarrow C:=\coprod_{A\text{ a weak component of }G}\cyc{d_A}
 \longrightarrow H,
\]
and both decision and search \(\PCSP(G,H)\) are polynomial-time solvable
through \(\CSP(C)\). This condition is equivalent to the existence of a
cycle sandwich.

Otherwise there is a reduction
\[
 3\text{-SAT}\le_{\mathrm L}\PCSP(G,H).
\]
It is a composition of a chain-homomorphism reduction, fixed gadget reductions, and
finitely many arc-digraph reductions. Its instance map and search decoder
use LOGSPACE, and no consistency-pruning algorithm is run.
\end{theorem}

When \(G=H\), Barto, Kozik and Niven~\cite[Section~3]{bkn} characterized
tractability by the core being a disjoint union of directed cycles. Their
proof uses a loop lemma for smooth digraphs of algebraic length one with a
weak near-unanimity polymorphism~\cite[Theorem~8.1]{bkn}. For a promise
pair the condition depends instead on which closed walks exist in \(H\).
The chain homomorphism below comes from \resultref{Theorem}{thm:cyclic}.
The transfer through arc digraphs is isolated in
\resultref{Lemma}{lem:arc-transfer}; its construction is the one in
\resultref{Example}{ex:arc-digraph}.

\begin{proof}[Proof of \resultref{Theorem}{thm:smooth}]
For a weak component \(A\), signed length from a fixed vertex, taken modulo
\(e\), gives
\[
 A\to\cyc e\quad\Longleftrightarrow\quad e\mid d_A.
\]
Consequently a cycle sandwich exists exactly under the stated condition.
Indeed, a map from \(A\) to one cycle \(\cyc e\) forces \(e\mid d_A\),
and a closed directed \(e\)-walk in \(H\) can be repeated to length
\(d_A\). Conversely, the displayed union \(C\) gives the sandwich.
To solve \(\CSP(C)\), test each weak input component against each of the
finitely many cycles: assign a phase at one vertex and propagate the
congruences \(c(v)=c(u)+1\pmod{d_A}\) along its arcs.
These tests also construct a homomorphism to \(C\), whose composition with
\(C\to H\) solves the promised search problem.

Suppose the condition fails for a weak component \(A\), and put
\(d=d_A\), \(B=H^{[d]}\). Then \(B\) is loopless. By
\resultref{Lemma}{lem:smooth-period}, a cyclic class of \(A\), with arcs
given by directed walks of length \(d\), is a smooth weakly connected
digraph \(Q\) of algebraic length one. The given map \(G\to H\)
restricts to \(Q\to B\).

The construction in \resultref{Subsection}{app:smooth-tracks}, applied to \(Q\),
provides a finite smooth digraph \(D\) and an integer \(t\) with \(\delta^tD\to Q\).
By \resultref{Lemma}{lem:arc-transfer}, it suffices to prove hardness
of \(\PCSP(D,K_M)\) for every sufficiently large \(M\).
By \resultref{Lemma}{lem:smooth-cyclic}, there is a prime-arity promise
template \((R_D,R_{K_M})\) satisfying the hypotheses of
\resultref{Theorem}{thm:cyclic}, together with a fixed gadget reduction to
\(\PCSP(D,K_M)\). Applying that theorem and then the gadget gives
\[
 3\text{-SAT}\le_{\mathrm L}\PCSP(R_D,R_{K_M})
 \le_{\mathrm L}\PCSP(D,K_M).
\]

The transfer lemma now gives hardness of \(\PCSP(Q,B)\).
Finally replace every input arc of \(\PCSP(Q,B)\) by a fresh directed
path of \(d\) edges. A map to \(Q\) extends along realizing walks to
\(A\subseteq G\), while a map of the subdivision to \(H\) restricts
on its original vertices to a map to \(H^{[d]}=B\). Hence
\(\PCSP(Q,B)\le_{\mathrm L}\PCSP(G,H)\).
All gadgets and iteration counts depend only on the fixed templates.
Their instance maps are computable in LOGSPACE; their decoders group gadget
coordinates, form the outgoing colour sets, or restrict to original vertices.
Composing these with the decoder in \resultref{Theorem}{thm:cyclic}
proves the stated LOGSPACE guarantee without consistency pruning.
\end{proof}

\subsection{Unate Boolean polymorphisms}\label{sec:unate-boolean}
In this section we prove a dichotomy for Boolean promise templates whose
polymorphisms are unate. A Boolean operation is
\termdef{increasing-operation}{increasing} (or monotone) if changing any
one input from zero to one never decreases the output. It is
\termdef{unate-operation}{unate} if each coordinate separately is either
increasing or decreasing, with its direction independent of the other inputs.
A \termdef{linear-threshold-operation}{linear threshold operation} has the
form $\mathbf1[\sum_i w_i x_i\ge c]$ for real weights $w_i$ and $c$.
Its coordinates have the directions of their weights. A
\termdef{symmetric-threshold}{symmetric threshold} is an increasing Boolean
operation whose value depends only on the number of ones.
An operation is \termdef{block-symmetric-operation}{block-symmetric}
on specified blocks if their union partitions its coordinates and it is
invariant under all permutations within each block.

\begin{theorem}[Unate Boolean dichotomy]\label{thm:unate-boolean}
Let $\M=\Pol(\mathbf A,\mathbf B)$ for a finite Boolean
\term{template}{promise template}, and suppose all its operations are
\term{unate-operation}{unate}. If for every $t\ge1$ there is an operation
in $\M$ \term{block-symmetric-operation}{block-symmetric} on two blocks
of sizes $t,t+1$, then the decision problem $\PCSP(\mathbf A,\mathbf B)$
is in P. Otherwise $\ICh(\M,\PP)$ and the decision problem is NP-hard.
\end{theorem}

The decision dichotomy includes two earlier results. For ordered Boolean templates,
the relation $\le$ on both sides makes every polymorphism
\term{increasing-operation}{increasing}. Brakensiek, Guruswami and
Sandeep~\cite[Theorem~1.1]{bgs} proved their dichotomy assuming the Rich
$2$-to-$1$ Conjecture. For templates with only
\term{linear-threshold-operation}{linear threshold polymorphisms},
Banakh and Kozik~\cite[Theorem~1.2 and Appendix~B]{banakh} proved an
unconditional dichotomy using the PCP-based hardness of smooth Label Cover.
Here both hardness conclusions follow from the tight-cycle construction and
\term{injective-chain-homomorphism}{injective chain homomorphisms}.
For general \term{unate-operation}{unate} polymorphisms, Banakh and
Michno~\cite[Theorems~5.11, 5.14 and 5.21]{banakh-michno} gave a
sufficient condition for tractability and two sufficient conditions for
hardness under Rich $2$-to-$1$. Their Question~1 asks whether their
analytic criteria cover every unate template. Our criterion is block symmetry.

The difficulty is that identifying coordinates of opposite directions can
change the direction of their common input. For a Boolean operation $f$,
call a set $S$ of coordinates increasing if changing its entries together
from zero to one never decreases $f$, for any fixed values outside $S$.
Define a decreasing set by the reverse inequality. A
\termdef{direction-certificate}{direction certificate} for $f$ consists
of disjoint coordinate sets $A,D$ and a direction, increasing or
decreasing, such that every $S$ containing $A$ and disjoint from $D$
has that direction. Its size is $|A\cup D|$.
A minor map injective on $A\cup D$ transports the \term{direction-certificate}{certificate} to its
image pair, since taking preimages preserves both containment and disjointness.

\begin{proposition}\label{prop:unate-certificates}
For each $t\ge1$ there is $b$ such that, if a minion of
\term{unate-operation}{unate} Boolean operations contains no operation
\term{block-symmetric-operation}{block-symmetric} on blocks of sizes
$t,t+1$, every operation has a \term{direction-certificate}{direction
certificate} of size at most $b$.
\end{proposition}

We prove \resultref{Proposition}{prop:unate-certificates} in
Appendix~\ref{app:unate-proofs}. Failure of bounded \term{direction-certificate}{certificates} gives a
minor in which each input, after orienting the cube, can be replaced by
many disjoint pairs of other inputs. A random identification then gives
the missing block symmetry. For the \term{increasing-operation}{increasing operations}, the following
consequence of rotation on a tight cycle will supply the hardness source.

\begin{lemma}\label{lem:monotone-rotation}
For each $m\ge2$ there are a prime $p$ and $d\ge1$ such that, for
$n=pd+1$, every \term{increasing-operation}{increasing}
$g:\{0,1\}^{\Z_n}\to\{0,1\}$ having no
\term{symmetric-threshold}{symmetric threshold} minor of arity $m$ or
$m+1$ satisfies
\[
      g(S)>g\bigl((S+d)\cup(S+d+1)\bigr)
      \qquad\text{for some } S\subseteq\Z_n.
\]
Here sets denote their indicator vectors and translations are modulo $n$.
\end{lemma}

\begin{proof}[Proof of \resultref{Theorem}{thm:unate-boolean}]
The tractable case is the combined basic linear programming and affine
integer programming algorithm of Brakensiek, Guruswami, Wrochna and
\v Zivn\'y~\cite[Theorems~4.1 and~5.1]{bgwz}. The two block sizes are
their exact criterion for this decision algorithm.

Suppose the block sizes $t,t+1$ are missing. No operation can have a
constant diagonal $x\mapsto f(x,\ldots,x)$, since its constant minors
have every block symmetry. Normalize each $f$ by composing its output
with the inverse of its diagonal. The resulting minion $\M'$ consists of
\term{unate-operation}{unate operations} that send the all-zero input to zero and the all-one
input to one. Normalization commutes with minors and preserves block
symmetry in both directions. By \resultref{Proposition}{prop:unate-certificates}
each operation of $\M'$ has a bounded \term{direction-certificate}{certificate}. If $(A,D)$ is
decreasing then $(D,A)$ is increasing. Indeed for any decreasing set $S$,
$f(S^c)\ge f(\mathbf1)=1>f(\mathbf0)$, and identifying $S^c$ gives a
\term{unate-operation}{unate} minor. This one strict increase fixes its direction in all contexts.

Put $m=t(t+1)$. A \term{symmetric-threshold}{symmetric threshold} of arity $m$ would give the
missing block symmetry by taking $t+1$ copies of every first-block
input. At arity $m+1$ take $t$ copies of each first-block input and
one of each second-block input. Thus we may use $p,n,d$ from
\resultref{Lemma}{lem:monotone-rotation}.
Write $E$ for the tuples of $\CYCLE_p[n]$ and $\rho_a$ for the map taking
entry $a$, $0\le a<p$. An increasing $F\in\M'(E)$ cannot have all
$F^{\rho_a}$ equal. Otherwise the minors $F^{d\rho_a}$ also coincide,
say with value $g$ as an operation on $\Z_n$. Along two successive
entries of each tuple, multiplication by $d$ gives an increment of $d$
or $d+1$. Hence for every $S\subseteq\Z_n$,
\[
 (d\rho_0)^{-1}(S)\subseteq
 (d\rho_1)^{-1}\bigl((S+d)\cup(S+d+1)\bigr).
\]
Applying $F$ contradicts \resultref{Lemma}{lem:monotone-rotation}.
The cycle argument with the bounded \term{direction-certificate}{certificates}
(\resultref{Lemma}{lem:guarded-cycle}, Appendix~\ref{app:unate-proofs})
now gives $\ICh(\M',\PP)$. Pull back its marks and face lists along
normalization to obtain $\ICh(\M,\PP)$. Any bijection from the
vertices to $[n]$ is a homomorphism $\CYCLE_p[n]\to\NAE_p[n]$. Composing
projections with it gives a minion homomorphism from $\PP$ to the
polymorphisms of this template. Postcompose the face lists with that map.
By \resultref{Theorem}{thm:minion-reduction} the resulting
\term{injective-chain-homomorphism}{injective chain homomorphism}
reduces $\PCSP(\CYCLE_p[n],\NAE_p[n])$ to
$\PCSP(\mathbf A,\mathbf B)$. The source is NP-hard by
\resultref{Theorem}{thm:tight-cycle-chain}.
For each bit $c$ failure of its constant polymorphism supplies a nonempty
strict relation forbidding the constant $c$ tuple on the weak side.
Imposing both relations on one variable gives the required fixed NO instance.
\end{proof}

For \term{increasing-operation}{increasing polymorphisms}, the criterion
can be stated using symmetric thresholds alone, and the tractable case
also admits polynomial-time search.
If \term{symmetric-threshold}{symmetric thresholds} have bounded arity, the proof just given uses
\resultref{Lemma}{lem:monotone-rotation} directly, with the empty
\term{direction-certificate}{certificate} for every operation. Indeed the maps $f\mapsto(x\mapsto f^{dx})$
give an ordinary minion homomorphism to
$\Pol(\CYCLE_p[n],\NAE_p[|\M(\Z_n)|])$ by the same inclusion of preimages.
The unary identity supplies the promise map. Thus
\resultref{Theorem}{thm:tight-cycle-chain} gives the ordinary
\term{chain-homomorphism}{chain homomorphism} to projections.
If \term{symmetric-threshold}{symmetric thresholds} have unbounded arity, take the relative-interior
rational basic LP solution $w$ and the affine integer solution $a$ on
its support used in~\cite[Section~3]{bgwz}. Sort the variables by their
label-one marginals $(w_v,a_v)$ in lexicographic order and try setting
each suffix to one. Let $L$ clear the denominators of $w$.
For a sufficiently large admitted threshold arity $N$, put $r=N\bmod L$.
The tuple multiplicities $(N-r)w+ra$ are nonnegative integers summing to
$N$ at each constraint, and their label-one marginals are nondecreasing
in the chosen order. Applying the threshold to these tuples gives one
of the tested suffixes and satisfies every weak constraint.

\subsection{Rainbow colouring}\label{sec:rainbow}
All seven hypergraph hardness statements below follow from
\term{chain-homomorphism}{chain homomorphisms} with finite parameters,
and the reductions have \term{logspace}{LOGSPACE} \term{decoder}{search decoders}.
They also hold for edges with distinct vertices,
by \resultref{Lemma}{lem:distinct-vertices}.

A rainbow $c$-colouring uses all $c$ colours on every edge.
Guruswami and Sandeep asked whether a proper two-colouring is hard to find
for a rainbow six-colourable, seven-uniform hypergraph~\cite[Section~5]{gs}.
Write $U_{r,c}$ for the rainbow relation.
\begin{corollary}\label{thm:rainbow}
Let $2\le c\le r$ and $q\ge2$. Then
$\PCSP(U_{r,c},\NAE_r[q])$ is in P when $c=r$ and is NP-hard when $c<r$.
\end{corollary}
Any nonconstant map from $[c]$ to $[q]$ witnesses validity.
When $c=r$, each colour occurs once, so
\resultref{Lemma}{lem:fixed-count} applies. When $c<r$, take a word of
length $r-1$ containing all $c$ colours and repeat it periodically. Every
$r$-window still contains all $c$ colours, and
\resultref{Lemma}{lem:prime-lift} gives hardness.
For $(r,c,q)=(7,6,2)$ the word $123456$ gives the source map and height $12$. Guruswami and Sandeep proved the two-colour-output cases
through uniformity six and exhibited polymorphisms with no fixing set
of bounded size at $(7,6,2)$~\cite[Theorem~2 and Proposition~17]{gs}.
For even $r\ge4$, Guruswami and Lee proved hardness for rainbow
$(r/2)$-colourable inputs and every fixed output palette
\cite[Corollary~1.2]{gl}.
Brakensiek and Guruswami obtained hardness for the $(r-1)$-rainbow promise
for every $r\ge3$ and fixed output palette under their induced V Label
Cover conjecture~\cite[Theorem~1.2 and footnote~6]{bgquest}.

\subsection{Strong colouring with a spare colour}\label{sec:strong}
A strong $c$-colouring assigns distinct colours to the $r$ vertices of each
edge. Write $I_{r,c}$ for this relation.
\begin{corollary}\label{thm:strong}
For $c\ge r\ge2$, the template $(I_{r,c},\NAE_r[q])$ is valid exactly when
$c\le q(r-1)$. Among valid parameters, proper $q$-colouring is in P at
$c=r$ and is NP-hard at $c>r$.
\end{corollary}
Each fibre of a colour map must have size at most $r-1$, and this is
sufficient. At $c=r$, each colour occurs once, so use
\resultref{Lemma}{lem:fixed-count}. At $c>r$, periodically repeat
$r+1$ distinct colours; every $r$-window is injective. Apply
\resultref{Lemma}{lem:prime-lift}.
In particular the word $123456$ proves the five-uniform,
strong-six-colour case, with height $8$ for Boolean output.
The one-spare-colour cases were posed by Brakensiek and Guruswami
\cite[Conjecture~1.2]{bg}. Their Theorem~1.3 gives a bound of
$\lceil3r/2\rceil$ strong colours for Boolean output when $r\ge4$ and proves
the $r+1$ bound for $r=3,4$. At $r=2,c=3,q=2$ the promise fails the fibre test.

\subsection{At least a prescribed number of colours}\label{sec:distinct}
Austrin, Bhangale and Potukuchi studied colourings with at least $t$
distinct colours on every edge and proved hardness in quantitative ranges
of the parameters~\cite[Theorem~1.7 and Corollary~1.8]{abp}.
Write $D_{r;c,t}$ for this strong relation.
\begin{corollary}\label{thm:distinct}
For $2\le t\le\min(c,r)$, the template $(D_{r;c,t},\NAE_r[q])$ is valid
exactly when $c\le q(t-1)$. Among valid parameters, $c=t=r$ gives a
polynomial algorithm and every other case is NP-hard.
\end{corollary}
A fibre of size $t$ can contain the colours of an entire strong edge;
fibres of size at most $t-1$ therefore characterize validity.
If $t<r$, periodically repeat a word of length $r-1$ containing $t$
colours. If $t=r<c$, periodically repeat $r+1$ distinct colours.
In either case all $r$-windows are legal, so
\resultref{Lemma}{lem:prime-lift} applies. At $c=t=r$, each colour occurs
once and \resultref{Lemma}{lem:fixed-count} applies.
For example, $D_{5;4,3}$ already contains the known hard rainbow promise
$U_{5,4}$ for Boolean output~\cite[Theorem~2]{gs}.

\subsection{Sparse cyclic Boolean relations}\label{sec:sparse}
Let $r=2m+1\ge5$. The strong relation $C_r$ consists of the rotations of
$1^m0^{m+1}$ and its bitwise complement. Its $2r$ words specify one cyclic
interval of ones, of length $m$ or $m+1$.
\begin{corollary}\label{thm:sparse}
For every odd $r\ge5$ and $q\ge2$, $\PCSP(C_r,\NAE_r[q])$ is NP-hard.
\end{corollary}
Repeat $0^m1^m$ periodically. Each length-$r$ window duplicates its first
letter at the cyclic join and is therefore in $C_r$. Its period $r-1$ is
coprime to $r$, so \resultref{Lemma}{lem:prime-lift} applies.
For the ten-tuple relation $R_5=C_5$, at $q=2$ the height is $8$.
Austrin, H\aa stad and Martinsson discuss both the folded SAT problem and
this ordinary ten-tuple PCSP in \cite[Section~8.1]{ahm}.
Banakh, Barsukov and Nakajima derive hardness for the latter under Rich
2-to-1~\cite[discussion following Corollary~1.14]{bbn}. The corollary
concerns the ordinary PCSP.

The same argument allows more general restrictions on runs. Let the
allowed Boolean words have Hamming weight in
$[\ell,u]\subseteq[1,r-1]$, and let the number of cyclic runs of ones
belong to $J\subseteq\{1,\ldots,\lfloor r/2\rfloor\}$. Assume the relation
is nonempty and put $t=\min J$. The feasible integer weights are exactly
$[\ell,u]\cap[t,r-t]$, since $j$ runs require at least $j$ zeros and $j$
ones, and these bounds suffice. If only one weight occurs, use
\resultref{Lemma}{lem:fixed-count}. Otherwise choose consecutive feasible
weights $k,k+1$. Arrange $k$ ones and $r-1-k$ zeros in a circular word with
$t$ runs of each, and repeat it. Every $r$-window duplicates one letter,
preserves the run count, and has weight $k$ or $k+1$.
\resultref{Lemma}{lem:prime-lift} proves hardness.

\subsection{Linearly ordered triples}\label{sec:lo}
Let $\LO_c$ consist of the triples on $\{0,\ldots,c-1\}$ whose maximum
occurs once. One may ask for either a proper colouring or a colouring
with a unique maximum on every edge.
\begin{corollary}\label{thm:lo}
For $3\le c\le q$, both $\PCSP(\LO_c,\NAE_3[q])$ and
$\PCSP(\LO_c,\LO_q)$ are NP-hard, with height $2q$.
\end{corollary}
Repeat the word $0012$. Each three-letter window omits one position of
this word: omitting $2$ leaves a unique $1$, and every other omission
leaves a unique $2$. Thus the period-four word gives the source map for
both targets, so \resultref{Theorem}{thm:tight-cycle-chain} applies. The order-preserving injection into $[q]$, with its usual
order, witnesses validity. For proper output, $c=2$ is polynomial by
\resultref{Lemma}{lem:fixed-count}, since each triple contains exactly
one occurrence of the higher label. For $c\ge2$, the triples $(a,a,b)$,
$a<b$, force a colour map to be injective, so validity requires $q\ge c$.

Filakovsk\'y et al. proved the case $\LO_3\to\LO_4$
\cite[Theorem~1.1]{fnotw}. Krokhin and Vagnozzi proved hardness for
$\LO_2\to\LO_3$~\cite[Theorem~1]{kv}. Iterating the gadget in their proof
of Corollary~29 gives hardness for $\LO_c\to\LO_{c+1}$
for every $c\ge2$~\cite[Theorem~1.13]{bbn}.
For $c\ge4$ and ordered output there is also a reduction from
$\PCSP(K_{c-1},K_{q-1})$~\cite[p.~34:3, footnote~2]{fnotw}:
\[
 \exists z\;R(z,z,x)\land R(z,z,y)\land R(x,y,z)
\]
defines the complete graph on the nonminimum colours of $\LO_c$, with
the minimum colour isolated. Since $K_3\to K_{c-1}$, the graph hardness
of Fei, Minzer and Wang~\cite[Corollary~1.7]{fmw} already gives the
ordered-output decision result for $c\ge4$.
At $c=3$ the graph is $K_2$, and for a proper-colouring
target the same formula permits $x=y$. The period-four source applies in
both situations. Banakh, Barsukov and Nakajima obtained the ordered-output
hardness under Rich 2-to-1~\cite[Corollary~1.14]{bbn}.
For every uniformity $r\ge4$ and $q\ge3$, Nakajima et al.\ proved hardness
of finding a conflict-free $q$-colouring of a linearly ordered
three-colourable hypergraph~\cite[Theorem~17]{nvwz}. This also implies
hardness for ordered output in those uniformities whenever $3\le c\le q$.

\subsection{Capacity-constrained colourings}\label{sec:capacity}
Write $R_{k:r}^{(c)}$ for the relation in which a colour occurs at most
$b=k-1$ times. Assume $1\le b<r$. The relation is nonempty exactly when
$r\le cb$.
\begin{corollary}\label{thm:capacity}
In the nonempty case, $(R_{k:r}^{(c)},\NAE_r[q])$ is valid exactly when
$c\le q\lfloor(r-1)/b\rfloor$. Among valid parameters, $r=cb$ gives a
polynomial algorithm and $r<cb$ gives NP-hardness.
\end{corollary}
A fibre containing $j$ colours can fill an edge exactly when $jb\ge r$;
this proves the validity criterion. At $r=cb$, every colour occurs
exactly $b$ times, so \resultref{Lemma}{lem:fixed-count} applies.
If $r<cb$, choose $r+1$ letters with each colour occurring at most $b$
times, and repeat this word. Every $r$-window deletes one position and
therefore respects the capacities. Apply
\resultref{Lemma}{lem:prime-lift}.
The case $k=2$ is strong colouring. Banakh, Barsukov and Nakajima use this
colouring template in their dichotomy for vertex-coloured monochromatic
cliques. Their hardness direction assumes Rich 2-to-1
\cite[Lemma~1.6 and Theorem~1.7]{bbn}.

\subsection{Discrepancy one}\label{sec:disc}
For $r=2m+1\ge3$, let $W_r$ have vertex set $\{0,1\}$ and the single
$r$-ary relation $\{x\in\{0,1\}^r:\sum_{i=1}^r x_i\in\{m,m+1\}\}$.
Thus the two colour counts differ by one.
\begin{corollary}\label{thm:disc}
For every odd $r\ge3$ and $q\ge2$, $\PCSP(W_r,\NAE_r[q])$ is NP-hard.
\end{corollary}
The periodic word $0^m1^m$ again has only legal length-$r$ windows, now
with arbitrary orders also allowed in the relation. Apply
\resultref{Lemma}{lem:prime-lift}. A single prescribed weight $0<k<r$,
including exact balance at even arity, instead gives the polynomial
algorithm of \resultref{Lemma}{lem:fixed-count}.
For Boolean output, the hardness was proved by Austrin, Guruswami and
H\aa stad~\cite[Theorem~1.2]{agh}. For $r=3$, hardness for every fixed
output palette is the theorem of Dinur, Regev and Smyth~\cite{drs}.
This case also admits a Barto--Kozik certificate
\cite[proof of Theorem~1]{wrochna}\cite[Example~5.6]{ko}.
For triples, Fei, Minzer and Wang proved the stronger statement that
for every fixed $0<\delta\le1/2$ it is NP-hard to distinguish a two-colourable
hypergraph from one with no independent set of relative size at least
$\delta$~\cite[Corollary~1.10]{fmw}.
Guruswami and Lee proved hardness for even-uniform
discrepancy two and stated the odd-uniform discrepancy-one extension under
a $d$-to-1 assumption, omitting its proof
\cite[Corollary~1.3 and footnote~1]{gl}. The perfect-completeness
$4$-to-$1$ theorem supplies this assumption with $d=4$~\cite[Theorem~1.6]{fmw}.
Bhattiprolu, Guruswami and Lee obtained a conditional hardness result for
near-discrepancy-one promises at large odd arities and an unconditional
one for discrepancy two at even arities, both with Boolean
output~\cite[Theorems~2 and~3]{bgl}.
\appendix
\clearpage
\section{Two proofs of \resultref{Theorem}{thm:tight-cycle-chain}}\label{app:tight-cycle}
In this section we prove the tight-cycle theorem for every prime $p$.
The \hyperref[rel:alternative]{continuous proof} represents polymorphisms
by equivariant Lipschitz maps from powers of the circle to a fixed sphere.
The \hyperref[tc:combinatorial]{combinatorial proof} chooses terminal
coordinates on a finite clock and proves their intersection by cyclic covering.

\subsection{Continuous proof}\label{rel:alternative}
In this section we factor the chain homomorphism of \resultref{Theorem}{thm:tight-cycle-chain}
through Lipschitz maps. We give the factorization first and prove the
coordinate-selection theorem at the end of the section.

\paragraph{The graph case.}
Give the circle $\mathbb T=\mathbb R/\mathbb Z$ its shortest-arc distance,
each power $\mathbb T^I$ the maximum of the coordinate distances, and
the unit sphere $S^q\subseteq\mathbb R^{q+1}$ Euclidean distance.
Fix a Lipschitz constant $C$ for all arities. Consider all $C$-Lipschitz
maps $F:\mathbb T^I\to S^q$ satisfying the antipodal identity
\[
                 F(x+\tfrac12\mathbf1)=-F(x).
\]
Coordinate substitution makes these maps a minion, and this minion
admits a chain homomorphism to projections.

To use this for $(C_L,K_k)$, we would like to assign such a map to each
polymorphism and preserve minors exactly. For $k\ge5$ no such minion
homomorphism exists (\resultref{Proposition}{rel:strict}). Keep the same
maps and allow $G$ to be a $\pi$-minor of $F$ whenever their values
make an angle of at most $90^\circ$, that is,
\[
       \langle F(x\circ\pi),G(x)\rangle\ge0
       \qquad\text{for every }x\in\mathbb T^J,\quad \pi:I\to J .
\]
For the first arrow, place vertex $2j\bmod L$ at $j/L$ on the circle,
as in \resultref{Figure}{fig:five-cycle-clock} for $C_5$. At $x$ take
the normalized difference of the color distributions near $x$ and near
its antipode. Their supports are disjoint, and taking a minor can only
remove available colors. Thus the difference changes by at most a right
angle, giving a homomorphism to the relaxed minion. For the second
arrow, put on each face list those terminal coordinates whose individual
half-turn changes a sphere observation appreciably on average.
If the lists had empty intersection, we could assign every terminal
coordinate to a face missing it. Borsuk--Ulam on the boundary of a cube
forces one of these blocks to move an observation. A Lipschitz estimate
then puts a coordinate of that block on its own face list.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[
  line cap=round, line join=round,
  vertex/.style={circle, draw=cycleink, fill=white, line width=.7pt,
                 inner sep=0pt, minimum size=5mm, font=\sffamily\small},
  incident/.style={draw=cycleteal, line width=1.9pt}]
\definecolor{cycleink}{HTML}{263640}
\definecolor{cycleteal}{HTML}{177268}
\definecolor{antipodeorange}{HTML}{AF521F}

\foreach \panel/\heading in {0/Cycle order,1/Clock order}{
  \begin{scope}[xshift=\panel*6cm]
    \node[text=cycleink, font=\sffamily\bfseries] at (0,2.03) {\heading};
    \draw[cycleink!32, line width=.6pt] (0,0) circle (1.52);
    \foreach \j in {0,...,4}{
      \pgfmathtruncatemacro{\vertexlabel}{mod((1+\panel)*\j,5)}
      \coordinate (v\vertexlabel) at ({90-72*\j}:1.52);
    }
    \draw[cycleink, line width=.9pt] (v1)--(v2)--(v3)--(v4);
    \draw[incident] (v1)--(v0)--(v4);
    \ifnum\panel=1
      \draw[antipodeorange, densely dashed, line width=.8pt] (v0)--(0,-1.52);
      \fill[antipodeorange] (0,-1.52) circle (1.7pt);
      \node[below, text=antipodeorange, font=\sffamily\small]
        at (0,-1.61) {antipode of 0};
    \fi
    \foreach \j in {0,...,4} {\node[vertex] at (v\j) {\j};}
  \end{scope}
}
\draw[-{Stealth[length=2.4mm]}, cycleink!70, line width=.8pt]
  (2.05,0)--(3.95,0);
\end{tikzpicture}
\space
\caption{The highlighted edges in both drawings of $C_5$ join $0$ to
its neighbors $1$ and $4$. In clock order, the dashed diameter ends
at the midpoint of the short arc between those neighbors.}
\label{fig:five-cycle-clock}
\end{figure}

\paragraph{What changes for odd primes.}
Replace the half-turn by simultaneous rotation through $1/p$ of a turn.
A sphere value now has one row for each of the $p$ phases and one column
for each color. Rotation cycles the rows. Under a minor, every phase
minimizing a given column must still minimize that column. The vectors
along a chain share a minimizing phase in each column, which keeps
their convex hull away from zero. The half-turn test
becomes a $1/p$-turn test, and the interval of signed depths becomes
a star with $p$ arms.

\subsubsection{Lipschitz maps and their minors}
In this section we state the geometric condition that gives a chain
homomorphism for both relaxations. Throughout, $q$ is the dimension of the target
sphere and $C$ is independent of arity.

\begin{definition}[Lipschitz maps]\label{rel:def:lip}
A map $F:X\to Z$ is $C$-Lipschitz if $d_Z(F(x),F(y))\le C\,d_X(x,y)$
for all $x,y\in X$. Fix a prime $p$ and an orthogonal transformation
$T$ with $T^p=\mathrm{id}$ such that $T^a$ has no fixed point on
$S^q$ for $1\le a<p$. For finite nonempty $I$, let $\LipMin[p,q\mid C](I)$
consist of the $C$-Lipschitz maps $F:\mathbb T^I\to S^q$ satisfying
\[
                  F(x+\tfrac1p\mathbf1)=TF(x).
\]
We use the metrics above and take $C$ for which the family is nonempty.
\end{definition}

\begin{proposition}[Ordinary minors]\label{rel:ordinary}
The maps $\LipMin[p,q\mid C]$ form a minion under $F^\pi(x)=F(x\circ\pi)$.
\end{proposition}
\begin{proof}
Coordinate substitution is $1$-Lipschitz in the maximum metric, commutes
with simultaneous rotation, and respects identity and composition.
\end{proof}

\begin{corollary}[Ordinary chains]\label{rel:ordinary-lists}
If $h>q$, then $\LipMin[p,q\mid C]$ admits an
$(h,D)$-chain homomorphism to projections for some finite $D$.
\end{corollary}
\begin{proof}
Evaluating an ordinary chain on the pullbacks of a common terminal input
gives a single unit vector. Apply \resultref{Theorem}{rel:lists} below
with distance one from zero.
\end{proof}

\begin{definition}[Relaxed minion]\label{rel:def:minion}
A relaxed minion has a set of operations for each finite nonempty
coordinate set $I$ and, for each $\pi:I\to J$, a relation
$f\mathrel{[\pi]}g$ between $I$-ary and $J$-ary operations. We require
$f\mathrel{[\mathrm{id}]}f$. A homomorphism preserves arities and
these relations. In an ordinary minion, $f\mathrel{[\pi]}g$ means $g=f^\pi$.

A relaxed chain requires $f_i\mathrel{[\pi_{ij}]}f_j$ for every $i<j$,
where $\pi_{ij}$ is the composite coordinate map. Thus every subchain
is again a relaxed chain. A chain homomorphism to projections assigns
bounded lists to chains of $h$ rows, with intersecting transported face
lists on every relaxed chain of $h+1$ rows.
\end{definition}

\begin{definition}[Relaxed minors of Lipschitz maps]\label{rel:def:rel-lip}
Write $\LipMin^{\mathrm{rel}}[p,q\mid C]$ for the same sphere maps with
the following minor relations. For $p=2$ take $T=-\mathrm{id}$ and put
$F\mathrel{[\pi]}G$ if $\langle F(x\circ\pi),G(x)\rangle\ge0$ for every $x$.

For odd $p$ and $k\ge2$ colors, take the unit sphere of the real
$p$-by-$k$ matrices whose row and column sums are zero. Its dimension is
$q=(p-1)(k-1)-1$. Cyclic row shift acts freely, since a matrix fixed by
a nontrivial shift has equal rows and hence is zero. Put
$F\mathrel{[\pi]}G$ if for every $x$ and every color $c$,
\[
    \underset{a\in\Z_p}{\arg\min}\, F(x\circ\pi)_{a,c}
    \ \subseteq\
    \underset{a\in\Z_p}{\arg\min}\, G(x)_{a,c}.
\]
\end{definition}

\begin{theorem}[Relaxed chains]\label{rel:lists}
If $h>q$, then $\LipMin^{\mathrm{rel}}[p,q\mid C]$
admits an $(h,D)$-chain homomorphism to projections for some finite $D$.
More generally, the conclusion holds for any minor relations on
$\LipMin[p,q\mid C]$ satisfying the following condition. There is a
$\rho>0$ such that for every relaxed chain of at most $h+1$ rows,
with last row $r$, and every $x\in\mathbb T^{I_r}$,
\begin{equation}\label{rel:eq:margin}
 \operatorname{dist}\!\left(0,\operatorname{conv}
        \{F_j(x\circ\pi_{jr}):j\text{ in the chain}\}\right)\ge\rho .
\end{equation}
Here $D$ depends only on $p,q,C,h,\rho$. The list can be chosen by
measuring the mean change when one terminal coordinate turns by $1/p$.
\end{theorem}

The bound $h>q$ suffices for hardness.\footnote{Using the boundary
of a product of $h+1$ disks gives the sharper bound $2h+1>q$.
Keeping the same $1/p$-turn test then requires an additional degree argument.}

For the stated relaxed minors, the margin follows directly.
For $p=2$ the transported unit vectors have pairwise nonnegative inner
products. Any convex combination with weights $\lambda_j$ has squared
norm at least $\sum_j\lambda_j^2\ge1/(h+1)$.

For odd $p$, fix a terminal input and choose a minimizing phase $a_c$
in each column of the first matrix. It minimizes that column in every
transported matrix $U$. The linear functional $U\mapsto-\sum_c U_{a_c,c}$
therefore agrees on these matrices with $-\sum_c\min_a U_{a,c}$.
The latter function is strictly positive on the unit sphere: every
column sums to zero and some column is nonzero. By compactness it has
a positive minimum. The linear functional has norm at most $\sqrt{k}$,
so the same positive distance bound holds for every chain, after
dividing this minimum by $\sqrt{k}$.

\subsubsection{From the tight cycle to the sphere}
In this section we construct the first homomorphism by placing the tight-cycle vertices
on the circle. The colors attainable near each input determine its
sphere value and control how it changes under a minor.

\begin{proposition}\label{rel:representation}
Let $L>1$ satisfy $L\equiv1\pmod p$ and suppose
$\CYCLE_p[L]\to\NAE_p[k]$. With $q=(p-1)(k-1)-1$ and some
$C=C(p,k,L)$, there is a homomorphism of relaxed minions
\[
 \Pol(\CYCLE_p[L],\NAE_p[k])\longrightarrow\LipMin^{\mathrm{rel}}[p,q\mid C].
\]
\end{proposition}
\begin{proof}
Place vertex $pj\bmod L$ at the point $j/L$ of $\mathbb T$. Measure
distances temporarily in units of the spacing $1/L$. Every point is
within $1/2$ of a vertex. Choose a radius $r=(1+1/p)/2$, and write
$B(t)$ for the cycle vertices at distance strictly less than $r$ from $t$
in these units.

Any choice of one vertex from each $B(t-a/p)$, in phase order
$a=0,\ldots,p-1$, forms a tight-cycle tuple. Indeed, write $L=p\ell+1$.
The ideal backward step is $L/p=\ell+1/p$ spacings. The actual step
is an integer differing from it by strictly less than $2r=1+1/p$,
so it is $\ell$ or $\ell+1$. Around one turn the steps sum to $L$,
including the return step, so exactly one is longer. The labels thus
increase by $1$ except for a single increment $1-p$.

For a polymorphism $f$, its color classes $f^{-1}(c)$ are now finite
subsets of $\mathbb T^I$. Give color $c$ the weight
$\max\{0,r-\operatorname{dist}_\infty(x,f^{-1}(c))\}$, using the same
spacing units and weight zero for an empty class. A tuple of nearest
vertices gives some color weight at least $r-1/2$. Each weight is
$L$-Lipschitz in the unit-circle metric, so normalizing them to sum to
one gives a probability vector $P_f(x)$ with an arity-independent
Lipschitz bound. Its support is exactly the palette $f(\prod_i B(x_i))$.

Let $P$ have rows $P_f(x-\tfrac ap\mathbf1)$, $a\in\Z_p$. Every column
has a zero. A color present at every phase would have witnesses
forming a tight-cycle tuple in each coordinate, with constant output.
Subtract the mean row from each row and normalize to unit norm. This
gives $\Phi(f)(x)$ on the sphere of matrices with zero row and column
sums. The centered norm is bounded away from zero: on the compact
set of such probability tables it could vanish only if all rows
were equal, which is incompatible with a zero in each column.
Thus $\Phi(f)$ is Lipschitz with a bound depending only on $p,k,L$.
Translation by $1/p$ shifts row $a$ to row $a+1$. For $p=2$ the rows
are negatives of one another, so this shift is the antipodal map.

For a minor $f^\pi$, every witness of a color at $x$ pulls back to a
witness of the same color at $x\circ\pi$. Thus every zero in the
table for $f$ persists in the table for $f^\pi$. For odd $p$, the
zero entries in each column are exactly its minimizing phases, and
centering and normalization preserve those minimizers. For $p=2$ the two rows
of $P$ have disjoint supports. In their difference, a surviving color
therefore has the same sign before and after taking the minor.
The products of corresponding entries of the two sphere values are
nonnegative, so their dot product is nonnegative.
\end{proof}

\begin{proof}[Continuous proof of \resultref{Theorem}{thm:tight-cycle-chain}]
Take $h=k(p-1)>q=(p-1)(k-1)-1$.
\resultref{Proposition}{rel:representation} and \resultref{Theorem}{rel:lists}
give the two arrows
\[
 \Pol(\CYCLE_p[L],\NAE_p[k])
 \xrightarrow{\ \text{homomorphism}\ }\LipMin^{\mathrm{rel}}[p,q\mid C]
 \xrightarrow{\ \text{chain homomorphism}\ }\PP .
\]
Assign each source chain the list of its image. Taking a face commutes
with the first arrow and leaves the transport maps unchanged, so these
lists intersect as required. The constant-tuple constraint is a fixed
\textup{NO} instance for $\NAE_p[k]$, and
\resultref{Theorem}{thm:minion-reduction} gives the stated reduction and
search decoder.
\end{proof}

\subsubsection{The obstruction to preserving minors exactly}
In this section we prove the obstruction motivating the relaxed relation.
Exact preservation of minors and a common Lipschitz bound would identify
the images of the two binary projections.

\begin{proposition}\label{rel:strict}
Suppose $p=2$ and $k\ge5$, or $p$ is an odd prime and $k\ge3$.
For the lengths $L$ of \resultref{Theorem}{thm:tight-cycle-chain} there is no ordinary minion
homomorphism from $\Pol(\CYCLE_p[L],\NAE_p[k])$ to equivariant
$C$-Lipschitz maps $\mathbb T^I\to S^q$ with ordinary coordinate
substitution, for any fixed $C,q$ and free cyclic action on the sphere.
\end{proposition}
\begin{proof}
We first join the two binary projections by recoloring one off-diagonal
entry at a time in a smaller template. For $p=2$, precomposition with
a $3$-coloring of $C_L$ and inclusion of five colors into $K_k$ let us
use $\Pol(K_3,K_5)$. View its binary operations as $3$-by-$3$ tables,
numbering the colors from zero.
Starting with the row projection, recolor the off-diagonal cells of
row zero with color $3$ and those of row one with color $4$, one cell
at a time. Now recolor columns zero, one, and two in order with their
column indices. Each change is proper, since the new color is confined
to the row or column being filled.

For $p\ge3$, alternating two colors around the cycle gives a map
$\CYCLE_p[L]\to\NAE_p[2]$: even across the closing edge, three
consecutive vertices cannot all have the same color. Including three
colors into $[k]$ now lets us use $\Pol(\NAE_p[2],\NAE_p[3])$.
Keep the values at $00,11$ equal to $0,1$ and change the pair of
values at $01,10$ along
\[
              (0,1),\quad (2,1),\quad (2,0),\quad (1,0).
\]
Each table is a polymorphism. A tuple of Boolean pairs nonconstant in
both coordinates contains either $00,11$ or $01,10$, and each opposite
pair receives distinct colors.

Let $a,b$ be consecutive tables differing at $(u,v)$, where $u\ne v$.
Define $H_n(x,y,z_1,\ldots,z_n)$ to use table $b$ when an odd number
of the switches $z_j$ equal $v$, and table $a$ otherwise. This is a
polymorphism in either case. A constant output on a relation tuple
would already be constant for one table: away from $(u,v)$ they agree,
and at every occurrence of $(u,v)$ the chosen color would be the
same. In particular $H_1(x,y,x)=a(x,y)$ and $H_1(x,y,y)=b(x,y)$.

An exact homomorphism as in the statement would, by composition, give
one on the smaller template. Denote it by $\Phi$. Equal switch pairs
cancel in $H_n$. Fix the first two circle inputs
and subdivide an arc from $z_0$ to $z_m$ into $m$ equal steps.
By exact minor preservation, evaluating $\Phi(H_{2m+1})$ with the
two switch lists
\[
 (z_0,z_1,z_1,\ldots,z_m,z_m),\qquad
 (z_0,z_0,\ldots,z_{m-1},z_{m-1},z_m)
\]
gives $\Phi(H_1)$ at $z_0$ and at $z_m$, respectively. The lists are
within one arc step in the maximum metric. The common bound $C$ and
$m\to\infty$ force the two values to agree. Thus the image of $H_1$
ignores its switch, and the two displayed minor identities give
$\Phi(a)=\Phi(b)$.

Following the recolorings identifies the images of the row and column
projections. Both are minors of the unary color inclusion, so its
image takes the same value at every two circle points. A constant
equivariant sphere map would give a fixed point of the free action.
\end{proof}

\subsubsection{From relaxed chains to projections}\label{rel:sec:geometric-proof}
In this section we prove that the face lists intersect whenever $h>q$.
Topology detects a block of coordinates whose turn changes a sphere value.
A Lipschitz estimate detects a single coordinate in that block.

\begin{definition}[Score of a block of coordinates]
Fix a mesh of depths $0,1/N,\ldots,1$, with $N$ chosen below.
On an $h$-row chain $E$, draw a uniform tuple $Y$ on the torus of its
last row. In each earlier row draw independent offsets
$\boldsymbol o_i\in[0,1]^{I_i}$ with uniform entries, independently
of $Y$. Fix one mesh depth $t_i$ for each earlier row. Starting with
$X_{\max E}=Y$, set, for consecutive rows $i<j$ of $E$,
\begin{equation}\label{rel:eq:face-input}
                X_i=X_j\circ\pi_{ij}+t_i\boldsymbol o_i\pmod 1 .
\end{equation}
One test $H$ is one component of $F_i(X_i)$ in a fixed orthonormal
basis of $\mathbb R^{q+1}$, for one row $i$ and one choice of depths.
For a set $B$ of terminal coordinates, let
$H^B$ be the same test with $Y$ replaced by
$Y+\frac1p\mathbf1_B$, keeping all offsets fixed. Put
\[
             I_E(B)=\max_H\mathbb E\,|H^B-H|.
\]
The number of tests depends only on $h,q,N$. The score depends only
on $E$ and $B$, so the same face receives the same scores in every chain.
\end{definition}

\begin{lemma}[Some face detects its block]\label{rel:lem:block-turn}
Consider an $(h+1)$-row chain whose prefixes satisfy~\eqref{rel:eq:margin}.
Partition its terminal coordinates into blocks indexed by the rows,
allowing empty blocks. Delete row $j$ to obtain $E_j$, and let $B_j$
be the inverse image of block $j$ in the last row of $E_j$. If $h>q$,
then $I_{E_j}(B_j)\ge c$ for some $j$, where $c>0$ and $N$ depend
only on $p,q,C,h,\rho$.
\end{lemma}

\begin{proof}
First fix arbitrary offsets on \emph{all} rows. Form a star with $p$
arms indexed by $\Z_p$, each subdivided at the mesh depths, and take
the product of $h+1$ such stars with at least one factor at its tip.
In row $j$ write $t_j$ for the depth and $a_j$ for the arm. At depth
zero the arm can be chosen freely. This space is the join of $h+1$
copies of $\Z_p$, with join weights $t_j/\sum_k t_k$. For $p=2$ it is
the boundary of an $(h+1)$-cube. Adding one to every arm acts freely.

Pull the block labels back to each row, writing $\beta_i(v)$ for the
block of $\pi_{i,h+1}(v)$. For completed arm choices, the input of row
$i$ has entries
\begin{equation}\label{rel:eq:arm-input}
 x_i(v)=\frac{a_{\beta_i(v)}}p+
          \sum_{k=i}^{h+1}t_k o_{k,\pi_{ik}(v)}\pmod 1 .
\end{equation}
At each vertex let $i$ be the first positive-depth row. Copy its arm
to all zero-depth rows and label the vertex by $F_i(x_i)$. Simultaneous
rotation of the arms applies $T$ to the label.

We claim that, for some vertex and completion, increasing one
zero-depth arm $a_j$ by one changes $F_i(x_i)$ by at least a fixed
$\delta>0$. To see this, take a product cell and choose one arm for
each factor, using its arm in the cell whenever that factor can have
positive depth. At the lower-depth corner let $k$ be the first positive
row and $y=x_k$ its input on the chosen arms. At any vertex of the
cell its first positive row satisfies $i\le k$. Change the copied arms
of its zero-depth rows to the chosen ones. This takes at most
$h\lfloor p/2\rfloor$ single turns in either direction. A backwards
turn has the same absolute change as the forward turn from its endpoint.
Then lower the depths to the corner. Each argument changes by at most
$(h+1)/N$, since every offset lies in $[0,1]$. The resulting input in
row $i$ is $y\circ\pi_{ik}$, as all depths before $k$ now vanish.

Choose $\delta$ and $N$ so that
$h\lfloor p/2\rfloor\delta+C(h+1)/N<\rho$. If every single turn
had change less than $\delta$, each vertex label would be within
$\rho$ of its corresponding $F_i(y\circ\pi_{ik})$. By the common-input
margin~\eqref{rel:eq:margin}, the convex hull of the cell's labels
would miss zero. Multilinearly interpolate the vertex labels on each
product cell and normalize. These maps agree on common faces and give
an equivariant map from the join to $S^q$. The join is
$(h-1)$-connected, and $S^q$ is free of dimension $q<h$, contrary to
Dold's theorem~\cite{Dold} (see also \cite[Theorem~5.14]{HSSZ09}).
This proves the claim.

Now draw all offsets independently and uniformly. There are boundedly
many choices of depths, arms, turned row $j$, and scalar component.
For every draw one of these choices gives an absolute change at least
$\delta/\sqrt{q+1}$. Hence one fixed choice has mean change at least
some $c>0$ depending only on the stated parameters.

For this choice let $k$ be the first row of depth one. It is at or
after the observed row $i$. In~\eqref{rel:eq:arm-input}, $x_k$ is a
uniform tuple independent of the offsets before $k$, since it contains
the full independent offset $\boldsymbol o_k$. Turning $a_j$ shifts
this same tuple by $1/p$ precisely on block $j$ in row $k$. Delete row
$j$, whose depth is zero. Use the prescribed depths in
\eqref{rel:eq:face-input} up to row $k$, and choose any unused depths.
If $k$ is now terminal, $X_k=Y$ is uniform. Otherwise $t_k=1$, so its
full offset again makes $X_k$ uniform. Turning $B_j$ in $Y$ induces
exactly the same shift in row $k$, and both evaluations use the same
earlier offsets. Thus the pair of values at row $i$ has the law of
$(H,H^{B_j})$ on the face $E_j$. Its mean change is at least $c$.
\end{proof}

\begin{lemma}[A block turn detects a coordinate]\label{rel:lem:influence}
Let $H$ be real and $L$-Lipschitz on a finite product of unit circles
and unit intervals with the maximum metric. Give the circles circumference
one and all coordinates independent uniform measure. For $p\ge2$ an
integer and $B$ a set of circle coordinates, put
\[
 I_B=\mathbb E\bigl|H(Y+\mathbf1_B/p)-H(Y)\bigr|,
 \qquad b_j=I_{\{j\}} .
\]
Then $\sum_j b_j\le L/p$. For every $c>0$ there is
$\tau=\tau(p,L,c)>0$ such that $I_B\ge c$ implies $b_j>\tau$
for some $j\in B$.
\end{lemma}
The threshold assertion also follows from Austin's junta theorem~\cite[Theorem~1.1]{Austin16}.
Pull circle coordinates back to $[0,1]$ and approximate $H$ in $L^1$ to
error less than $c/4$ by a function of a bounded set $J$ of coordinates.
Turning $B\setminus J$ changes $H$ in mean by less than $c/2$, so
$I_B\le c/2+\sum_{j\in B\cap J}b_j$. We give a direct proof of both estimates.
\begin{proof}
The maximum metric gives $\sum_j|\partial_j H|\le L$ almost everywhere
by testing the signs of the derivatives. Integrating along each
coordinate turn gives $b_j\le p^{-1}\mathbb E|\partial_j H|$, proving
the sum bound. We may take $L>0$ and $B\ne\varnothing$.

Choose a multiple $m$ of $p$ with $4L/m<c/2$. In each coordinate
divide into $m$ equal bins. Move one bin left or right with probability
$1/4$ each, keeping the bin otherwise and retaining outward steps at
interval endpoints. Average uniformly within the resulting bin.
The product averaging operator $S$ moves no coordinate farther than
$2/m$, so $\|H-SH\|_\infty\le2L/m$.

We claim $\|Sf\|_2\le\|f\|_r$ for some $1<r<2$ depending only on $m$.
The two bin matrices $K$ are symmetric, lazy and connected, so their
$L^2$ norms on mean-zero vectors are bounded by some $\sigma<1$.
By positivity and homogeneity it suffices in one coordinate to consider
bin values $v\ge0$ of mean one, hence $v\le m$. Taylor's inequality
for $x^r$ at $1$, using $(x^r)''\ge r(r-1)m^{r-2}$ on $(0,m]$, gives
\[
 \|v\|_r^2=(\mathbb E v^r)^{2/r}
 \ge 1+(r-1)m^{r-2}\operatorname{Var}(v)
 \ge \|Kv\|_2^2
\]
when $r$ is close enough to $2$ that $(r-1)m^{r-2}\ge\sigma^2$.
Bin averaging contracts $L^r$ by Jensen. Iterating the one-coordinate
bound using the mixed-norm Minkowski inequality proves the claim.

Write $T_j$ for the coordinate turn, $P_j=p^{-1}\sum_{a=0}^{p-1}T_j^a$
for its orbit average, and $G=SH$. Since $p\mid m$, $T_j$ commutes
with $S$. Telescoping the powers of $T_j$ gives
\[
 2\|G-P_jG\|_2\le(p-1)\|G-T_jG\|_2
 \le(p-1)\|H-T_jH\|_r
 \le(p-1)(L/p)^{1-1/r}b_j^{1/r}.
\]
The $P_j$ are commuting orthogonal projections. Their product over $B$
is fixed by the block turn, and its successive averaging differences
are orthogonal. Consequently
\[
 I_B\le 4L/m+2\Bigl(\sum_{j\in B}\|G-P_jG\|_2^2\Bigr)^{1/2}
 \le 4L/m+(p-1)(L/p)^{3/2-1/r}
             \bigl(\max_{j\in B} b_j\bigr)^{1/r-1/2},
\]
where we used $\sum_j b_j\le L/p$. The last exponent is positive,
so choosing $\tau$ sufficiently small proves the assertion.
\end{proof}

\begin{proof}[Proof of \resultref{Theorem}{rel:lists}]
Each scalar test in~\eqref{rel:eq:face-input} is $hC$-Lipschitz for
the maximum metric on its independent inputs. By
\resultref{Lemma}{rel:lem:influence}, there is a uniform threshold
$\tau>0$ such that any block of score at least $c$ contains a coordinate
$v$ with $I_E(\{v\})>\tau$. Only boundedly many singletons exceed
this threshold for each test, and there are boundedly many tests.
Assign $E$ the list of all such coordinates in its last row.

If the transported lists on an $(h+1)$-row chain had empty
intersection, assign each terminal coordinate to a face whose
transported list misses it. The resulting blocks have
$B_j$ disjoint from the list on $E_j$ for every $j$, contradicting
\resultref{Lemma}{rel:lem:block-turn}. Every list is nonempty as well,
by appending a copy of the last row with the identity minor. This gives
the required chain homomorphism.
\end{proof}

\clearpage
\subsection{Combinatorial proof}\label{tc:combinatorial}
In this section we prove the chain condition using only the finite clock.
Each face tests how far one must move to see a given color. Cyclic covering
forces a distance to change when one of the blocks turns, so that block
must meet the list of its face. For $p=2$ the turn is antipodal and the
covering argument is Tucker's lemma.

\subsubsection{Reduction to the clock}\label{tc-sec:sandwich}
In this section we map the clock to the tight cycle and deduce the restriction on the
colors of rotated boxes that we will use throughout the proof.

Fix a prime $p$ and $L>1$ with $L\equiv1\pmod p$, and assume
$\CYCLE_p[L]\to\NAE_p[q]$. Write $s=q(p-1)+1$, the number of rows on
which the face lists must intersect. Arrange $N$ positions in $L$ equal
consecutive blocks around a circle, with the block size a multiple of $p$.
The clock $H$ has vertex set $\Z_N$. A tuple
$(x^0,\ldots,x^{p-1})$ belongs to its relation if every step, including
the last one back to the start, satisfies
\[
 x^{a+1}-x^a\equiv -N/p+e\pmod N
 \qquad\text{for some integer }e\text{ with }|e|\le N/(pL).
\]
Here $a$ is taken modulo $p$. Each step is a backward $1/p$ turn
with an error of at most $1/p$ of a block. For $p=2$ this joins each
position to the closed arc of one block length centered at its antipode.

\begin{lemma}[Clock sandwich]\label{tc-lem:sandwich}
Number the blocks $0,\ldots,L-1$ in cyclic order. Sending block $j$
to $pj\bmod L$ gives a sandwich $H\to\CYCLE_p[L]\to\NAE_p[q]$.
\end{lemma}
\begin{proof}
Write $L=p\ell+1$. A backward $1/p$ turn moves $\ell+1/p$ block
lengths. With the allowed error it moves between $\ell$ and
$\ell+2/p\le\ell+1$ block lengths, so the block index decreases by
$\ell$ or $\ell+1$. The label therefore increases by $1$ or $1-p$
modulo $L$. If $m$ of the $p$ steps have increment $1-p$, closure
gives $p(1-m)\equiv0\pmod L$. Since $p$ is coprime to $L$ and
$0\le m\le p<L$, we have $m=1$. Starting just after that step,
the labels are $p$ consecutive residues, as required. The second
homomorphism is the hypothesis of the theorem.
\end{proof}

Take at least $4p^2s^2$ positions per block.\footnote{To obtain the clock
theorem for a coarser clock, double each block as often as needed.
Rounding $z$ down to $\lfloor z/2\rfloor$ sends each doubled clock to
its predecessor by a homomorphism, since both the prescribed step and
its integral error bound double. Precomposition transfers the lists.}
For $x\in\Z_N^I$, let $B(x)$ be the box of radius $N/(2pL)$ about $x$ in the maximum circle distance. Every clock polymorphism
$f:H^I\to\NAE_p[q]$ satisfies
\begin{equation}\label{tc-eq:palettes}
              \bigcap_{a\in\Z_p} f\bigl(B(x-aN/p)\bigr)=\varnothing ,
\end{equation}
where the shift acts in every coordinate. Indeed, choose one input from
each box. In every coordinate the successive steps, including the
closing step, differ from $-N/p$ by at most twice the box radius, namely $N/(pL)$.
Each column is therefore a clock tuple, so the $p$ outputs cannot all
have the same color.

\begin{theorem}[Clock]\label{tc-thm:chains}
The polymorphisms of $(H,\NAE_p[q])$ admit an $(s-1,d)$-chain homomorphism to the
projections, with $d$ depending only on $p,q,N$.
\end{theorem}

\begin{proof}[Proof of \resultref{Theorem}{thm:tight-cycle-chain}]
Precomposition with the sandwich map
$H\to\CYCLE_p[L]$ preserves minors, so \resultref{Theorem}{tc-thm:chains}
gives the required chain homomorphism, and
\resultref{Theorem}{thm:minion-reduction} gives the reduction and search
decoder since a constraint on the tuple $(x,\ldots,x)$ is a fixed
\textup{NO} instance for $\NAE_p[q]$.
\end{proof}

\subsubsection{One coordinate list per face}\label{tc-sec:lists}
In this section we choose a bounded list of terminal coordinates for each
face. Turning a block of coordinates outside the list rarely changes the
distance to any color class by more than two clock steps per row.

\begin{lemma}[Predicting a nearby color]\label{tc-lem:nearby}
Let $m\ge2$, $q\ge1$ and $\varepsilon>0$. For every finite index set $I$ and
coloring $g:[m]^I\to[q]$, there are a set $J\subseteq I$ of size bounded in
terms of $m,q,\varepsilon$ alone and a \termdef{nearby-color-predictor}{predictor}
$\lambda:[m]^J\to[q]$ such that, for uniform $z\in[m]^I$,
\[
 \Pr\bigl[\ \exists z'\in[m]^I:\quad
 |z'_i-z_i|\le1\text{ for all }i\in I,\quad g(z')=\lambda(z|_J)\ \bigr]
 \ \ge\ 1-\varepsilon .
\]
\end{lemma}

Consider a face with $h=s-1$ rows, numbered $1,\ldots,h$ within the
face. Write $I_i$ for the coordinates of row $i$ and $\pi_{ij}:I_i\to I_j$
for the composite minor maps, with $\pi_{ii}$ the identity.
For each color $c$ let $d_{i,c}(x)$ be the distance from $x$ to
$f_i^{-1}(c)$ in the maximum of the circular coordinate distances,
measured in clock steps. Give an absent color distance $N$.
Moving every argument by at most one step changes each distance by at most one.

Draw a uniform terminal tuple $Y\in\Z_N^{I_h}$ and independent uniform
offsets $o_{j,w}\in\{0,\ldots,N-1\}$ for $j<h$ and $w\in I_j$.
Give each earlier row a \termdef{row-depth}{depth} $t_j\in\{0,\ldots,N-1\}$.
Starting from $X_h=Y$, work backwards in the clock by
\[
 (X_j)_v=(X_{j+1})_{\pi_{j,j+1}(v)}+\min\{t_j,o_{j,v}\}
                      \pmod N .
\]
At zero depth a row contributes nothing. At full depth $N-1$ it
adds an independent uniform tuple.

\begin{lemma}[A face test]\label{tc-lem:completion}
For every $\varepsilon>0$, the face has a list $\Xi\subseteq I_h$
of size bounded in terms of $s,N,q,\varepsilon$. For every block
$B\subseteq I_h$ missing $\Xi$, compare the experiment with the same
one after adding $N/p$ to $Y$ on $B$. Except with probability
$2\varepsilon$, the two readings of $d_{i,c}(X_i)$ differ by at most
$2h$, simultaneously for every depth profile, row $i$ and color $c$.
\end{lemma}
\begin{proof}
Color the independent parameters $(Y,o)$ by the table of all the
readings, including all choices of the depths. Its entries belong to
$\{0,\ldots,N\}$ and its length is at most $hqN^{h-1}$, independent
of the arities. Apply \resultref{Lemma}{tc-lem:nearby} once to this
finite coloring, representing the clock positions by $0,\ldots,N-1$.
At a \termdef{prediction-witness}{witness} for the predicted table,
each parameter moves at most one path step. In row $i$ the terminal
entry and at most $h-1$ offset terms each change by at most one, so
the predicted and actual distances differ by at most $h$.

Keep in $\Xi$ just the terminal entries read by the predictor, adding
one arbitrary terminal coordinate if needed. Turning $B$ preserves
the uniform law and leaves all predictor reads unchanged, including
its earlier offset reads. With probability at least $1-2\varepsilon$
both tables are within $h$ of the same prediction in every entry.
\end{proof}
The proof of the nearby-color lemma is in \resultref{Section}{tc-sec:prediction}.

\subsubsection{Intersection of the face lists}\label{tc-sec:intersection}
In this section we show that every partition of the terminal coordinates
has a block whose turn changes a color distance. The face test then
forces that block to meet its list.

The \termdef{parameter-star}{star} $S$ is the union of $p$ paths of $N-1$ edges
with one endpoint of each path identified to a common center. The paths are its
\termdef{star-arm}{arms}, indexed by $\Z_p$. The center has depth zero.
On arm $a$, write $(a,t)$ for the vertex at \term{row-depth}{depth} $t\in[N-1]$,
its distance from the center. The vertex $(a,N-1)$ is the tip.
A \termdef{star-product-cell}{cell of $S^s$} is a product whose factors are
vertices or edges of $S$. Its vertices are obtained by choosing a vertex in
each factor. Let $\mathcal X$ consist of the cells with at least one factor
equal to a single tip. Rotation $T$ adds one to every arm index and fixes
each center. For $p=2$, the \term{parameter-star}{star} is a path and $\mathcal X$ is the boundary of
a subdivided $s$-cube, with $T$ acting by negation about its center.

\begin{lemma}[Cyclic covering]\label{tc-lem:cover}
For every coloring of the vertices of $\mathcal X$ by $[q]$, some
\term{star-product-cell}{cell} $D\in\mathcal X$ has a color occurring at a vertex
of each of $D,T^{-1}D,\ldots,T^{-(p-1)}D$.
\end{lemma}

We prove the cyclic covering lemma in \resultref{Section}{tc-sec:cover-proof}.

\begin{proof}[Conclusion of the proof of \resultref{Theorem}{tc-thm:chains}]
Choose the lists of \resultref{Lemma}{tc-lem:completion} with
$2\varepsilon<(sN^sp^s)^{-1}$. If their transported intersection is
empty, label each terminal coordinate by a row whose deletion gives a
list missing that coordinate. Let $\beta_i:I_i\to[s]$ be the pullback
of these labels to row $i$.

Give each row independent uniform offsets $o_{j,w}$ as in the face test,
now including the last row. At a vertex of $\mathcal X$, an \termdef{arm-completion}{arm completion}
$\alpha\in\Z_p^s$ keeps its positive-depth arms and chooses an arm at each center.
For the first positive row $i$, the prescribed input is
\begin{equation}\label{tc-eq:block}
 x_i(t,\alpha)_v=\alpha_{\beta_i(v)}N/p+
   \sum_{j=i}^s\min\{t_j,o_{j,\pi_{ij}(v)}\}\pmod N .
\end{equation}
Changing the arm at a center turns just its block in this same row.

Fix the offsets. Suppose adding one to the arm at any center changes
each color distance by at most $2(s-1)$. At each vertex choose one completion
and color it by the actual value $c=f_i(x_i(t,\alpha))$. Its distance
to color $c$ is zero. Reach any other completion by changing the
missing arms one generator step at a time. At most $(s-1)(p-1)$ steps
are needed, so at the new input the distance to $c$ is at most
$2(s-1)^2(p-1)$.

By \resultref{Lemma}{tc-lem:cover}, one cell has a color $c$ on every
rotation. Fix arms containing that cell, also at its centers, and use
the rotated arms on its rotations. In each rotation take a vertex
colored $c$ and pull its color-$c$ witness back along $\pi_{1i}$
to get the same color in row one. Its distance from the
prescribed row-one input is no greater, since pullback just repeats
coordinates and all depths before $i$ are zero. With the arms fixed,
each depth varies by at most one across the cell, so the prescribed
inputs vary by at most $s$ steps. On rotation by $T^{-a}$ all prescribed
inputs shift by $-aN/p$. Thus for a row-one input $x$ in the chosen cell,
color $c$ occurs within
\[
        2(s-1)^2(p-1)+s\ \le\ 2ps^2\ \le\ N/(2pL)
\]
of $x-aN/p$ for every $a$. This contradicts~\eqref{tc-eq:palettes}.

Consequently every draw of the offsets has a turn changing some
distance by more than $2(s-1)$. There are at most $sN^sp^s$ choices of
the moved row, depths and starting arms. One fixed choice has such a
change with probability at least $(sN^sp^s)^{-1}$.

Delete the moved row, whose depth is zero, and keep the prescribed depths
from $i$ through the first full row $k$. In the last row of the face,
take the inverse image of the moved block under its map to row $s$.
The inputs in~\eqref{tc-eq:block}
before and after the turn have exactly the joint law of the two row-$i$
inputs in the face test. Indeed the full row supplies a uniform tuple
on $I_k$, absorbing all later contributions and the starting phases
conditionally on them. If $k$ ends the face, the terminal tuple $Y$
supplies that uniform tuple directly. The offsets before $k$ remain
independent, and the relative turn in both experiments is the pullback
of the moved block. This block misses the face list by its label.
\resultref{Lemma}{tc-lem:completion} bounds the probability of such
a change by $2\varepsilon$, a contradiction.
\end{proof}

\subsubsection{Cyclic covering}\label{tc-sec:cover-proof}

In this section we prove \resultref{Lemma}{tc-lem:cover} using the cyclic form
of Tucker's lemma. If each color misses a rotation of each cell, the colors
give a labeling that violates Tucker's conclusion.

\begin{proof}
The join of $s$ copies of $\Z_p$ has vertices $(j,a)\in[s]\times\Z_p$.
Its simplices are the sets containing at most one vertex from each copy.
Rotation adds one to $a$. On the label set $\Z_p\times[s-1]$, rotation adds
one to the first entry and fixes the second. A map is
\termdef{rotation-equivariance}{equivariant} if it commutes with these rotations.

The cyclic form of Tucker's lemma states that on any rotation-invariant subdivision of the join,
every \term{rotation-equivariance}{equivariant} vertex labeling by
$\Z_p\times[s-1]$ has an edge whose labels differ in their first entries
and agree in their second. Otherwise the labeling would give an
\term{rotation-equivariance}{equivariant} simplicial map to the join of $s-1$
copies of $\Z_p$. Such a map is excluded by \cite[Corollary~5.10]{HSSZ09},
applied with $d=s-2$ and $m=s-1$, since a sequence of $s-1$ labels has at
most $s-2$ changes. For $p=2$ this is ordinary Tucker's lemma.
The subdivision used here refines the octahedral sphere and hence preserves
the flag of coordinate hemispheres in \cite[Theorem~2]{tucker}.

Use the barycentric subdivision of $\mathcal X$. Its vertices are the
nonempty \term{star-product-cell}{cells}, and its simplices are chains of cells
under inclusion. To see that it subdivides the join, realize each
\term{star-arm}{arm} as $[0,N-1]$. A point of $\mathcal X$ then has depths
$t_j\ge0$ with $\max_j t_j=N-1$. Give vertex $(j,a)$ of the join weight
$t_j/\sum_k t_k$ if the point lies on arm $a$ in factor $j$, and zero
otherwise. Zero depth gives zero weight on every arm. The inverse rescales
the weights so that the largest is $N-1$. These maps commute with rotation.
On each simplex, normalization is radial projection from a hyperplane
with one depth fixed at $N-1$ to the hyperplane where the weights sum to
one. It sends the simplex onto the convex hull of its vertex images.

Suppose no cell has a color on all its rotations. For each cell $D$ put
\[
 P(D)=\{(i,b)\in\Z_p\times[q]:\text{some vertex of }T^{-i}D\text{ has color }b\}.
\]
The set is nonempty. Each color misses at least one rotation, so
$|P(D)|\le q(p-1)=s-1$. Rotation of $D$ adds one to the first entries of
$P(D)$. If a nonzero shift fixed this set, primality of $p$ would put any
color present in all $p$ rotations. Every orbit of these sets therefore has
size $p$. In each orbit, number one set $0$ and its successive shifts
$1,\ldots,p-1$. Label $D$ by the number of $P(D)$ and by $|P(D)|$.
This labeling is \term{rotation-equivariance}{equivariant}. Adjacent vertices of
the subdivision represent nested cells, so their sets $P(D)$ are nested.
If their sizes agree, the sets and their numbers agree. This contradicts
Tucker's lemma.
\end{proof}

\subsubsection{Predicting a nearby color}\label{tc-sec:prediction}

In this section we prove \resultref{Lemma}{tc-lem:nearby} by placing the input
in a random product of vertices and edges of a path. Every point of this
product is within one step of the input in each coordinate, so it suffices
to predict a color that occurs in the product. The lemma also follows from
Austin's junta theorem~\cite[Theorem~1.1]{Austin16} by representing the
$m$ symbols as midpoints of equal intervals and approximating the distance
to each nonempty color class on the unit cube.

\begin{proof}
Let $g:[m]^I\to[q]$ be the given coloring. When $I$ is empty, $g$ is constant,
so assume $n=|I|\ge1$. Give $[m]$ the path edges $\{j,j+1\}$ for $j\in[m-1]$.
Let $P$ consist of these edges and the singletons $\{j\}$ for $j\in[m]$.
A \termdef{path-box}{box} is a product of factors $z_i\in P$ for $i\in I$.
We identify it with the tuple $z\in P^I$. We adapt Russo's estimates
for pivotal sets of increasing Bernoulli events and the sequential
coupling in his proof of Proposition~2~\cite[Sections~3--5]{Rus82}.

Choose a uniform path vertex $v$ and then a uniform incident edge $e$.
Each incident pair has probability at least $1/(2m)$.
\termdef{vertex-opening}{Opening a vertex} replaces $\{v\}$ by $e$.
Open with probability $t$ and otherwise keep $\{v\}$. Make these choices
independently in each coordinate to obtain a random \term{path-box}{box} $Z$.
Write $\Pr_t$ and $\mathbb E_t$ for probability and expectation under this choice.
For $b\in[q]$, let $H_b$ be the event that the box
contains a vertex of color $b$. These events are increasing under inclusion
and cover all boxes.

\paragraph{Finding the coordinates.}
For $z\in H_b$, a \termdef{pivotal-coordinate}{pivotal coordinate} for $b$
is an index $i$ at which some replacement of $z_i$ by an element of $P$
removes the box from $H_b$. Let $K_b(z)$ be the set of such indices,
and put $K_b(z)=\varnothing$ outside $H_b$. Once a growing box enters $H_b$,
$K_b$ can only shrink. Indeed, if every replacement at $i$ leaves color $b$
present, this remains true when the other factors grow. We will show that
for each $\delta>0$ there are $t\in[1/4,1/2]$ and $J\subseteq I$, with size
bounded in terms of $m,q,\delta$, such that
\begin{equation}\label{tc-eq:captured-pivots}
 \sum_{b\in[q]}\Pr_t(K_b\not\subseteq J)\le\delta .
\end{equation}

For $G\subseteq P^I$, define $I_t(G)$ as follows. At coordinate $i$ draw
the incident pair $(v,e)$ above, independently of the other factors of $Z$.
Sum over $i$ the probability that changing $\{v\}$ to $e$
changes membership in $G$.

First, suppose the events in a finite family $\mathcal G$ change membership
at most $k$ times in total along any increasing sequence of boxes. Then
\begin{equation}\label{tc-eq:opening-budget}
 \underset{t}{\operatorname{avg}}\ \sum_{G\in\mathcal G}I_t(G)\le8k,
 \qquad t=\frac14+\frac{j}{4n},\quad 0\le j<n .
\end{equation}
At each coordinate independently choose an incident pair and an
\term{vertex-opening}{opening} round uniformly in $[4n]$, independently of the
pair. After round $4nt$ each vertex has opened independently with probability $t$.
Coordinate $i$ opens in the
next round with probability $1/(4n)$. Conditional on the other factors at
round $4nt$, each still-closed coordinate opens in the next round with
probability $1/(4n(1-t))\le1/(2n)$. Thus with probability at least $1/2$
none of the other coordinates opens. Counting only rounds when $i$ opens
alone and summing over $i$ gives at least $\sum_G I_t(G)/(8n)$ expected
changes in this round. The total over the $n$ indicated rounds is at most $k$.

Second, writing $a=\Pr_t(G)$ and $0\log(1/0)=0$, we have
\begin{equation}\label{tc-eq:rare-event}
 a\log(1/a)\le 2m I_t(G).
\end{equation}
Fix a coordinate $i$. For $u\in P$ let $a_u$ be the probability of the section
of $G$ obtained by setting that coordinate to $u$. Then $a=\mathbb E_t[a_{Z_i}]$.
If $a>0$,
\[
 a\log(1/a)-\mathbb E_t[\,a_{Z_i}\log(1/a_{Z_i})\,]
 \le a\log\bigl(\max_u a_u/a\bigr)
 \le \max_u a_u-\min_u a_u .
\]
Join a minimizing factor to a maximizing factor along the path of
alternating vertices and edges. Across each incident pair the difference of
section probabilities is at most the probability that their indicators
differ on the same remaining factors. Each pair has probability at least
$1/(2m)$, so the range is at most $2m$ times this coordinate's contribution
to $I_t(G)$. Apply the same bound inductively to each section. Averaging
over $u$ gives the contributions of all remaining coordinates, proving
\eqref{tc-eq:rare-event}. The empty product has probability zero or one
for every event, which starts the induction.

With all other factors fixed, a \term{pivotal-coordinate}{pivotal coordinate}
has a nonempty proper section of $H_b$. On that section at least one
incident pair changes membership. Hence $\mathbb E_t|K_b|\le2m I_t(H_b)$.
A growing box enters $H_b$ at most once, so this expectation averages at
most $16m$ by~\eqref{tc-eq:opening-budget}.

For an integer $r\ge1$, put $a_{b,i}=\Pr_t(i\in K_b,\ |K_b|\le r)$.
At the first box in $H_b$ with $|K_b|\le r$, at most $r$ indices remain
in $K_b$. Each can leave only once. Thus for fixed $b$ the events defining
$a_{b,i}$ change membership at most $2r$ times in total. Equations
\eqref{tc-eq:opening-budget} and \eqref{tc-eq:rare-event} show that
$\sum_i a_{b,i}\log(1/a_{b,i})$ averages at most $32mr$.

For some common $t$ in~\eqref{tc-eq:opening-budget}, summing these two
estimates gives
\[
 \sum_b\mathbb E_t|K_b|
 +\frac1r\sum_{b,i}a_{b,i}\log(1/a_{b,i})\le48mq .
\]
For $0<\tau<1$, put $i$ in $J$ if $\Pr_t(i\in K_b)\ge\tau$ for some $b$.
The first sum gives $|J|\le48mq/\tau$. A box with $K_b\not\subseteq J$
either has at least $r+1$ pivotal coordinates or has $i\in K_b\setminus J$
with $|K_b|\le r$. For each such $i$ we have $a_{b,i}<\tau$, so
$a_{b,i}\log(1/a_{b,i})\ge a_{b,i}\log(1/\tau)$. Summing over colors gives
\[
 \sum_b\Pr_t(K_b\not\subseteq J)
 \le 48mq\left(\frac1{r+1}+\frac{r}{\log(1/\tau)}\right).
\]
Choose $r$ large and then $\tau$ small to obtain~\eqref{tc-eq:captured-pivots}.

\paragraph{Predicting the color.}
Given the input on $J$, \term{vertex-opening}{open its vertices} independently
with probability $t$. For a uniform input the resulting factors have the
same distribution as $Z|_J$. Given their values $z$, choose a color $b$
maximizing $\Pr_t(H_b\mid Z|_J=z)$. This probability is at least $1/q$,
since every box contains a color. Condition $Z$ on $H_b$ and $Z|_J=z$,
and couple its remaining factors with uniform input vertices outside $J$.
On $J$ the input already lies in the chosen factors.

For one coordinate, order $P$ as $\{1\},\{1,2\},\{2\},\ldots,\{m\}$.
Partition a list of equally likely tickets into consecutive blocks of
sizes proportional to the probabilities of these factors before conditioning.
Partition the same list
into $m$ equal blocks for the input vertices. The cut between input
vertices $j$ and $j+1$ lies inside the block for $\{j,j+1\}$. The mass
of that block on either side of the cut comes from opening the incident
vertex to this edge, so it is at least $t/(2m)\ge1/(8m)$ on each side.
Now change the factor law. If the mass of each initial segment of the
ordered set $P$ changes by at most $1/(8m)$, every cut still lies
in its edge block, possibly at an endpoint. Thus a single uniform ticket
gives a factor with the specified law and a uniform input vertex contained
in that factor. All laws used here are rational, so a finite common
number of tickets suffices.

Expose the factors of $Z$ outside $J$ in a fixed order. Given the factors
already exposed, let $u_i$ be the conditional probability that the next
index $i$ belongs to $K_b(Z)$. With all other factors fixed, the factor at
$i$ has its original law conditioned on their section of $H_b$. This section
is nonempty. It is proper exactly when $i\in K_b(Z)$, so only in this case
can the law change. Averaging over the unexposed factors, the probability of
any initial segment of $P$ differs from its unconditioned probability by at most $u_i$.
Use a fresh ticket for this law and the uniform input vertex.
The new input vertex is uniform independently of all previous draws.
It belongs to its factor whenever $u_i\le1/(8m)$.

At the first prefix with $u_i>1/(8m)$, the conditional probability of
$K_b\not\subseteq J$ exceeds $1/(8m)$. These first prefixes are disjoint.
Their total probability is therefore at most
$8m\,\Pr_t(K_b\not\subseteq J\mid H_b,Z|_J=z)$. In every other outcome the
whole input lies in $Z$, which contains a vertex of color $b$.
Averaging over $z$ and using $\Pr_t(H_b\mid Z|_J=z)\ge1/q$ bounds the error by
$8mq\sum_b\Pr_t(K_b\not\subseteq J)\le8mq\delta$. Take
$\delta=\varepsilon/(8mq)$. Finally, for each fixed input on $J$, choose
the color most likely to occur within one step in every coordinate of
the full uniform input conditional on these values. This deterministic
\term{nearby-color-predictor}{predictor} succeeds at least as often as the
randomized choice above.
\end{proof}
\clearpage
\section{Auxiliary results for hypergraph colouring}\label{app:hypergraphs}
The first lemma extends the tight-cycle criterion to composite arities.
A periodic word need not have the specified period as its least period.

\begin{lemma}[Coprime periods]\label{lem:prime-lift}
Let $r\ge2$ and let $T\subseteq A^r$ be cyclically invariant, let $T\to S\subseteq B^r$
be a finite promise template with no constant tuple in $S$, and suppose
a periodic word of period $s$ has all its length-$r$ windows in $T$,
where $\gcd(r,s)=1$. Then
$3\text{-SAT}\le_{\mathrm L}\PCSP(T,S)$ with a
\term{logspace}{LOGSPACE} \term{decoder}{search decoder}.
Moreover, for every prime $p>\max\{2r,r+(r-1)s\}$, there is a finite $d$
with $\Ch_{|B|(p-1),d}(\Pol(T,S),\PP)$.
If $r$ itself is prime, the height can instead be $|B|(r-1)$.
\end{lemma}
\begin{proof}
We first construct a periodic sequence of length \(n=p-r\) with all its
\(r\)-windows in \(T\). Form a digraph on the tuples of \(T\) by joining
\((a_1,\ldots,a_r)\) to \((a_2,\ldots,a_r,b)\) whenever the latter tuple
belongs to \(T\). The windows of the given sequence form a closed walk
of length \(s\). At the same starting tuple its successive rotations form
a closed walk of length \(r\). Choose \(0\le j<r\) with \(js\equiv n\pmod r\).
Since \(n>(r-1)s\), concatenating \(j\) of the first walks and
\((n-js)/r\) of the second gives a closed walk of length \(n\). Let
\(a_i\), indexed modulo \(n\), be the first letter of its \(i\)-th tuple.
Overlap of successive tuples gives
\((a_i,\ldots,a_{i+r-1})\in T\) for all \(i\).

For any \(r\)-ary relation \(U\), put
\[
 V_p(U)=\bigl\{x:(x_j,x_{j+1},\ldots,x_{j+r-1})\in U
                          \text{ for each }j\in\Z/p\Z\bigr\},
\]
where \(x\) ranges over length-\(p\) words on the domain of \(U\).
Every \(p\)-letter window \(x=(a_i,\ldots,a_{i+p-1})\) lies in \(V_p(T)\).
Ordinary \(r\)-windows inside it are legal by construction. A window
crossing the end consists of the last \(k\) entries of \(x\) and its first
\(r-k\), for some \(0<k<r\). Since \(p\equiv r\pmod n\), these entries form
a rotation of \((a_i,\ldots,a_{i+r-1})\).

Align successive \(p\)-letter windows by placing the letter at position
\(j\) in slot \(j\bmod p\). Consecutive tuples of \(V_p(T)\) now differ in
at most one coordinate. After \(n\) steps the tuple is rotated by \(n\)
places. Since \(\gcd(n,p)=1\), repeating the walk gives a one-place rotation.
Both \(V_p(T)\) and \(V_p(S)\) are cyclically invariant, the original
homomorphism takes the first into the second, and \(V_p(S)\) contains no
constant tuple. Apply \resultref{Theorem}{thm:cyclic} to this pair.
Every polymorphism of \((T,S)\) preserves the consecutive-window
conjunction, hence belongs to \(\Pol(V_p(T),V_p(S))\). Restricting the
certificate proves the claimed bound. Equivalently, replace each
\(V_p\)-constraint by its \(p\) windows on the same variables. This
fixed LOGSPACE replacement preserves both strong and weak solutions,
including the values needed by the search decoder.

If $r$ is prime, repeat the given word to a length congruent to one
modulo $r$ and apply \resultref{Theorem}{thm:tight-cycle-chain} directly.
This gives the height $|B|(r-1)$.
\end{proof}

\begin{lemma}[A fixed colour count]\label{lem:fixed-count}
Suppose every tuple of $R\subseteq A^r$ has exactly $k$ entries in a fixed
set $C\subseteq A$, where $0<k<r$. Then both decision and search for
$\PCSP(R,\NAE_r[q])$, $q\ge2$, are solvable in polynomial time, with two
output colours.
\end{lemma}
For finite templates the decision statement also follows from the
symmetric polymorphism criterion~\cite[Theorem~3.2]{bgwz}.
For each $n\equiv1\pmod r$,
output $1$ when more than $nk/r$ inputs belong to $C$, and $0$ otherwise.
On $n$ tuples of $R$ the $r$ column counts average $nk/r$, a noninteger,
so some column gives each output. These symmetric polymorphisms have
unbounded arity. The following proof also constructs the colouring.
\begin{proof}
For every input constraint $e$ impose $\sum_{v\in e}y_v=0$ over
$\mathbb Q$, counting repeated variables with their multiplicities.
A strong colouring supplies a solution whose entries are $r-k$ on $C$
and $-k$ elsewhere. Conversely, any kernel vector with all coordinates
nonzero has both signs on every constraint, so its signs give the required
two-colouring.

Compute a rational kernel basis $b_1,\ldots,b_d$. If some coordinate is
forced to zero, reject; such an input has no strong colouring. Otherwise,
on $n>0$ variables, one of the first $n(d-1)+1$ positive integers $t$
makes every entry of $\sum_{j=1}^d t^{j-1}b_j$ nonzero, since each
coordinate polynomial excludes at most $d-1$ choices. Gaussian elimination
and these evaluations have polynomial bit complexity. An input without
variables is immediate.
\end{proof}

\begin{lemma}[Distinct vertices]\label{lem:distinct-vertices}
Let $R\to S\subseteq B^r$ be a fixed finite promise template, with
$r\ge2$ and $B\ne\varnothing$. There is a LOGSPACE reduction from
$\PCSP(R,S)$ to its restriction to instances in which every constraint
uses pairwise distinct variables, with a LOGSPACE search decoder.
\end{lemma}
\begin{proof}
Use the variable-copy construction of Brakensiek and
Guruswami~\cite[Theorem~6.15]{bg-pcsp}. Replace each vertex by
$q(r-1)+1$ copies, where $q=|B|$. Replace each
constraint by all versions using pairwise distinct copies in its ordered
positions. Strong colourings extend by copying values. In a weak colouring,
choose for each original vertex a colour occurring on at least $r$ of its
copies. Every original constraint can then be read on distinct copies of
those colours. This construction and decoder use
\term{logspace}{LOGSPACE} for fixed parameters.
\end{proof}
\clearpage
\section{Constructions for smooth digraphs}\label{app:smooth}
The proof of \resultref{Theorem}{thm:smooth} uses two constructions. First,
a path power reduces one weak component to algebraic length one. We then
construct a digraph \(D\) that both admits the cyclic certificate from
\resultref{Theorem}{thm:cyclic} and maps to the given component after
finitely many arc-digraph iterations.

\subsection{Transferring hardness through arc digraphs}
The palette bound is due to Harner and Entringer~\cite{harner-entringer}.
Its adjunction formulation is \cite[Observation~4.14]{kowz}.
We give the decoder explicitly.
\begin{lemma}\label{lem:arc-transfer}
Let $D,Q,B$ be finite nonempty digraphs with $D$ smooth, $B$ loopless, and
$\delta^tD\to Q\to B$ for some fixed $t\ge0$.
If $\PCSP(D,K_M)$ is hard for every sufficiently large $M$, then
$\PCSP(Q,B)$ is hard. More precisely, a LOGSPACE reduction from 3-SAT
with a LOGSPACE search decoder to each sufficiently large-palette problem
transfers to $\PCSP(Q,B)$.
\end{lemma}
\begin{proof}
Choose $n\ge\max(2,|V(B)|,|V(D)|)$ large enough, set $n_t=n$, and
put $n_i=2^{n_{i+1}}$ for $i=t-1,\ldots,0$.
If $f:\delta X\to K_c$, assign to each vertex $v$ of $X$ the set of
colors on arcs leaving $v$. For an arc $u\to v$, its color belongs to
the set at $u$ and to none of the colors on arcs leaving $v$.
The two sets therefore differ, giving $X\to K_{2^c}$.
Together with $X\to D\Rightarrow\delta X\to\delta D$, this proves
\[
\begin{aligned}
\PCSP(D,K_{n_0})
&\le_{\mathrm L}\PCSP(\delta D,K_{n_1})
\le_{\mathrm L}\cdots\\
&\le_{\mathrm L}\PCSP(\delta^tD,K_n)
\le_{\mathrm L}\PCSP(Q,B).
\end{aligned}
\]
The last reduction is the identity, using $\delta^tD\to Q$ and
$B\to K_n$. All intermediate pairs are promise templates: from
$\delta^tD\to Q\to B\to K_n$, the same color-set argument gives
$\delta^iD\to K_{n_i}$ for each $i$.
To keep domains nonempty, each arc-digraph step may add an isolated
vertex, which does not affect any homomorphism to the nonempty targets.
All iteration counts and palettes are fixed. The instance maps enumerate
walks of fixed length, and the decoder repeatedly takes outgoing color
sets, so both use LOGSPACE.
\end{proof}

\subsection{Reducing the algebraic length}
Barto, Kozik and Niven~\cite[Lemma~5.1 and the proof of Theorem~3.1]{bkn}
use the same path power to obtain algebraic length one. We record the
statement on a single cyclic class.
\begin{lemma}[Reduction of algebraic length]\label{lem:smooth-period}
Let $A$ be weakly connected and smooth with algebraic length $d$. Partition its vertices into classes $V_0,\ldots,V_{d-1}$ using a map to $\cyc d$. Let $P$ have vertex set $V_0$ and an arc for each pair joined in $A$ by a directed walk of exactly $d$ steps. Then $P$ is weakly connected, smooth, and has algebraic length one.
\end{lemma}
\begin{proof}
For $d=1$ this is immediate. Suppose $d>1$. Smoothness follows by taking $d$ steps forwards and backwards. For $x\in V_j$, $j>0$, let $E(x)$ be the set of endpoints of $(d-j)$-step walks from $x$. They all lie in $V_0$. Take a $j$-step walk from some $z\in V_0$ to $x$, using smoothness. Every $y\in E(x)$ is a $P$-outneighbor of $z$. Thus these endpoints belong to a common weak component of $P$ and have equal images in any homomorphism $f:P\to\cyc e$. Put $E(x)=\{x\}$ on $V_0$. For an arc $x\to x'$ in $A$ with $x\notin V_0$, the sets $E(x),E(x')$ intersect. When $x\in V_0$, $x$ has a $P$-arc to every endpoint in $E(x')$. It follows from weak connectedness of $A$ that $P$ is weakly connected.

Given $f:P\to\cyc e$, define a map to $\Z_{de}$ on $A$ by putting $F(x)=d f(x)$ on $V_0$ and
\[
       F(x)=d f(y)-(d-j),\qquad x\in V_j,\ j>0,\ y\in E(x).
\]
It is well defined because all such $f(y)$ agree. It advances by one on each arc. Inside the nonzero classes use a common endpoint. On entry to $V_0$ the endpoint is the vertex entered, and on departure from $V_0$ one has $f(y)=f(x)+1$ along the corresponding $P$-arc. Thus $A\to\cyc{de}$, forcing $de\mid d$, or $e=1$. The algebraic length of $P$ is therefore one.
\end{proof}

\subsection{Periodic walks and the auxiliary digraph}\label{app:smooth-tracks}

Fix a finite smooth weakly connected loopless digraph $A$ of algebraic length one. Let $L\ge2$ be divisible by the lengths of all simple directed cycles of $A$. A \emph{track} is an $L$-periodic directed walk $c:\Z\to A$. Write $c\reach d$ if some bi-infinite directed walk in $A$ agrees with $c(t)$ for all sufficiently negative $t$ and with $d(t)$ for all sufficiently positive $t$. The same time coordinate $t$ fixes the phase on both tracks.

\begin{lemma}\label{lem:smooth-tracks}
For every track $c$ and integer $q$, there is a zigzag of tracks from $c(t)$ to $c(t-q)$ in which consecutive tracks are related by $\reach$ in one direction or the other.
\end{lemma}
\begin{proof}
Give $F=A\times\cyc L$ the arcs $(x,r)\to(y,r+1)$ for $x\to y$ in $A$. This lift is weakly connected. In fact at a fixed vertex of $A$ a closed signed walk of algebraic length one shifts the second coordinate by one, and such walks together with lifts of connecting walks reach every point of $F$.

Each track determines a directed cycle in $F$, comprising $(c(t),t\bmod L)$. To find such a track in a strongly connected component of $F$ containing a directed cycle, take a vertex $(x,r)$ on that cycle. Its projection puts $x$ on a positive closed walk, hence on some simple directed cycle through $x$. Traverse that simple cycle repeatedly for exactly $L$ steps. The lifted closed walk is in the same component. Call these components recurrent.

For two specified tracks $c,d$, the condition $c\reach d$ is equivalent to directed reachability from their respective recurrent components in $F$. In the forward direction lift the two-sided walk using the time coordinate. In the other direction find a directed path starting on the chosen $c$-orbit and ending on the chosen $d$-orbit, using strong connectivity inside the two components. The time coordinate increases by one on every edge. Extending the path to the left by $c$ and to the right by $d$ thus gives precisely the prescribed phases.

The recurrent components form a connected graph when comparable components are joined by an undirected edge. To see this, every vertex $v$ of $F$ has a recurrent predecessor and a recurrent successor, obtained by tracing walks backwards and forwards using smoothness. Every recurrent predecessor of $v$ is comparable with every recurrent successor of $v$, so all these recurrent components belong to one connected class. An arc $v\to w$ identifies the classes of $v$ and $w$ by comparing a recurrent predecessor of $v$ with a recurrent successor of $w$. The assertion follows by weak connectedness of $F$. Apply it to the components containing the two specified tracks, with arbitrary tracks in intermediate recurrent components.
\end{proof}

Fix a residue $q\pmod L$ containing arbitrarily large primes. Such a residue exists by infinitude of primes and the pigeonhole principle, and $\gcd(q,L)=1$. Choose a track $c_0$, and use \resultref{Lemma}{lem:smooth-tracks} to obtain a zigzag with last term $c_h(t)=c_0(t-q)$. Record a sign for each step, according as its allowed transition follows the indexing order or goes against it. We may assume the sequence of signs alternates, including at the cyclic seam. Indeed, at any junction of equal signs, duplicate the intermediate track and insert a step of the opposite sign, using the periodic walk from the track to itself. At the last-to-first junction do the same with a duplicate of $c_0$ at the start, or of its shifted copy at the end. If needed insert further pairs of duplicates so $h\ge4$. The result has even $h$ and unchanged net displacement. Extend the tracks to all $j\in\Z$ by $c_{j+h}(t)=c_j(t-q)$.

\paragraph{The auxiliary digraph.}
Define a finite digraph $D$ with $h$ distinct copies of $\cyc L$. Denote its vertices using
\[
 \pi(j,z)=\bigl(j\bmod h,\;z-\lfloor j/h\rfloor q\bmod L\bigr)
 \qquad (j,z\in\Z).
\]
In particular $\pi(j+h,z)=\pi(j,z-q)$. There is always an arc $\pi(j,z)\to\pi(j,z+1)$. Write $\epsilon_j=+1$ at the transition between $j-1$ and $j$ if its sign is forward, so that $c_{j-1}\reach c_j$. Write $\epsilon_j=-1$ otherwise, so that $c_j\reach c_{j-1}$. At each transition add, for every $z$,
\[
 \begin{cases}
   \pi(j-1,z)\to\pi(j,z+1),&\epsilon_j=+1,\\
   \pi(j,z)\to\pi(j-1,z+1),&\epsilon_j=-1.
 \end{cases}
\]
These definitions are consistent under $j\mapsto j+h$, $z\mapsto z+q$. In the alternating index ring, every index is a source or a sink for transitions between distinct tracks. A directed walk in $D$ therefore changes tracks at most once. This generalizes the tambourine to an alternating ring of cycles with a phase change at the closing seam.

Recall that vertices of $\delta^tX$ are directed walks of length $t$, with adjacency given by shifting one step along a walk of length $t+1$.

\begin{lemma}\label{lem:smooth-window}
For some fixed $t$, $\delta^tD\to A$.
\end{lemma}
\begin{proof}
On a two-sided $D$-walk without a switch, the state $\pi(j,z)$ is read as the vertex $c_j(z)$. The phase convention makes this independent of the representation of the state. For each actual cross-edge $e$ fix one two-sided $A$-walk $W_e$ with the two required periodic tails, placing the $D$-edge $e$ at times $0,1$. Such a walk exists by the oriented connection between the specified tracks and a common shift of their time parameter. For example, if $e$ goes from $\pi(j-1,z)$ to $\pi(j,z+1)$, the required tails are $c_{j-1}(z+k)$ at time $k\ll0$ and $c_j(z+k)$ at time $k\gg0$. There are finitely many edges, so choose one $T$ so large that all these walks already agree with the required tails at $|k|\ge T-1$.

Decode a two-sided $D$-walk with its unique switch $e$ at times $u,u+1$ by the translated walk $W_e(k-u)$ at time $k$. If there is no switch use its periodic track. The value at time $k$ depends only on the window $[k-T,k+T]$. A visible switch specifies its connector. If none is visible, the periodic value is correct. Every finite $D$-walk extends in both directions since its endpoints lie on directed cycles. Assign each length-$2T$ walk the decoded value at its center. Consecutive length-$2T$ walks extend to one common two-sided walk, so the assigned values form an $A$-arc. Take $t=2T$.
\end{proof}

\subsection{A cyclic relation gadget}\label{app:smooth-gadget}
\begin{lemma}[Cyclic relation gadget]\label{lem:smooth-cyclic}
For the digraph \(D\) constructed above and every \(M\ge |V(D)|\), there
are a prime \(p\) and a finite promise template \((R_D,R_{K_M})\) of arity
\(p\) with the following properties:
\begin{enumerate}
 \item[\textup{(i)}] \(R_D\) is invariant under cyclic rotation and contains a tuple
 joined to its rotation by single-coordinate changes inside \(R_D\);
 \item[\textup{(ii)}] \(R_{K_M}\) contains no constant tuple;
 \item[\textup{(iii)}] a fixed gadget gives a LOGSPACE reduction
 \(\PCSP(R_D,R_{K_M})\le_{\mathrm L}\PCSP(D,K_M)\), with a LOGSPACE decoder.
\end{enumerate}
\end{lemma}
\begin{proof}
Set $m=M+1$, $\lambda=2L-1$ and $C=\lambda+1$. Pick $P>4Cm+2\lambda+2$ and a prime $p\equiv q\pmod L$ with $p>hP$. The gadget $Y$ has vertices $(i,r)$, where $0\le i<m$ and $r\in\Z_p$, and arcs
\[
              (i,r)\longrightarrow(k,r-\lambda)\qquad (i<k).
\]
For any digraph $B$, define a $p$-ary relation $R_B$ on $B^m$ by taking precisely the $p$ columns of every homomorphism $Y\to B$. The permutation $r\mapsto r+1$ shows cyclic invariance. A constant tuple in $R_{K_M}$ would give a homomorphism from the transitive tournament on $m$ rows to $K_M$, impossible as $m=M+1$. A relation constraint can be replaced by its displayed arc gadget, with $m$ vertices per variable. An assignment to the relation instance is exactly a homomorphism from the expanded digraph to $B$. This works for $B=D$ and for $B=K_M$, hence gives the required reduction.

We construct a path to a rotation in $R_D$. Put $u_j=jP$ for $0\le j<h$, extend by $u_{j+h}=u_j+p$, and for each row $i$ set
\[
 b_j(i)=u_j-\epsilon_j C i,\qquad
 J_i(x)=j\quad\text{when}\quad b_j(i)\le x<b_{j+1}(i).
\]
The thresholds are strictly ordered and $J_i(x+p)=J_i(x)+h$. For any integer $a$ define a labeling of $Y$ by
\[
              w^a(i,r)=\pi\bigl(J_i(s-a),s\bigr),
              \qquad s\in\Z,\quad s\equiv r\pmod p .
\]
It is independent of the lift $s$, since adding $p$ raises the track index by $h$ and the phase by $p\equiv q\pmod L$, which cancel under $\pi$.

Consider an arc from row $i$ to row $k>i$ and use the lifts $s$ and $s-\lambda$. Its phases advance by one since $-\lambda\equiv1\pmod L$. To decide which tracks are used, compare the two ordered arrays of thresholds $b_j(i)$ and $b_j(k)+\lambda$ at $s-a$. The possible motion of each threshold is confined to $[u_j-Cm,u_j+Cm+\lambda]$. These intervals are disjoint, so at most one threshold can change the index. Its displacement is
\[
   b_j(k)+\lambda-b_j(i)=\lambda-\epsilon_j C(k-i).
\]
It is negative at a forward transition, allowing only a change from $j-1$ to $j$, and positive at a backward transition, allowing only a change from $j$ to $j-1$. Each possible change is an edge of $D$. Thus $w^a:Y\to D$ for every $a$.

When $a$ increases by one, the only columns that can change are $r\equiv a+b_j(i)\pmod p$. For a fixed $j$, distinct such columns are at distance at least $C>\lambda$; for different $j$, the cyclic gaps are also greater than $\lambda$. Consequently there is no $Y$-edge between two columns that change in this step. Changing those columns separately and in any order therefore preserves every edge, which keeps either its old assignment or its new one. This gives a reconfiguration inside $R_D$.

Choose a positive $a$ with $a\equiv1\pmod p$ and $a\equiv0\pmod L$. The Chinese remainder theorem applies. Now $s-a$ lifts $r-1$, and its phase equals that of $s$, so $w^a(i,r)=w^0(i,r-1)$. Concatenating the steps from $0$ to $a$ gives exactly the right rotation. This proves property~(i). The map $D\to K_M$ induces $R_D\to R_{K_M}$, so the pair is a promise template. The gadget has fixed size, and its decoder groups the $m$ vertex colours belonging to each relation variable. This proves the LOGSPACE guarantees in~(iii).
\end{proof}
\clearpage
\section{Proofs for the reduction criteria of Section~\ref{sec:reductions}}\label{app:comparison}

\subsection{Exact lists and intersecting lists}
Boolean conjunction separates ordinary from exact set-valued homomorphisms.
Boolean majority separates exact set-valued homomorphisms from $d$-homomorphisms.

\begin{example}[A proper weakening]\label{ex:meet-two}
Let $\mathscr C_2(I)$ consist of the Boolean functions
$f_S(x)=\bigwedge_{i\in S}x_i$, where $S\subseteq I$ and
$1\leq|S|\leq2$. Since $f_S^\pi=f_{\pi(S)}$, these functions form a
\term{minion}{minion}. The \term{list-assignment}{list assignment}
\[
 \xi(f_S)=\{e_i:i\in S\}
\]
is an \term{exact-homomorphism}{exact $2$-set-valued homomorphism} to $\PP$.
Binary conjunction is fixed by the transposition of its two coordinates.
Neither binary projection is fixed, so there is no ordinary minion
homomorphism to $\PP$.
\end{example}

\begin{example}[Majority separates the two \term{list}{list} conditions]\label{ex:maj}
Let $\mathscr T$ be the \term{minion}{minion} generated by the Boolean majority function
$m(x,y,z)$, which returns the value occurring at least twice.
Every \term{operation}{operation} in $\mathscr T$ is a \term{projection}{projection} or majority on three
distinct coordinates. Selecting all \term{essential-coordinate}{essential coordinates} gives a
\term{d-homomorphism}{$3$-homomorphism} $\mathscr T\to\PP$: a \term{minor}{minor} is nonconstant and every
\term{essential-coordinate}{essential coordinate} of the \term{minor}{minor} is the image of an \term{essential-coordinate}{essential
coordinate} of the original \term{operation}{operation}.

There is no \term{exact-homomorphism}{exact set-valued homomorphism} $\mathscr T\to\PP$, for any
finite bound. Such an \term{exact-homomorphism}{exact set-valued homomorphism} must send each \term{projection}{projection} $e_i$ to
$\{e_i\}$, since \term{projection}{projections} are \term{minor}{minors} of the unary \term{projection}{projection}.
The invariance of $m$ under all permutations forces its nonempty \term{list}{list}
to contain all three \term{projection}{projections}. Under the map
$\pi(1)=\pi(2)=1$, $\pi(3)=2$, that \term{list}{list} has image $\{e_1,e_2\}$.
But $m^\pi=e_1$, whose \term{list}{list} must be $\{e_1\}$, a contradiction.
\end{example}

\subsection{\term{bk-homomorphism}{Barto--Kozik homomorphisms}}\label{app:bk}

Barto and Kozik observed that ordinary minion homomorphisms compose on
either side of a $(d,r)$-homomorphism and asked about composing two
$(d,r)$-homomorphisms~\cite[footnote~3 after Definition~3]{bk}.

\begin{proposition}[Composition]\label{prop:bk-composition}
The \term{union-composition}{union composition} of a $(d,r)$-Barto--Kozik homomorphism $\xi$
and an $(e,s)$-Barto--Kozik homomorphism $\eta$ has parameters $(de,R)$,
where $R=r(d(s-1)+1)$.
\end{proposition}
\begin{proof}
Put $\chi=\eta\star\xi$. Suppose a source \term{minor-chain}{minor chain} of $R+1$ \term{operation}{operations} has no
$\chi$-\term{compatible-pair}{compatible pair}. Fix a position $i$ and $g\in\xi(f_i)$.
There are at most $s-1$ later positions $j$ with
$g^{\pi_{ij}}\in\xi(f_j)$. Otherwise $g$, followed by its images at
$s$ such positions, forms an actual \term{minor-chain}{minor chain} in $\N$: all images come
from the same $g$ and the \term{coordinate-map}{coordinate maps} compose. Applying $\eta$ to this
\term{minor-chain}{minor chain} produces a $\chi$-\term{compatible-pair}{compatible pair}, a contradiction.

Call $j>i$ a neighbour of $i$ if
$\xi(f_i)^{\pi_{ij}}\cap\xi(f_j)\ne\varnothing$.
Each position has at most $k=d(s-1)$ later neighbours. Select the
earliest remaining position and delete it together with its later
neighbours. Each selection removes at most $k+1$ positions.
From $r(k+1)+1$ positions this gives at least $r+1$ selected positions
with no \term{compatible-pair}{compatible pair}. The source \term{subchain}{subchain} on these positions
contradicts the $(d,r)$ property of $\xi$.
\end{proof}

\begin{example}[Two layers are strictly more general than one]\label{ex:quorum}
We use the minion $\QQ$ and its two-state selection from the project
note~\cite{project-restricted}. Its elements are the following proper six-colorings.
Take an upward-closed family $W\subseteq2^I$ satisfying
$A\in W\iff I\setminus A\notin W$, and $i\in I$.
Define $f_{W,i}:\{0,1,2\}^I\to\{0,1,\ldots,5\}$ by
\[
 f_{W,i}(x)=
 \begin{cases}
 a,&\{j:x_j=a\}\in W\quad(a\in\{0,1,2\}),\\
 3+x_i,&\text{if no color class belongs to }W.
 \end{cases}
\]
Any two members of $W$ intersect, so at most one color class belongs to $W$.
Adjacent inputs cannot receive the same color in the first case;
equal colors in the second case would force agreement at coordinate $i$.
Thus $f_{W,i}$ is proper. Its \term{minor}{minors} obey
\[
 f_{W,i}^{\pi}=f_{W^\pi,\pi(i)},\qquad
 W^\pi=\{A\subseteq J:\pi^{-1}(A)\in W\}.
\]
The family $W^\pi$ has the same two properties as $W$, so $\QQ$ is a
\term{minion}{minion}.

The family $W$ is recovered from two-color inputs: the value on an
input using only $0,1$ is zero exactly when its zero set belongs to $W$.
If $W=\{A\subseteq I:j\in A\}$ for some $j$, then $f_{W,i}=e_j$.
Otherwise the function determines $i$ uniquely: any two distinct
coordinates can be separated by a partition of $I$ into three sets
outside $W$, and the corresponding input distinguishes their functions.
To construct such a partition when one coordinate $i$ belongs to a
minimal member $A$ of $W$, use
$\{i\},A\setminus\{i\},I\setminus A$.
All three sets lie outside $W$: in particular, a singleton in $W$
would force $W$ to have the excluded form.
If neither coordinate belongs to any minimal member of $W$, move the
two coordinates into different parts of a partition just constructed.
These moves preserve nonmembership in $W$, since they do not change
which minimal members of $W$ are contained in a part.

Select $j$ for a \term{projection}{projection} $e_j$, and $i$ for a
nonprojection $f_{W,i}$. Assign these two cases states $0$ and $1$.
States do not increase under \term{minor}{minors}, and selections \term{transport}{transport} exactly
whenever states agree. In a two-arrow \term{minor-chain}{minor chain} two adjacent states agree;
hence $\BK_{1,2}(\QQ,\PP)$ holds.

Nevertheless there is no \term{d-homomorphism}{$D$-homomorphism} $\QQ\to\PP$ for any finite
$D$, even if compatibility is tested only on \term{surjective-minor}{surjective minors}.
Given proposed \term{list}{lists} $C$, set $m=D+1$, $q=4D+1$, choose an $m$-ary
\term{projection}{projection} $e_j$, and take $f=f_{W,i}$ on $[q]$, where
$W=\{A\subseteq[q]:|A|\geq2D+1\}$ and $i\in[q]$ is arbitrary.
Choose $b\notin C(e_j)$. Send $C(f)$ to $b$, send $D$ unmarked
coordinates bijectively to $[m]\setminus\{j\}$, and send all remaining
coordinates to $j$. This map $\pi$ is onto, and at least $2D+1$ source
coordinates map to $j$. Therefore $f^\pi=e_j$, whereas
$\pi(C(f))\cap C(e_j)=\varnothing$.

This separation is for the \term{function-minion}{function minion} $\QQ$.
\end{example}

\subsection{A separation at the Barto--Kozik condition}\label{app:injective}

\begin{example}[A finite-template separation]\label{ex:st}
\AP\phantomintro{threshold-minion}Let $\mathrm{ST}$ be the Boolean \term{minion}{minion} generated by
\[
 g_{2m+1}(x_1,\ldots,x_{2m+1})
 =\mathbf1\left[x_1+\sum_{j=1}^{m}2^j(x_{2j}-x_{2j+1})>0\right],
 \qquad m\geq0.
\]
Here $\mathbf1[P]$ is one if the statement $P$ holds and zero otherwise.
Banakh and Kozik realize $\mathrm{ST}$ as the \term{polymorphism-minion}{polymorphism minion}
of a finite Boolean \term{template}{promise template} by naming both unary
singletons~\cite[Theorem~3.8]{banakh}. Their proof gives
\term{injective-layered-choice}{injective layered choice} for $\mathrm{ST}$
\cite[Observation~3.9 and the proof of Theorem~3.2 in Section~5.2]{banakh}.
Their hardness proof~\cite[Theorem~3.1 and Appendix~B]{banakh} uses smooth layered
Label Cover. \resultref{Theorem}{thm:minion-reduction} gives a
PCP-free reduction through the injective variant of the Barto--Kozik
condition in Section~\ref{sec:injective}.
For every $d,r$, their counterexample to a $(d,r)$-Barto--Kozik
homomorphism $\mathrm{ST}\to\PP$ uses only coordinate identifications,
so it also excludes a surjective Barto--Kozik homomorphism
\cite[proof of Observation~3.7]{banakh}.
\end{example}

\subsection{\term{consistency-reduction}{Consistency reductions}}\label{app:consistency}
We recall the level construction in \resultref{Theorem}{thm:consistency-algebraic}
and the two properties of consistency reductions used in the comparison, namely
closure under composition and their separation from the chain condition.

\begin{definition}[Levels of a minion {\cite[Definition~3.2]{bhz}}]
\label{def:minion-level}
Fix a \term{minion}{minion} $\mathscr R$ and $k\geq1$.
Choose a finite nonempty family $\mathcal E=(E_x)_{x\in X}$ of finite
nonempty sets. For $j\geq0$ and $\bar x=(x_1,\ldots,x_j)\in X^j$, put
$E_{\bar x}=\prod_{i=1}^jE_{x_i}$; the empty product is a singleton.
Choose elements $r_{\bar x}\in\mathscr R(E_{\bar x})$ for
$\bar x\in X^k$. For $\sigma:[k]\to[k]$, let
\[
 p_{\bar x,\sigma}:E_{\bar x}\to E_{\bar x\circ\sigma},
 \qquad (a_1,\ldots,a_k)\mapsto(a_{\sigma(1)},\ldots,a_{\sigma(k)}).
\]
Require compatibility under reindexing,
\[
 r_{\bar x\circ\sigma}=r_{\bar x}^{p_{\bar x,\sigma}}
 \qquad(\bar x\in X^k,\ \sigma:[k]\to[k]).
\]
An $I$-ary element of the \termdef{minion-level}{$k$-th level}
$\mathrm{lvl}_k(\mathscr R)$ is a triple $(\mathcal E,r,w)$,
where $w=(w_{\bar y})_{\bar y\in X^{k-1}}$ is obtained from some
$z\in X$ and $\beta:E_z\to I$ by
\[
 w_{\bar y}=r_{(z,\bar y)}^{\,\beta\times\mathrm{id}_{E_{\bar y}}}
 \in\mathscr R(I\times E_{\bar y})
 \qquad(\bar y\in X^{k-1}).
\]
The witnesses $z,\beta$ are not part of the triple. For $\pi:I\to J$,
define
\[
 (\mathcal E,r,w)^\pi=(\mathcal E,r,w'),
 \qquad
 w'_{\bar y}=w_{\bar y}^{\,\pi\times\mathrm{id}_{E_{\bar y}}}.
\]
\end{definition}
The fixed data $(\mathcal E,r)$ record a compatible table on products
of $k$ coordinate sets; taking \term{minor}{minors} changes only the
distinguished coordinate set $I$. The witness for the $\pi$-minor is
$z,\pi\circ\beta$, and the \term{minor}{minor} identities follow from
those of $\mathscr R$.

\begin{proposition}\label{prop:consistency-completeness}
For fixed templates and $k$, the map $T_k$ is computable in polynomial
time and satisfies
$\mathbf X\to\mathbf A\Longrightarrow T_k(\mathbf X)\to\mathbf C$.
If some surviving family $F_U$ is empty, then
$T_k(\mathbf X)\not\to\mathbf D$.
\end{proposition}
\begin{proof}
The restrictions of a \term{global-solution}{global $\mathbf A$-solution} survive pruning:
they supply one another's required restrictions and extensions, so
none can be the first deleted \term{assignment}{assignment}. Evaluation at these
restrictions gives compatible maps $\mathbf C^{F_U}\to\mathbf C$,
and hence a map from the quotient.
If $F_U$ is empty, the unique vertex of $\mathbf C^{F_U}$ belongs
diagonally to every relation. Its image in $\mathbf D$ would have
the same property, making every \term{instance}{instance} map constantly to
$\mathbf D$, contrary to the NO-\term{instance}{instance} assumption.
There are polynomially many \term{assignment}{assignments} in all families, and every
pruning step deletes one. The tests, \term{power}{powers}, and quotient can all
be computed in polynomial time.
\end{proof}

\paragraph{Logical characterization.}
A \termdef{datalog-program}{Datalog program} is a finite collection of positive relational rules,
without function symbols, evaluated by repeatedly adding all consequences
until a fixed point is reached. A \termdef{datalog-interpretation}{Datalog interpretation} uses designated
relations defined by \term{datalog-program}{Datalog programs} as domains of tuples and as relations
of an output \term{structure}{relational structure}. It may have finitely many \term{sort}{sorts}; a \termdef{sort}{sort} is a
separately tagged domain, and each argument of a relation has a prescribed
\term{sort}{sort}. A union step merges selected \term{sort}{sorts} by disjoint union and
merges the corresponding relations by union. A \termdef{datalog-unions}{Datalog-with-unions
reduction} is a \term{datalog-interpretation}{Datalog interpretation} followed by such a union step.

\begin{theorem}[Dalmau--Opr\v{s}al]\label{thm:consistency-characterization}
For finite \term{template}{promise templates}, a \term{consistency-reduction}{consistency reduction} exists if and
only if a \term{datalog-unions}{Datalog-with-unions reduction} exists.
The existence of a \term{consistency-reduction}{consistency reduction} is reflexive and transitive.
\end{theorem}
The equivalence is~\cite[Theorem 3.12 and Corollary 3.13]{do}.
Transitivity follows from their composition theorem
\cite[Theorem 3.7]{do}, and reflexivity follows from the identity
interpretation.

\begin{lemma}[Small orbit]\label{lem:orbit}
Suppose there is an \term{injective-chain-homomorphism}{injective chain homomorphism}
$\M\to\N$ of height $h$ and list bound $d$ when tested on
\term{surjective-chain}{surjective minor chains}.
If a finite group $G$ of coordinate permutations fixes $f\in\M(I)$,
then $G$ has an orbit in $\N(I)$ of size bounded in terms of $h,d$.
\end{lemma}
\begin{proof}
Choose $n$ large enough for \resultref{Lemma}{inst:lem:matching} with $t=2$.
Form a chain of $n$ copies of $f$, choosing each arrow independently
and uniformly in $G$. Every arrow is a bijection and hence
is injective on every set of accumulated marks. Write $b$ for the number of pairs of $h$-sets
$F<E$ among these positions. In every such chain some pair has matching
entries, by the lemma applied to the lists in $\N(I)$ with the minor
maps given by its arrows.

Fix a pair $F<E$ and fix every arrow except the one immediately after
$\max F$. Both lists are then fixed. The composite from $\max F$ to
$\max E$ is still uniform in $G$, so the image of each of the at most
$d$ entries on $F$ is uniform on its orbit. If every orbit had size
greater than $bd^2$, the probability of hitting one of the at most $d$
entries on $E$ would be less than $1/b$, even after summing over the
entries on $F$. Summing over the $b$ pairs would give probability less
than one, a contradiction.
\end{proof}

\begin{example}[Consistency does not imply the \term{chain-condition}{chain condition}]
\label{ex:consistency-separation}
Let
\[
 \mathbf H=(\{0,1\};R_\wedge,\{0\},\{1\}),\qquad
 R_\wedge=\{(x,y,z):x\wedge y=z\},\qquad \HH=\Pol(\mathbf H).
\]
There is a $3$-\term{consistency-reduction}{consistency reduction} from $\CSP(K_2)$ to $\CSP(\mathbf H)$.
However, there is no \term{chain-homomorphism}{chain homomorphism} $\HH\to\Pol(K_2)$.
This remains true even if only surjective
\term{injective-chain}{injective chains} are tested, for any choice of bounded marks.
This separation extends the symmetry argument of~\cite[Example C.9]{do}.
\end{example}
\begin{proof}
The \term{polymorphism}{polymorphisms} of $\mathbf H$ are exactly the nonempty conjunctions.
Indeed, preservation of meet makes the inverse image of one an
upward-closed, meet-closed family of Boolean tuples. Preservation of
the two unary relations makes it nonempty and excludes the zero tuple.
On a finite Boolean cube it is therefore a principal filter generated
by a nonzero tuple, which gives precisely a nonempty conjunction.

Suppose the $3$-consistency procedure for two-coloring a graph has no
empty family. Every surviving \term{assignment}{assignment} to the endpoints of a walk, including one
whose endpoints coincide, has the parity prescribed by its length. This follows by
induction: extend it to the endpoints and the penultimate vertex,
then restrict to the shorter walk and to the last edge. An odd cycle
is therefore impossible, while a loop is detected by a local \term{constraint}{constraint}.
Thus a non-bipartite graph produces an empty family, whose zero \term{power}{power}
has both unary relations on its unique vertex and cannot map to
$\mathbf H$. If the input graph $\mathbf X$ is bipartite,
\resultref{Proposition}{prop:consistency-completeness} gives
$T_3(\mathbf X)\to\mathbf H$. This proves the reduction.

For the algebraic obstruction, take $I=\mathbb F_2^t$ and let $G$
be the group of translations of $I$. The conjunction of all coordinates
is fixed by $G$. The \term{operation}{operations} of $\Pol(K_2)(I)$ are exactly the
\termdef{self-dual-function}{self-dual Boolean functions}, namely those satisfying
$g(\neg x)=1-g(x)$.
Every nonidentity translation $\tau$ is a fixed-point-free involution.
Choose $x\in\{0,1\}^I$ with opposite bits at the two coordinates of
each $\tau$-pair. For every \term{self-dual-function}{self-dual} $g$,
\[
 g^\tau(x)=g(\neg x)=1-g(x)\ne g(x).
\]
Consequently every $G$-orbit in $\Pol(K_2)(I)$ has size $2^t$.
An \term{injective-chain-homomorphism}{injective chain homomorphism} on these
surjective chains would force an
orbit of bounded size by \resultref{Lemma}{lem:orbit}. Taking $t$
large enough gives a contradiction.
\end{proof}

\subsection{Logspace construction and decoding}\label{app:implementation}
\begin{proposition}[\term{logspace}{LOGSPACE} implementation]\label{prop:unpruned-logspace}
For fixed finite templates and $k$, the \term{unpruned-construction}{unpruned local-power construction}
$\widetilde T_k$ of \resultref{Definition}{def:unpruned} is computable in
\term{logspace}{LOGSPACE}. For the coloring application, replacing a quotient with
a loop by $K_{n+1}$ preserves this bound.
\end{proposition}
\begin{proof}
Let $N$ be the input length. Since the templates and $k$ are fixed,
each $U$ can be stored in $O(\log N)$ space, and
$|F_U|\leq|A|^k$ is a constant. Enumerate the \term{assignment}{assignments} on $U$ and
check each against the input \term{constraint}{constraints} by rescanning the input.
This enumerates $F_U$, detects empty families, and computes each
restriction map in \term{logspace}{logspace}. Each \term{power}{power} $\mathbf C^{F_U}$ has constant
size, so the disjoint union, its relations, and the generating
identifications can also be enumerated in \term{logspace}{logspace}.

Regard the generating identifications as edges of an undirected graph
on this disjoint union. The graph has polynomially many vertices and
\term{logspace}{logspace}-computable adjacency. Two vertices are identified precisely
when they are connected. Reingold's theorem~\cite[Theorem~4.1]{reingold} decides
this in \term{logspace}{logspace}. Represent each component by its least vertex in
the enumeration; scanning candidate vertices and testing connectivity
computes that representative in \term{logspace}{logspace}. We can therefore output
the quotient vertices and relation tuples in \term{logspace}{logspace}, suppressing
duplicate tuples by enumeration if required. The output has polynomial
size. This proves the asserted bound on the \term{instance}{instance} map.

For the coloring application, a quotient has a loop precisely when
some edge of the disjoint union has both endpoints in one equality
component. Enumerate the edges and use the same connectivity test
to detect this in \term{logspace}{logspace}, before producing the output. The fixed
NO \term{instance}{instance} $K_{n+1}$ can then be output whenever required.
\end{proof}

\begin{lemma}[Finite matrix alternative]\label{lem:edge-matrix}
Let $M$ be a finite zero--one matrix with nonempty sets of rows and
columns, and $0<\delta<1$. One can find either a distribution on the
rows giving the ones in every column mass less than $\delta$, or a
distribution on the columns giving the ones in every row mass at
least $\delta/4$. For fixed rational $\delta$ this takes polynomial time.
\end{lemma}
\begin{proof}
Give each of the $N$ rows weight one. In a fixed order, take the first column whose ones have
at least a $\delta$ fraction of the total weight. Record it and double the weights
of the rows where it has a zero. If no column qualifies, normalize
the row weights and stop. Otherwise run for
$H=\lceil4/\delta\rceil\lceil\log_2(2N)\rceil$ rounds.
The total final weight is at most $N(2-\delta)^H$. A row having ones
in $a$ of the recorded columns has weight $2^{H-a}$. Therefore
\[
 a\ln2\ \ge\ -H\ln(1-\delta/2)-\ln N
             \ \ge\ H\delta/2-\ln N\ \ge\ H\delta/4 .
\]
The uniform distribution on the recorded columns, with repetitions,
has the required mass in every row. The weights have $O(H)$ bits.
\end{proof}

\paragraph{The ordinary two-level theorem.}\label{app:ordinary-baby-proof}
\begin{proof}[Proof of \resultref{Theorem}{inst:thm:bk}]
We use the argument of Barto and Kozik~\cite[Section~3.1]{bk-unpublished}.
Allow separate bounds $u,\ell$ on the upper lists $J$ and lower lists $K$.
Fix $m$ and induct lexicographically on $(\ell,u)$, always taking $n=p$.
For $u=\ell=1$ take $p=2m$, $q=m$. Any two lower scopes lie in a
common upper scope, so their unique entries agree on the intersection.
They glue to an $m$-solution of $K$.

Otherwise take arities $(a,b)$ for upper and lower bounds $(\ell,1)$,
and $(s,t)$ for $(u-1,\ell)$ if $u>1$. Set $s=t=1$ if $u=1$.
The first call has rank $(1,\ell)$, which is smaller even when $\ell=1$
because then $u>1$. The second call decreases $u$. Put
\[
 q=a+\binom ab t,\qquad M=\binom st q,\qquad
 p=1+\max\{s,q+\ell M\}.
\]
Suppose every $b$-set $W$ has a tuple $z_W$ and a $t$-set $Y_W$ such
that $z_W\in K(Z)|_W$ whenever $Z$ is a $q$-set containing $W\cup Y_W$.
For each $a$-set $X$, choose a $q$-set $Z_X$ containing $X$ and all
$Y_W$ for $W\in\mathcal P_b(X)$. The upper lists $K(Z_X)|_X$ and lower
singletons $\{z_W\}$ have ordinary overlap. All their entries are
restrictions of entries of $K$, so induction gives an $m$-solution of $K$.

Otherwise fix a $b$-set $W$ where every tuple can be avoided above
every prescribed $t$-set. Choose a $q$-set $Z_0\supseteq W$.
Some $z\in K(Z_0)|_W$ has the following property. For every set $T$ of
at most $M$ variables, some $p$-set $U\supseteq W\cup T$ has
$z\in J(U)|_W$. Indeed, if every candidate $z$ had a blocking set
$T_z$, a $p$-set containing $Z_0$ and all the $T_z$ would contradict
ordinary overlap at $Z_0$.

For each $t$-set $Y$ choose a $q$-set $Z_Y\supseteq W\cup Y$ with
$z\notin K(Z_Y)|_W$. For each $s$-set $X$, the union of the $Z_Y$
over $Y\in\mathcal P_t(X)$ contains $X$ and has at most $M$ variables.
Choose a $p$-set $U_X$ containing that union with $z\in J(U_X)|_W$.
Delete from $J(U_X)$ all entries restricting to $z$ on $W$, then
restrict the survivors to $X$. For every $Y\in\mathcal P_t(X)$, ordinary
overlap gives an upper entry matching an entry of $K(Z_Y)$ on $Z_Y$.
It survives because $K(Z_Y)|_W$ avoids $z$. Thus the new upper lists
are nonempty, have size at most $u-1$, and have ordinary overlap with
$K(Z_Y)|_Y$. For $u=1$ a survivor is impossible. Otherwise induction
gives an $m$-solution that lifts to the original system supplying its entries.

On finite explicit input, break ties by input order. A candidate forced
tuple on $W$ can be enumerated among restrictions of lower entries on
scopes containing $W$. Every other test scans fixed-size sets and list
entries. Store variable indices and pointers to value names, comparing
names by rescanning the input. Regenerate the derived lists on demand.
The induction depth and all arities are fixed, so outputting the chosen
system and the assignment one variable at a time takes logarithmic
work space~\cite[Appendix~B]{bk-unpublished}.
\end{proof}

\paragraph{The empty-mark case of \resultref{Theorem}{thm:chain-gap}.}\label{app:chain-logspace}
Under ordinary \term{chain-consistency}{chain consistency} the two children at a split can be joined by deterministic
choices. We give the size bounds and choices here; they preserve the
ordinary theorem for arbitrary value sets and the logspace bound for
finite explicit input. For $h=1$ use \resultref{Theorem}{inst:thm:bk}.
For $h\ge2$ take the full binary tree of the height excluded by the
matching argument in Section~\ref{sec:certificate}. Prescribe sizes
recursively at a node with minimum size $k$ and a required set of at
most $\ell$ variables. Start with $k=a$ and $\ell=0$. At a leaf use
$h$ consecutive sizes with smallest size $\max(k,\ell)$. If each
child has $m$ positions, use \resultref{Theorem}{inst:thm:bk} with
list bound $d\binom mh$ to obtain sizes $p>q$ and a threshold $n$.
Prescribe the lower child with minimum size $k$ and budget $\ell+q$.
If its largest size is $k_D$, prescribe the upper child with minimum
size $k_D+1$ and budget $p+\binom pq k_D$. Take the threshold for $|V|$
to be at least the largest prescribed size and every $n$ so obtained.

Choose a node of least height for which some set $Z$ within its budget
cannot be retained throughout a block. Such a node exists since no root
block exists, and every leaf can retain its required set. For every
$q$-set $X$, its lower child admits a block $D_X$ retaining $X\cup Z$.
For every $p$-set $T$, its upper child admits a block $U_T$ retaining
$T\cup\bigcup_{X\in\mathcal P_q(T)}\max D_X$. At $X\subseteq T$ the concatenation
$U_T D_X$ retains $Z$ and has the prescribed sizes. Some upper face
therefore matches a lower face. Restrict all upper face entries to $T$
to form $J(T)$, and all lower face entries to $X$ to form $K(X)$.
These lists meet the hypotheses of \resultref{Theorem}{inst:thm:bk}.
All these choices also work on an infinite variable set.

For finite explicit input the tree and all size bounds depend only on
$a,h,d$. Enumerate nodes by increasing height, from left to right
at each height. For each node enumerate the permitted sets $Z$, and
for each $Z$ enumerate the decreasing chains of the prescribed sizes
whose smallest member contains $Z$. Use lexicographic order on sets
and chains, using the input indices of the variables. To test whether
a candidate is a block, inspect each of its internal splits. For each
pair of $h$-faces on opposite sides, scan their lists for entries
agreeing on the smaller domain. A chain is a block exactly when no
such pair matches at any split. This finds the first node and $Z$ for
which no candidate is a block.

For this node and $Z$, use the first qualifying lower block $D_X$ for
each $X$. On a query for $U_T$, recompute the $D_X$ for
$X\in\mathcal P_q(T)$ to form the required padding set, then take the first
qualifying upper block. Generate $J(T)$ and $K(X)$ by restricting
their face-list entries, suppressing duplicates by rescanning earlier
entries. Each chain and padding set contains a bounded number of
variables. Storing their input indices and pointers to value names,
and comparing names by rescanning, uses $O(\log N)$ space. The two
families of lists have polynomial total size. Simulate the decoder of
\resultref{Theorem}{inst:thm:bk} on these lists, regenerating its input
symbols on demand, to output a solution in $O(\log N)$ space.

\paragraph{Proof of the \term{logspace}{LOGSPACE} decoding claim in \resultref{Theorem}{thm:minion-reduction}.}\label{app:chain-decoding-logspace}
For the ordinary \term{chain-homomorphism}{chain homomorphism}, the input consists of $\mathbf X$
and an explicitly represented \term{homomorphism}{homomorphism}
$q:\widetilde T_k(\mathbf X)\to\mathbf D$.
For each bounded set $U$, enumerate $F_U$ in a fixed order.
Each table $f_U$ is obtained by evaluating $q$ on the corresponding
quotient representatives, which are computable in
\term{logspace}{LOGSPACE} by \resultref{Proposition}{prop:unpruned-logspace}.
The finite templates and $k$ bound all these table sizes by a constant.
The values of $\Xi$ on the resulting bounded
\term{minor-chain}{minor chains} can therefore be fixed in the algorithm.
Evaluating $b_g$ as in the main proof gives
\term{logspace}{LOGSPACE} query access to each $L(C)$.
Simulate the reconstruction algorithm just proved on the polynomial-size
explicit encoding of these \term{list}{lists}, regenerating requested
symbols in \term{logspace}{LOGSPACE}. This gives the required
\term{search-reduction}{search reduction} with a
\term{logspace}{LOGSPACE} \term{decoder}{search decoder}.
If $|X|<N_0\leq k$, enumerate the bounded set $F_X$ instead and output
the first member composed with a fixed promise
\term{homomorphism}{homomorphism} $\mathbf A\to\mathbf B$.
\clearpage
\section{Surjective variants}\label{app:surjective}
In this section we prove the implications in the right panel of the diagram
in Section~\ref{sec:reductions}. \term{consistency-pruning}{Consistency pruning}
makes the restriction maps between surviving local solutions surjective.

\subsection{\term{surjective-minor-homomorphism}{Surjective-minor homomorphisms} and \term{arc-consistency}{arc-consistency construction}}\label{sec:arc}
\begin{definition}[\term{surjective-minor-homomorphism}{Surjective-minor homomorphism}]
A \termdef{surjective-minor-homomorphism}{surjective-minor homomorphism} $\xi:\M\to\N$ is an \term{arity}{arity}-preserving
map satisfying
\[
 \xi(f^\pi)=\xi(f)^\pi
 \qquad\text{whenever }\pi:I\twoheadrightarrow J.
\]
The adjective refers to the \term{coordinate-map}{coordinate map} $\pi$; no surjectivity
of $\xi$ is required.
\end{definition}

To express surjective preservation as ordinary
\term{minor}{minor} preservation, record a set of coordinates on which
each \term{operation}{operation} is represented. An arbitrary
\term{coordinate-map}{coordinate map} is surjective onto the image of
this recorded set.
\begin{definition}[The \term{minion}{minion} $\omega(\M)$]
\AP\phantomintro{support-construction}
For a \term{minion}{minion} $\M$, define
\begin{equation}\label{eq:omega}
 \omega(\M)(I)=\{(S,f):\varnothing\ne S\subseteq I,\ f\in\M(S)\},
 \qquad
 (S,f)^\pi=(\pi(S),f^{\pi|_S}).
\end{equation}
In this formula $\pi|_S:S\to\pi(S)$ is surjective.
The set $S$ is the \termdef{support}{support} of the element $(S,f)$.
The \term{support}{support} is specified as part of the element, even
when $f$ has \term{dummy-coordinate}{dummy coordinates}.
\end{definition}
The \term{minor}{minor} identities for $\omega(\M)$ follow immediately from those
for $\M$. This is the construction of~\cite[Definition 5.4]{do}.

\AP\phantomintro{arc-consistency}The corresponding
\term{arc-consistency}{arc-consistency construction} retains possible
values at each variable and possible tuples at each
\term{constraint}{constraint}, then glues the associated powers.
Given an input $\mathbf X$, start with $F_v=A$ for every variable $v$.
For each \term{constraint}{constraint} $c=(R,v_1,\ldots,v_m)$ put
\[
 E_c=R^{\mathbf A}\cap(F_{v_1}\times\cdots\times F_{v_m}).
\]
Repeatedly replace each $F_{v_i}$ by its intersection with the
$i$-th \term{coordinate-projection}{coordinate projection} of $E_c$, and recompute the sets $E_c$, until no
set changes. In the resulting \term{structure}{relational structure}, take a copy of
$\mathbf C^{F_v}$ for each $v$ and a copy of $\mathbf C^{E_c}$ for
each \term{constraint}{constraint} $c$. For every \term{coordinate-projection}{coordinate projection}
$\rho_{c,i}:E_c\to F_{v_i}$, identify $x\in C^{F_{v_i}}$ with
$x\circ\rho_{c,i}\in C^{E_c}$. Relations in the quotient are the images
of the relations in these \term{power}{powers}. This is the \term{arc-consistency}{arc-consistency
construction} of~\cite[Definition 5.1]{do}.

\begin{theorem}[Dalmau--Opr\v{s}al]\label{thm:arc}
The \term{arc-consistency}{arc-consistency construction} is a reduction in
\eqref{eq:direction} if and only if there is a \term{surjective-minor-homomorphism}{surjective-minor
homomorphism} $\M\to\N$.
\end{theorem}
Dalmau--Opr\v{s}al~\cite[Theorem~5.5]{do} characterize the construction
by $\Hom(\omega(\M),\N)$. \resultref{Proposition}{prop:support} below
translates their condition.

\begin{example}[Preserving surjective minors]\label{ex:surj-not-ordinary}
Let $\mathscr T$ be the majority minion of \resultref{Example}{ex:maj}.
The map $f\mapsto(I,f)$ from $\mathscr T(I)$ to $\omega(\mathscr T)(I)$
preserves surjective minors. Suppose there were an ordinary minion
homomorphism $\mathscr T\to\omega(\mathscr T)$. Every operation is a
minor of ternary majority, so every image would have support of size at
most three. Taking these supports as coordinate lists would give an
exact $3$-set-valued homomorphism to $\PP$, since a minor sends a
support $S$ to $\pi(S)$. This contradicts \resultref{Example}{ex:maj}.
\end{example}

\subsection{\term{surjective-bk}{Surjective Barto--Kozik homomorphisms}}\label{sec:surj-bk}

\begin{definition}
A \termdef{surjective-bk}{surjective $(d,r)$-Barto--Kozik homomorphism}
has the lists of \resultref{Definition}{def:bk} and requires~\eqref{eq:bk}
for every \term{surjective-chain}{surjective minor chain} of $r$ arrows.
Write $\sBK_{d,r}(\M,\N)$ for existence of such a map, and $\sBK(\M,\N)$
if some finite $d,r$ suffice.
\end{definition}

Every \term{bk-homomorphism}{Barto--Kozik homomorphism} restricts to surjective chains.
With $d=r=1$ the condition is exactly preservation of surjective
minors, since intersecting singletons are equal.
\resultref{Example}{ex:quorum} gives a surjective $(1,2)$-Barto--Kozik
homomorphism to $\PP$ and rules out every one-arrow bound, already
using surjections. For finite templates $\sBK(\M,\N)$ implies a
consistency reduction by~\cite[Corollary~C.6]{do} and
\resultref{Proposition}{prop:support}.

\subsection{\term{surjective-chain-homomorphism}{Surjective chain homomorphisms}}\label{sec:surj-chain}

\begin{definition}[\term{surjective-chain-homomorphism}{Surjective chain homomorphism}]\label{def:surj-chain}
A \termdef{surjective-chain-homomorphism}{surjective $(h,d)$-chain homomorphism}
assigns lists as in \resultref{Definition}{def:chain} to surjective
minor chains with $h$ operations. The \termdef{surjective-chain-condition}{surjective chain condition}
requires the transported face lists to intersect on every surjective
minor chain with $h+1$ operations. Write $\sCh_{h,d}(\M,\N)$ for its
existence, and $\sCh(\M,\N)$ if some finite $h,d$ suffice.
\end{definition}

The \term{injective-variant}{injective variant} uses one choice of bounded
\term{coordinate-marks}{coordinate marks} and tests the intersection on
every chain that is both surjective and \term{injective-chain}{injective}.
For a single-output rule, exact lists, intersecting lists, or a
Barto--Kozik homomorphism the same two restrictions apply to the
respective defining condition.

Every \term{chain-homomorphism}{chain homomorphism} restricts to \term{surjective-chain}{surjective minor chains}. One support
construction describes all three conditions.

\begin{proposition}[Support translation]\label{prop:support}
For each of the five rows of the diagram in Section~\ref{sec:reductions},
with or without the \term{injective-variant}{injectivity requirement},
the surjective version from $\M$ to $\N$ exists if and only if the
unrestricted version from $\omega(\M)$ to $\N$ exists, with the
same list, height and mark bounds, where applicable.
\end{proposition}
\begin{proof}
For a surjection $\pi:I\to J$ we have $(I,f)^\pi=(J,f^\pi)$.
Thus a rule on $\omega(\M)$ gives the surjective rule on $\M$ by using
full supports.

Conversely, replace each input $(S,f)\in\omega(\M)(I)$ by $f\in\M(S)$.
On a chain restrict each arrow $\pi$ to $\pi|_S:S\to\pi(S)$, which is
surjective. Apply the given rule to these inputs. If the last support
is $S\subseteq I$, take the minor of each output along the inclusion
$\iota_S:S\hookrightarrow I$.
Since $\pi\circ\iota_S=\iota_{\pi(S)}\circ(\pi|_S)$, extending by
inclusion commutes with transport. It preserves the defining equality
for single outputs, the witness for a compatible pair of operation
lists, and the common entry for all face lists of a chain.
It also carries equality of exact lists to equality of their images.
For the injective variants, give $(S,f)$ the marks of $f$ viewed as
elements of $I$ via $S\hookrightarrow I$. The accumulated marks at
each position are exactly the images of those on the restricted chain.
A chain satisfying the test in $I$ therefore satisfies it on the
supports. In the converse direction take the marks at full supports.
Inclusions preserve the mark bounds, and list sizes cannot increase.
\end{proof}

Apply \resultref{Proposition}{prop:basic} to $\omega(\M)$ and use
the support translation. A surjective $(d,r)$-Barto--Kozik homomorphism
gives a surjective $(r,rd)$-chain homomorphism. Height one gives the
one-arrow condition, and singleton lists at any height give precisely
the surjective-minor homomorphisms.

\begin{theorem}[Surjective chain-homomorphism reduction]\label{thm:surj-minion-reduction}
For the finite templates in~\eqref{eq:direction}, if there is a
\term{injective-chain-homomorphism}{homomorphism on injective chains} from $\M$ to $\N$
with the test restricted to \term{surjective-chain}{surjective minor chains},
then a \term{consistency-reduction}{consistency reduction} exists with a
polynomial-time \term{decoder}{search decoder}.
\end{theorem}
\begin{proof}
Use the pruned construction $T_k$ from \resultref{Definition}{def:consistency},
with the size chosen in \resultref{Theorem}{thm:minion-reduction}.
\resultref{Proposition}{prop:consistency-completeness} gives completeness,
handles empty families, and bounds the construction time.
The surviving families satisfy~\eqref{eq:onto}, so their restriction
maps are surjective. Apply the soundness argument of
\resultref{Theorem}{thm:minion-reduction} to these families: all induced \term{minor-chain}{minor
chains} are now surjective, so the hypothesis gives the required face intersections on the
\term{injective-chain}{injective chains}. The marks are still local
assignments on the current scope. \resultref{Theorem}{thm:chain-gap}
therefore reconstructs a solution in polynomial time, including the
time to obtain the pruned families.
\end{proof}

The converse fails for finite templates by \resultref{Example}{ex:consistency-separation}.
\clearpage
\section{Comparison and composition of \term{chain-homomorphism}{chain homomorphisms}}\label{app:chain-properties}

\begin{proposition}[From Barto--Kozik to chain homomorphisms]\label{prop:basic}
For positive parameters,
\begin{align*}
 \BK_{d,r}(\M,\N)&\Longrightarrow\Ch_{r,rd}(\M,\N),\\
 \Ch_{1,d}(\M,\N)&\Longleftrightarrow\BK_{d,1}(\M,\N),\\
 \Ch_{h,1}(\M,\N)&\Longleftrightarrow\Hom(\M,\N).
\end{align*}
The same three implications hold for the
\term{injective-variant}{injective variants}, with the same bound on
\term{coordinate-marks}{coordinate marks}.
\term{precomposition}{Precomposition} and \term{postcomposition}{postcomposition} by ordinary \term{minion-homomorphism}{minion homomorphisms}
preserve the parameters of a chain homomorphism.
\end{proposition}
\begin{proof}
Given BK vertex \term{list}{lists}, put on a \term{minor-chain}{minor chain} with $r$ \term{operation}{operations} the union of its $r$
\term{list}{lists}, \term{transport}{transported} to its end. On a \term{minor-chain}{minor chain} with $(r+1)$ \term{operation}{operations}, the \term{compatible-pair}{compatible pair}
has a common terminal image. Every $r$-\term{face}{face} retains at least one member
of that pair, so its union contains this common image. The bound is $rd$.
Height one is exactly the
two-\term{list}{list} intersection condition on an arrow.

For singleton \term{chain-list}{chain lists}, write $v(F)$ for the unique value on
a \term{minor-chain}{minor chain} $F$, and define $\xi(f)$ using the identity \term{minor-chain}{minor chain} with $h$ \term{operation}{operations} at $f$.
Given $f\xrightarrow\pi g$, let $F_j$ contain $h-j$ copies of $f$
followed by $j$ copies of $g$, for $0\leq j\leq h$.
Use identity maps within each run and $\pi$ between the runs.
For $1\leq j\leq h$, compare the \term{face}{faces} of the \term{minor-chain}{minor chain} with $(h+1)$ \term{operation}{operations} with
$h+1-j$ copies of $f$ followed by $j$ copies of $g$.
Deleting an $f$ gives $F_j$; deleting a $g$ gives $F_{j-1}$.
The equality of the transported singleton entries gives $v(F_0)^\pi=v(F_1)$ when $j=1$, and
$v(F_{j-1})=v(F_j)$ when $j>1$, since both endpoints are then $g$.
Thus $\xi(f)^\pi=\xi(g)$. Conversely, a minion homomorphism $\xi$ gives the singleton
$\{\xi(g)\}$ on each chain ending at $g$. Precomposition preserves the
coordinate maps of a chain, and postcomposition sends a common entry
of the face lists to a common entry of their images.
For the injective variants use the given marks throughout. A subchain
of an injective chain is injective. In the singleton argument, inserting
identity arrows and repeating either endpoint of an injective arrow
preserves injectivity on the accumulated marks.
\end{proof}

\begin{theorem}[Composition of chain homomorphisms]\label{thm:chain-composition}
If $\Xi:\M\to\N$ and $\eta:\N\to\mathscr Q$ are \term{chain-homomorphism}{chain homomorphisms}
with parameters $(h,d)$ and $(k,e)$, then there is a chain homomorphism
$\M\to\mathscr Q$ whose parameters depend only on $h,d,k,e$.
\end{theorem}
\begin{proof}
Choose $H\ge h+k-1$ so that \resultref{Lemma}{inst:lem:matching} applies
to $H+1$ positions with list bound $d$, face size $h$, and $t=k+1$.
To form the list $\Theta(F)$ on an $H$-position chain $F$, choose an
$h$-subchain $B$ and $k-1$ later positions of $F$. For each
$g\in\Xi(B)$, follow $g$ by its minors at those positions. Apply $\eta$
to this $k$-position chain and transport its output list to the end of
$F$. Take the union over all choices. These lists are nonempty, and
there are at most $de\binom{H}{h+k-1}$ entries in the union.

Now let $C$ have $H+1$ operations on coordinate sets $I_i$. Apply
\resultref{Lemma}{inst:lem:matching} to $S_i=\N(I_i)$ with the minor
maps $u\mapsto u^{\pi_{ij}}$ and lists $\Xi$. This gives disjoint
$h$-subchains $B_0<\cdots<B_k$ and entries $g_j\in\Xi(B_j)$ forming
a minor chain. Its $k$-faces have $\eta$-lists with a common image at
the end of $B_k$. Transport that image to the end of $C$ and call it $z$.

Each $H$-face $F$ of $C$ misses a position of at most one $B_j$.
Discard that $B_j$, or any one if all lie in $F$. The first remaining
subchain and the endpoints of the other $k-1$ are among the choices
defining $\Theta(F)$. They give the corresponding $k$-face of the
chain of the $g_j$. Its list has an entry with image $z$ at the end
of $C$. Thus $z$ belongs to every transported face list.
\end{proof}

The composition proof also applies when the first chain homomorphism is
\term{injective-chain-homomorphism}{injective} and the second is an ordinary
\term{chain-homomorphism}{chain homomorphism}. Keep the marks of the first
map. On an injective chain every subchain used to obtain the $g_j$ is
injective, and the second map can be evaluated on the resulting chain.
Precomposition of an injective chain homomorphism by a minion homomorphism
$\alpha$ uses the marks $S(\alpha(f))$ on $f$.
\clearpage
\section{Proofs for unate Boolean polymorphisms}\label{app:unate-proofs}
In this section we prove the \term{direction-certificate}{direction certificate} bound, the rotation obstruction
for \term{increasing-operation}{increasing operations}, and the passage from that obstruction to an
\term{injective-chain-homomorphism}{injective chain homomorphism}.

\subsection{Cancellation and block symmetry}
In this section we prove \resultref{Proposition}{prop:unate-certificates}.
For a given \term{unate-operation}{unate operation} $g$, label each increasing coordinate positive
and each decreasing coordinate negative, assigning either sign to a
\term{dummy-coordinate}{dummy coordinate}. Write $h$ for the increasing
Boolean function obtained by complementing the negative inputs of $g$.
Only $g$ is used to take minors. For a coordinate $x$, a set $B$ of other
coordinates is a \termdef{substitute}{substitute} for $x$ if
\[
          h(Z\cup\{x\})\le h(Z\cup B)
          \qquad(Z\cap(B\cup\{x\})=\varnothing).
\]
Write $x\preceq B$ for this inequality. A collection of many disjoint
\term{substitute}{substitutes} lets us change all coordinates read by a predictor while
controlling its output.

\begin{lemma}\label{lem:unate-substitutes}
For each $k\ge1$ there is $c$ such that every $f$ in a minion of
\term{unate-operation}{unate} Boolean operations has a
\term{direction-certificate}{direction certificate} of size at most $c$,
or has a minor $g$ in which every coordinate has $k$ pairwise disjoint
\term{substitute}{substitutes} of size at most two.
\end{lemma}

\begin{proof}
For any set $S$ of coordinates of $f$, identifying all inputs in $S$
gives a \term{unate-operation}{unate} minor. Thus the differences $f(Z\cup S)-f(Z)$ for
$Z\cap S=\varnothing$ are either all nonnegative or all nonpositive.
Let $\sigma(S)\in\{-1,0,1\}$ be the sign of their average over a uniform
$Z$ outside $S$. In particular $\sigma(S)=0$ means every difference is zero.
Adding an increasing coordinate to $S$ can only raise the average, since
this fixes that input to one in the first term and to zero in the second.
Removing a decreasing coordinate has the same effect. Consequently
if $P,N$ are the positive and negative coordinate sets, any $S$ with
$\sigma(S)\ge0$ gives the \term{direction-certificate}{increasing certificate} $(S\cap P,N\setminus S)$.
Dually $\sigma(S)\le0$ gives the \term{direction-certificate}{decreasing certificate}
$(S\cap N,P\setminus S)$. Disjoint unions of increasing sets are
increasing, since their inputs can be changed in successive steps.

Put $s=k+1$ and suppose that both directions lack \term{direction-certificate}{certificates} of size
at most $100s$. In particular both $P$ and $N$ have more than $100s$
coordinates, by applying the preceding observation to the empty set.
Choose $T_-\subseteq N$ and $T_+\subseteq P$ maximizing their combined
size subject to the existence of $s$ distinct $u\in P\setminus T_+$
with $\sigma(T_-\cup\{u\})\ge0$ and $s$ distinct $v\in N\setminus T_-$
with $\sigma(T_+\cup\{v\})\le0$. Empty sets are feasible. Retain one
set $U$ of the $s$ positive witnesses and one set $V$ of the $s$ negative
witnesses. At least $100s-1$ negatives remain outside $T_-$, since
$T_-\cup\{u\}$ gives an \term{direction-certificate}{increasing certificate}. The dual bound holds
outside $T_+$.

Choose $8s$ negative test coordinates outside $T_-\cup V$, and $8s$
positive test coordinates outside $T_+\cup U$. For a negative test $j$,
fewer than $s$ coordinates $i\in P\setminus T_+$ satisfy
$\sigma(T_-\cup\{i,j\})>0$. Otherwise $j$ could be added to $T_-$
while retaining $V$ and $s$ positive witnesses. Call $i$ exceptional
if it satisfies this strict inequality for at least $4s$ negative tests.
Counting the pairs $(i,j)$ gives fewer than $2s$ exceptional positives.
Define the exceptional negatives by the reverse inequalities. There
are fewer than $2s$ of these as well.

For every exceptional positive $i$, take a block $B_i$ consisting of $i$
and negative coordinates from outside $T_-$, $V$, the negative tests and
the exceptional negatives. Choose these blocks disjoint, maximizing their
total size subject to $\sigma(T_-\cup B_i)\ge0$ for each $i$.
The singletons are feasible, since removing $j$ from a positive test
comparison can only increase its sign. If any $B_i$ were chosen,
at least $s$ eligible negatives $j$ remain unused. Indeed, each $B_i$ is
increasing after removing $T_-$ from $T_-\cup B_i$. Thus the set
$T_-\cup\bigcup_i B_i$ is the union of $T_-\cup B_i$ for one $i$ with
the other disjoint increasing blocks. It contains fewer than $2s$
positives. If fewer than $s$ eligible negatives remained, it would miss
at most $s+8s+2s+s$ negatives, and give a \term{direction-certificate}{certificate} smaller than
$100s$. By maximality every unused eligible $j$ satisfies
\[
                   \sigma(T_-\cup B_i\cup\{j\})\le0
                   \qquad\text{for every exceptional positive }i .
\]
Perform the dual construction for exceptional negatives. The two
constructions use disjoint coordinates, since exceptional coordinates of
either sign can enter a block only as its distinguished coordinate.

Identify $T_-,T_+$ and each of the enlarged blocks separately, leaving
the remaining inputs single, to obtain $g$. Empty reference sets are
represented by distinct dummy inputs. Denote the reference inputs by
$r_-,r_+$. Give each enlarged input the sign of its distinguished coordinate.
This is an admissible orientation because the block itself has that weak
direction. Weak direction inequalities for unions of blocks survive every
one of these identifications.

Consider a positive input $x\ne r_+$. If $x$ is an enlarged block,
the preceding maximality gives at least $s$ distinct untouched negatives $j$
such that $\{x,r_-,j\}$ is decreasing in $g$. If $x$ is a singleton,
at least $4s$ negative tests gave this comparison, and fewer than $2s$
were enlarged as exceptional negatives. Each of the $s$ witnesses in $U$
still gives a positive input $u$ for which $\{u,r_-\}$ is increasing,
even if the witness was enlarged. In the oriented cube these inequalities are
\[
                x\preceq\{r_-,j\},\qquad r_-\preceq\{u\}.
\]
They imply $x\preceq\{u,j\}$ whenever $u\ne x$. If the outside context
contains $r_-$, first replace $r_-$ by $u$, then replace $x$ by
$\{r_-,j\}$. Otherwise perform the replacements in reverse order. Pairing
distinct $j$ with distinct $u\ne x$ gives $k$ disjoint \term{substitute}{substitutes}. The
reference $r_-$ has its $s$ singleton \term{substitute}{substitutes}. Reversing the signs
treats the negative inputs and $r_+$.
\end{proof}

\begin{proof}[Proof of \resultref{Proposition}{prop:unate-certificates}]
Fix $t$. We show that for $k$ sufficiently large in terms of $t$, the
second conclusion of \resultref{Lemma}{lem:unate-substitutes} gives a
minor that is \term{block-symmetric-operation}{block-symmetric} on blocks
of sizes $t,t+1$.

Given $\alpha\in[1/4,3/4]$, send each positive coordinate of $g$
independently to the first block with probability $\alpha$, and otherwise
to the second. For a negative coordinate use probability $1-\alpha$ for
the first block. In the chosen block pick a uniform input position.
This defines an ordinary random minor of $g$. At an input with densities
of ones $a,b$ on the two blocks, the corresponding independent inputs to
the oriented function $h$ have probabilities
\[
        b+\alpha(a-b)\quad\text{and}\quad 1-a+\alpha(a-b)
\]
of being one on the positive and negative coordinates, respectively.
Both probabilities have slope $a-b$. Thus the mean $F_{a,b}(\alpha)$
is monotone in $\alpha$ for each density pair. For a nonconstant input,
coprimality of $t,t+1$ gives $|a-b|\ge1/(t(t+1))$.

Choose $\varepsilon>0$ so that $3\varepsilon 2^{2t+1}<1$. Divide
$[1/4,3/4]$ into more than $(t+1)(t+2)/\varepsilon$ equal intervals.
The sum of the oscillations over all intervals is at most one for each
density pair. Thus some interval has oscillation at most $\varepsilon$
for every pair. Use its midpoint for the random minor. For a fixed
nonconstant input, couple the endpoint and midpoint inputs to $h$ by
thresholding independent uniform ranks. In increasing order of the
biases write the resulting sets as $L\subseteq X\subseteq H$. Each
coordinate belongs to $X\setminus L$ with probability at least
$\delta>0$, and to $H\setminus X$ with probability at least $\delta$,
where $\delta$ depends only on $t$ and the interval length.

Use ranks uniform on $[M]$, taking a common denominator for all biases
at endpoints and midpoints of the original partition, with $1/M\le\delta$.
At a \term{prediction-witness}{witness} for a nearby color,
each midpoint rank moves by at most one step, so the resulting set lies
between $L$ and $H$. By \resultref{Lemma}{tc-lem:nearby} there is a predictor
reading at most $b=b(M,\varepsilon)$ ranks, on a set $J$, whose answer
lies between $h(L)$ and $h(H)$ except with probability $\varepsilon$.
Independently refresh the ranks on $J$ to obtain $X'$. The predictor
and $h(X')$ are independent.

To bracket $h(X')$ by the same endpoints, choose $l$ disjoint sets
outside $J$, each containing a separate \term{substitute}{substitute} for every $j\in J$.
Use disjoint \term{substitute}{substitutes} across all these choices. Greedy selection works
when $k>b+2bl$, since a previously occupied coordinate meets at most one
candidate in the disjoint family for the next $j$. Each chosen set has
size at most $2b$. The probability that one specified gap contains none
of the $l$ sets is at most $(1-\delta^{2b})^l$, by independence across
the sets. Choose $l$ so twice this probability is at most $\varepsilon$.
All these bounds are independent of $g$ and its arity. For $J$ empty
the bracketing is immediate.

If each gap contains a chosen set, then $h(L)\le h(X')\le h(H)$ for
every filling of $J$. Indeed every occupied member of $J$ in $L$ can be
replaced by its fresh \term{substitute}{substitute} in $X\setminus L$ to yield a subset
of $X\setminus J$. The same replacement in $X'$ using the upper gap
gives a subset of $H\setminus J$. Finally
$\Pr[h(L)\ne h(H)]\le\varepsilon$ by the choice of interval. The
independent predictor and $h(X')$ therefore agree with probability at
least $1-3\varepsilon$. Since $h(X')$ has mean $F_{a,b}$ at the midpoint,
that mean lies within $3\varepsilon$ of an endpoint of $[0,1]$.

Round each midpoint mean to that endpoint. The two constant inputs
already have deterministic outputs. On every input the random minor
disagrees with the rounded table with probability at most
$3\varepsilon$. A union bound over all $2^{2t+1}$ inputs gives one
minor agreeing everywhere with this table of the two densities.
\end{proof}

\subsection{Rotation for increasing operations}
In this section we prove \resultref{Lemma}{lem:monotone-rotation}.
Suppose that $g(S)\le g((S+d)\cup(S+d+1))$ for every $S$.
We evaluate $g$ on random unions of cyclic intervals. First we find a
bias at which a bounded number of intervals predicts the output, while
both outputs occur with positive probability. The assumed inequality
will allow us to rotate the predictor away from all its coordinates.

Fix a prime $p\ge3$. Partition the cycle of length $n=pd+1$ at cuts
$ id+t_i$, $0\le i<p$, where the $t_i$ are independent and uniform on
$\{0,\ldots,W-1\}$ and $d=W+2$. Give interval $i$, from cut $i$ up to
cut $i+1$ in the cyclic order, an independent bit $x_i$ of mean $u$.
Let $H$ be the value of $g$ on the union of the intervals with bit one,
and $Q(u)=\mathbb E H$. The function $Q$ is nondecreasing.

Put $a=2^{-m-2}$. For each $s\in\{m,m+1\}$ there is an interior
$j/s$ with $a<Q(j/s)<1-a$. Otherwise round all the values $Q(j/s)$ to
the nearer endpoint of $[0,1]$. They specify a \term{symmetric-threshold}{symmetric threshold} by
monotonicity. Indeed, choose the cuts once and send each interval
independently to a uniform label in $[s]$. On every input of weight $j$
the resulting minor has mean $Q(j/s)$, so a union bound gives positive
probability of agreeing everywhere with the rounded threshold. Constants
are also \term{symmetric-threshold}{symmetric thresholds}, so $g(\varnothing)=0$ and $g(\Z_n)=1$
under the hypothesis. The two interior grid points differ by at least
$1/(m(m+1))$. On the interval between them $Q\in[a,1-a]$ and
$\min(u,1-u)\ge1/(m+1)$. This is the random identification argument
of Brakensiek, Guruswami and Sandeep~\cite[Lemma~3.4]{bgs}.

To use the \term{nearby-color-predictor}{nearby-color predictor}, we
represent $H$ by independent parameters in which it is increasing.
At boundary $i$, the $W-1$ sites $id,\ldots,id+W-2$ may be assigned
to either neighboring interval. When the adjacent bits are $10$ take
a prefix of these sites, and when they are $01$ take a suffix, in each
case of length $L_i$ uniform on $\{0,\ldots,W-1\}$. At $00$ take
none and at $11$ take all. The other sites are fixed by their interval
bits. With independent $L_i$ this gives the original law conditional
on the bits, since at a $10$ boundary $t_i=L_i$ and at a $01$ boundary
$t_i=W-1-L_i$. At equal bits we may take $t_i=L_i$.
The selected set now increases in each $x_i$ and each $L_i$.

Fix a large integer $M$ in terms of $m$ only and let $W$ be a power of
$M$. Encode $x_i$ by thresholding a uniform rank on $[M]$ at $Mu$,
for $u\in\{0,1/M,\ldots,1\}$. Encode $L_i$ in base $M$ by fresh
uniform digits. Moving every rank and digit by at most one allows bit
bias changes of $1/M$ in either direction. The perturbed length lies
between $L_i-D$ and $L_i+D$ clipped to $[0,W-1]$, where
$D=(W-1)/(M-1)$. Each clipped length law has total variation distance
at most $\theta=D/W\le1/(M-1)$ from the uniform length law.

We bound the effect of changing all these length laws. Freeze all bits
and lengths except the two adjacent bits at one boundary and its length.
Write $H_{ij}$ for the output with adjacent bits $i,j$.
The values $H_{00},H_{11}$ are independent of this length. At fixed
bit probabilities, changing the length law changes the conditional
mean by at most $\theta(H_{11}-H_{00})$.
Raising both bit probabilities by $\theta/\eta$ increases the mean
by at least this amount, as long as they stay in $[\eta,1-\eta]$.
Indeed, for each fixed length first raise the left probability and then
the right. The pivotal edges of $00,10,11$ contribute at least
\[
       (\theta/\eta)\,\eta\bigl[(H_{10}-H_{00})+(H_{11}-H_{10})\bigr].
\]
The same comparison in reverse bounds a downward change. Restoring
one length law at a time and compensating its two neighbors uses each
bit twice. Thus the means of the lower and upper parameter bounds
for all neighboring inputs lie between $Q(u-\gamma)$ and $Q(u+\gamma)$,
where $\gamma=1/M+2/(\eta(M-1))$ and $\eta=1/(2(m+1))$,
whenever $[u-\gamma,u+\gamma]\subseteq[\eta,1-\eta]$.

For $M$ sufficiently large the balanced interval found above contains
more than $32/a$ disjoint intervals $[u-\gamma,u+\gamma]$ centered at
grid points $u$. Since $Q$ increases by at most one, one of these
intervals has variation at most $a/32$. At its midpoint the upper
and lower parameter bounds give the same output except with probability
at most $a/32$, by monotonicity. Apply \resultref{Lemma}{tc-lem:nearby}
with error $a/32$ to the Boolean coloring of the uniform ranks and
digits. Its predictor $J$ thus agrees with $H$ except with probability
$a/16$. It reads digits or ranks from at most $b=b(m)$ interval indices,
independently of $W$ and $p$.

Let $R$ rotate the bits and lengths forward by one interval.
For the chosen set $S$, the translated cut positions in $S+d$ are
the rotated cut positions except that cut zero lies one site earlier,
since $n=pd+1$. Passing from $S+d$ to $(S+d)\cup(S+d+1)$ extends
each run of ones by one site at its right end. Thus the latter union
differs from the rotated union by at most $p+1$ single-site cut moves.
Conditional on the bits the raw cuts are independent and uniform,
and the required shifts depend only on the bits. For fixed other cuts,
moving one cut along its window changes the output at most once by
monotonicity of $g$. Each unit move therefore changes the output with
probability at most $1/W$, including when the window has already been
shifted one site. The spacing $d=W+2$ keeps adjacent windows disjoint
during the comparison. By our assumed inequality,
$\Pr[H=1,H\circ R=0]\le(p+1)/W$. Since both have the same law,
\[
           \Pr[H\ne H\circ R^j]\le 2j(p+1)/W\qquad(0\le j<p).
\]
Choose $p>b^2+2$ prime and then $W$ a large enough power of $M$ to
make $2p(p+1)/W\le a/8$. Some rotation by $j$ moves all indices of
the predictor off themselves, since there are at most $b^2$ differences
between them. Then $J,J\circ R^j$ are independent with common mean in
$[a-a/16,1-a+a/16]$, so their disagreement probability exceeds $a/2$.
The two prediction errors and the rotation estimate bound it by $a/4$.
This contradiction proves \resultref{Lemma}{lem:monotone-rotation}.

\subsection{Direction certificates on an injective chain}
In this section we use \term{direction-certificate}{direction certificates}
to apply the tight-cycle proof to \term{injective-chain}{injective chains}.
\Needspace{9\baselineskip}
\begin{lemma}\label{lem:guarded-cycle}
Let $p$ be prime and $L>1$ satisfy $L\equiv1\pmod p$.
Let $E$ be the set of tuples of $\CYCLE_p[L]$, and let
$\rho_a:E\to\Z_L$ read entry $a$, for $0\le a<p$.
Suppose every operation of a Boolean function minion $\M$ has an
increasing \term{direction-certificate}{direction certificate} of size at most $b$.
If no increasing $F\in\M(E)$ satisfies
\[
                  F^{\rho_0}=\cdots=F^{\rho_{p-1}},
\]
then $\ICh(\M,\PP)$.
\end{lemma}

\begin{proof}
Use the clock of Appendix~\ref{app:tight-cycle}, with block labeling
$\lambda:\Z_N\to\Z_L$ from \resultref{Lemma}{tc-lem:sandwich}.
For $f\in\M(I)$ color $x\in\Z_N^I$ by $c_f(x)=f^{\lambda\circ x}$.
These colorings commute with minors. The palette has size
$q=|\M(\Z_L)|$. Put $s=q(p-1)+1$ and $R=2ps^2$, the distance bound
in the intersection argument of Section~\ref{tc-sec:intersection}.
Choose $N$ divisible by $pL$ with $N/(pL)>4R+4$.

For every $e\in E$ there is an interval $J_e$ of starting positions
$z\in\Z_N$ for which the $p$ readings $\lambda(z-aN/p)$ give $e$,
even when each position is independently moved by at most $R$ steps.
Indeed, write $L=p\ell+1$. In units of clock blocks the turn is
$-\ell-1/p$. The starting block specifies the initial label, and its
$p$ equal subintervals specify which step crosses an extra block boundary.
The extra crossing gives the increment $1-p$ in the labels, and all
other increments are $1$ modulo $L$. This specifies all tuples of $E$.
Take $J_e$ to be the middle half of the corresponding subinterval,
rounding inwards to clock positions. Put $\gamma=\min_e |J_e|/N>0$.

Fix $r$ large enough that
\[
              N^s p^s |E|(1-\gamma^b)^r<1/4 .
\]
For an increasing operation take an empty mark. For each other operation,
take a maximal family of bounded increasing certificates with pairwise
disjoint supports, stopping at $r$ certificates. Here and below the
bound on each certificate is $b$. Mark the union of the chosen supports.
These marks have size at most $rb$.

First consider an \term{injective-chain}{injective chain} of $s$ operations,
each increasing or having $r$ disjoint certificates. For its faces use
the coordinate lists of \resultref{Lemma}{tc-lem:completion} for the
colorings $c_f$, with $2\varepsilon sN^sp^s<1/4$.
The face test applies to arbitrary finite colorings. We verify the
intersection of these transported lists by the same cyclic covering.
Suppose their intersection is empty. Label the terminal coordinates
by missing faces and use the random offsets and the prescribed row-one
input $x=x_1(t,\alpha)$ of~\eqref{tc-eq:block}, for all depth profiles
and \term{arm-completion}{arm completions} on the star product with at least one full row.

For a fixed profile and completion, the coordinates of $x$ on the
first mark are independent and uniform. Indeed, condition on all
offsets except those of one full row $k$. Each marked coordinate $v$
then receives the independent uniform offset at $\pi_{1k}(v)$, and
injectivity makes these indices distinct. If the first operation has
$r$ chosen certificates, fix $e\in E$ and choose $e'\ne e$. Each
certificate $(A,D)$ has probability at least $\gamma^b$ of putting
all $x_v$, $v\in A$, in $J_e$ and all $x_v$, $v\in D$, in $J_{e'}$.
The $r$ events are independent. The choice of $r$ therefore gives
probability greater than $3/4$ that every $e$ receives such a
certificate at every tested input. For an increasing first operation
its empty certificate already has this property.

On this event choose arbitrary inputs $y^a$ at distance at most $R$
from $x-aN/p$. The columns
$\theta(v)=(\lambda(y^a_v))_{0\le a<p}$ belong to $E$ by the clock
sandwich, since $2R\le N/(pL)$. Each fiber $\theta^{-1}(e)$ contains
the required coordinates of a certificate and avoids its forbidden
coordinates. Hence $F=f_1^\theta$ is increasing in every coordinate.
The phase colors are $F^{\rho_a}$, so the hypothesis excludes a common
color in the $p$ boxes of radius $R$.

On the other hand, with probability greater than $3/4$ every turn at
a zero-depth row changes each color distance by at most $2(s-1)$.
Indeed, deletion of that row gives exactly the face-test distribution:
the first remaining full row supplies the uniform tuple, and the turned
block misses its face list. Sum the face-test error over the at most
$sN^sp^s$ choices of row, depths and arms, as in
Section~\ref{tc-sec:intersection}. Choose offsets for which both events
hold. By \resultref{Lemma}{tc-lem:cover}, some cell has the same color
on all rotations. Changing the arms at its centers and pulling witnesses
back to row one uses at most $2(s-1)^2(p-1)+s\le R$ steps, by the
intersection argument in that section. This gives the excluded common
color. Thus the face lists intersect.

It remains to allow operations with fewer than $r$ disjoint
certificates. Use $s+1$ rows. On each $s$-row face list the
transported marks of its rows with such a maximal family, excluding
increasing rows. Also list the transported face-test lists of all
$(s-1)$-row subchains consisting of the other rows. Add an arbitrary
coordinate if the list is empty. The sizes are uniformly bounded.
If two rows $i<j$ with small maximal families occur, a certificate
at row $i$ transports to a bounded increasing certificate at $j$:
injectivity on its support keeps the two parts disjoint, and pulling
a block back proves the direction inequality. This support meets
the mark at $j$ by maximality. A common coordinate transported to the
last row thus appears on every face, since each face retains one of
these two rows. Otherwise choose $s$ rows of the type already treated.
Their subchain is injective, and its face lists have a common
transported coordinate. Every face of the full chain contains at least
one of those shorter faces, so the same coordinate works there.
This gives the required \term{injective-chain-homomorphism}{injective chain homomorphism}.
\end{proof}
\clearpage


\begin{thebibliography}{99}
\small\raggedright
\setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}\setlength{\parskip}{0pt}
\bibitem{paper} OpenAI.
\emph{Hardness of finding large independent sets in three-colorable graphs}.
Preprint dated 24 September 2026, Theorem~1.1 and Lemmas~4.1--4.2.
\href{https://github.com/openai/math/blob/1581d4cbdd69a0faf34b2089614fe2a814316a6a/preprints/Hardness-of-finding-large-independent-sets-in-three-colorable-graphs-September-24-2026/Hardness-of-finding-large-independent-sets-in-three-colorable-graphs-September-24-2026.pdf}{Public repository version}.

\bibitem{fmw} Y.~Fei, D.~Minzer, and S.~Wang.
\emph{On the hardness of $4$-to-$1$ games with perfect completeness}.
\href{https://eccc.weizmann.ac.il/report/2026/179/}{ECCC TR26-179}, first posted 14 September 2026.
Corollaries~1.7 and~1.10 in \href{https://arxiv.org/abs/2610.12378v2}{arXiv:2610.12378v2}, 22 October 2026.

\bibitem{bbko} L.~Barto, J.~Bul\'in, A.~Krokhin, and J.~Opr\v{s}al.
\emph{Algebraic approach to promise constraint satisfaction}.
Journal of the ACM 68(4), Article 28, 2021.
\href{https://doi.org/10.1145/3457606}{Published article}.
\href{https://arxiv.org/abs/1811.00970v3}{Full version}.

\bibitem{kowz} A.~Krokhin, J.~Opr\v{s}al, M.~Wrochna, and S.~\v{Z}ivn\'y.
\emph{Topology and adjunction in promise constraint satisfaction}.
SIAM Journal on Computing 52(1) (2023), 38--79.
\href{https://doi.org/10.1137/20M1378223}{Published article}.
\href{https://www.cs.ox.ac.uk/standa.zivny/publications/kowz23sicomp-topology-preprint.pdf}{Author version}.

\bibitem{bk} L.~Barto and M.~Kozik.
\emph{Combinatorial Gap Theorem and Reductions between Promise CSPs}.
SODA 2022, pp.~1204--1220.
\href{https://doi.org/10.1137/1.9781611977073.50}{Published article}.
Theorem numbers refer to \href{https://arxiv.org/abs/2107.09423v1}{arXiv:2107.09423v1}.

\bibitem{bk-unpublished} L.~Barto and M.~Kozik.
\emph{A baby PCP theorem and new reductions for promise CSPs}.
Unpublished manuscript, undated. Theorem~3.1, Section~3.1 and Appendices~A--B.

\bibitem{do} V.~Dalmau and J.~Opr\v{s}al.
\emph{Local consistency as a reduction between constraint satisfaction problems}.
LICS 2024, Article~29, pp.~1--15.
\href{https://doi.org/10.1145/3661814.3662068}{Published article}.
Numbering follows the \href{https://arxiv.org/html/2301.05084v3}{full version}.

\bibitem{bhz} L.~Barto, M.~Hadek, and D.~Zhuk.
\emph{Toward a Uniform Algorithm and Uniform Reduction for Constraint Problems}.
2026 preprint, arXiv:2604.06335v1.
Definition 3.2 and Theorems 6.7 and 6.14.
\url{https://arxiv.org/html/2604.06335v1}.

\bibitem{reingold} O.~Reingold.
\emph{Undirected connectivity in log-space}.
Journal of the ACM 55(4), Article 17, 2008.
\href{https://doi.org/10.1145/1391289.1391291}{Published article}.
\href{https://omereingold.wordpress.com/wp-content/uploads/2014/10/sl.pdf}{Author version}.

\bibitem{banakh} D.~Banakh and M.~Kozik.
\emph{Injective hardness condition for PCSPs}.
LICS 2024, Article~8, pp.~1--10.
\href{https://doi.org/10.1145/3661814.3662072}{Published article}.
Numbering follows the \href{https://arxiv.org/abs/2405.10774v1}{full version}.

\bibitem{banakh-michno} D.~Banakh and K.~Michno.
\emph{Boolean PCSPs through the lens of Fourier Analysis}.
Accepted for SODA 2027.
\href{https://arxiv.org/abs/2604.22742v2}{Full version, 29 October 2026}.

\bibitem{wrochna} M.~Wrochna.
\emph{A note on hardness of promise hypergraph colouring}.
2022. \url{https://arxiv.org/abs/2205.14719v1}.

\bibitem{project-restricted} \emph{A nonlinear class with a combinatorial boundary homomorphism}.
Unpublished project note, October 2026.
\path{research/coloring-combinatorial/quorum-proof.txt}.

\bibitem{ramsey} F.~P.~Ramsey.
\emph{On a problem of formal logic}.
Proceedings of the London Mathematical Society (2) 30 (1930), 264--286.
\url{https://doi.org/10.1112/plms/s2-30.1.264}.

\bibitem{harner-entringer} C.~C.~Harner and R.~C.~Entringer.
\emph{Arc colorings of digraphs}.
Journal of Combinatorial Theory, Series B 13 (1972), 219--225.
\url{https://doi.org/10.1016/0095-8956(72)90057-3}.

\bibitem{bkn} L.~Barto, M.~Kozik, and T.~Niven.
\emph{The CSP Dichotomy Holds for Digraphs with No Sources and No Sinks
(A Positive Answer to a Conjecture of Bang-Jensen and Hell)},
SIAM Journal on Computing 38(5) (2009), pp.~1782--1802.
\href{https://doi.org/10.1137/070708093}{Published article}.
\href{https://www.karlin.mff.cuni.cz/~barto/Articles/CSPSmooth.pdf}{Author version}.

\bibitem{bgs} J.~Brakensiek, V.~Guruswami, and S.~Sandeep.
\emph{Conditional Dichotomy of Boolean Ordered Promise CSPs}.
TheoretiCS 2 (2023), Article 2, 1--22.
\url{https://doi.org/10.46298/theoretics.23.2}.

\bibitem{bgwz} J.~Brakensiek, V.~Guruswami, M.~Wrochna, and S.~\v{Z}ivn\'y.
\emph{The Power of the Combined Basic Linear Programming and Affine Relaxation
for Promise Constraint Satisfaction Problems}.
SIAM Journal on Computing 49(6) (2020), 1232--1248.
\href{https://doi.org/10.1137/20M1312745}{Published article}.
\href{https://www.cs.ox.ac.uk/standa.zivny/publications/bgwz20sicomp-preprint.pdf}{Author version}.

\bibitem{bbn} D.~Banakh, A.~Barsukov and T.-V.~Nakajima, \emph{Towards Infinite PCSP: A Dichotomy for Monochromatic Cliques}, LICS 2026, LIPIcs 380, 13:1--13:28. \url{https://doi.org/10.4230/LIPIcs.LICS.2026.13}. Numbered references use the full version of 18 October 2026, \url{https://arxiv.org/abs/2605.09815v2}.

\bibitem{kv} A.~Krokhin and D.~Vagnozzi, \emph{Approximating 1-in-3 SAT by Linearly Ordered Hypergraph 3-Colouring Is NP-Hard}, ICALP 2026, LIPIcs 374, 184:1--184:18. \url{https://doi.org/10.4230/LIPIcs.ICALP.2026.184}.

\bibitem{gs} V.~Guruswami and S.~Sandeep, \emph{Rainbow Coloring Hardness via Low Sensitivity Polymorphisms}, SIAM Journal on Discrete Mathematics 34(1) (2020), 520--537. \url{https://doi.org/10.1137/19M127731X}. Numbered references use the APPROX/RANDOM 2019 version, LIPIcs 145, 15:1--15:17. \url{https://doi.org/10.4230/LIPIcs.APPROX-RANDOM.2019.15}.

\bibitem{bg} J.~Brakensiek and V.~Guruswami, \emph{New Hardness Results for Graph and Hypergraph Colorings}, CCC 2016, LIPIcs 50, 14:1--14:27. \url{https://doi.org/10.4230/LIPIcs.CCC.2016.14}.

\bibitem{bg-pcsp} J.~Brakensiek and V.~Guruswami, \emph{Promise Constraint Satisfaction: Algebraic Structure and a Symmetric Boolean Dichotomy}, SIAM Journal on Computing 50(6) (2021), 1663--1700. \url{https://doi.org/10.1137/19M128212X}.

\bibitem{zhou-circle} Y.~Zhou, \emph{Circle configurations and the hardness of promise graph and hypergraph coloring}, Hexagon 2611.00619v1, 19 November 2026. \url{https://hexagonmath.org/2611.00619v1}.

\bibitem{abp} P.~Austrin, A.~Bhangale and A.~Potukuchi, \emph{Improved Inapproximability of Rainbow Coloring}, SODA 2020, 1479--1495. \url{https://doi.org/10.1137/1.9781611975994.90}. Numbered references use \url{https://arxiv.org/abs/1810.02784}.

\bibitem{bgl} V.~V.~S.~P.~Bhattiprolu, V.~Guruswami and E.~Lee, \emph{Approximate Hypergraph Coloring under Low-discrepancy and Related Promises}, APPROX/RANDOM 2015, LIPIcs 40, 152--174. \url{https://doi.org/10.4230/LIPIcs.APPROX-RANDOM.2015.152}.

\bibitem{ko} A.~Krokhin and J.~Opr\v{s}al.
\emph{An Invitation to the Promise Constraint Satisfaction Problem}.
ACM SIGLOG News 9(3) (2022), pp.~30--59.
\href{https://doi.org/10.1145/3559736.3559740}{Published survey}.
\href{https://arxiv.org/abs/2208.13538v1}{Author version}.

\bibitem{bgquest} J.~Brakensiek and V.~Guruswami, \emph{The Quest for Strong Inapproximability Results with Perfect Completeness}, APPROX/RANDOM 2017, LIPIcs 81, 4:1--4:20. \url{https://doi.org/10.4230/LIPIcs.APPROX-RANDOM.2017.4}.

\bibitem{ahm} P.~Austrin, J.~H\aa stad and B.~Martinsson, \emph{On the Usefulness of Promises}, SODA 2026, 6332--6378. \url{https://doi.org/10.1137/1.9781611978971.228}. Section references use \url{https://arxiv.org/abs/2511.21450v1}.

\bibitem{fnotw} M.~Filakovsk\'y, T.-V.~Nakajima, J.~Opr\v{s}al, G.~Tasinato and U.~Wagner, \emph{Hardness of Linearly Ordered 4-Colouring of 3-Colourable 3-Uniform Hypergraphs}, ACM Transactions on Computation Theory 18(2) (2026), Article 10. \url{https://doi.org/10.1145/3779121}. Page and footnote references use STACS 2024, LIPIcs 289, Article 34. \url{https://doi.org/10.4230/LIPIcs.STACS.2024.34}.

\bibitem{nvwz} T.-V.~Nakajima, Z.~Verwimp, M.~Wrochna and S.~\v{Z}ivn\'y, \emph{Complexity of Approximate Conflict-Free, Linearly-Ordered, and Nonmonochromatic Hypergraph Colourings}, ACM Transactions on Computation Theory (2026). \url{https://doi.org/10.1145/3815179}. Theorem numbers refer to \url{https://arxiv.org/abs/2501.12062v3}.

\bibitem{gl} V.~Guruswami and E.~Lee, \emph{Strong Inapproximability Results on Balanced Rainbow-Colorable Hypergraphs}, Combinatorica 38(3) (2018), 547--599. \url{https://doi.org/10.1007/s00493-016-3383-0}. Numbered references use \url{https://eccc.weizmann.ac.il/report/2014/043/download/}.

\bibitem{agh} P.~Austrin, V.~Guruswami and J.~H\aa stad, \emph{$(2+\varepsilon)$-SAT Is NP-hard}, SIAM Journal on Computing 46(5) (2017), 1554--1573. \url{https://doi.org/10.1137/15M1006507}.

\bibitem{drs} I.~Dinur, O.~Regev and C.~Smyth, \emph{The Hardness of 3-Uniform Hypergraph Coloring}, Combinatorica 25(5) (2005), 519--535. \url{https://doi.org/10.1007/s00493-005-0032-4}.

\bibitem{Austin16} T.~Austin.
\href{https://doi.org/10.1007/s11856-015-1265-6}{\emph{On the failure of concentration for the $\ell_\infty$-ball}}.
Israel Journal of Mathematics \textbf{211} (2016), 221--238.
\href{https://arxiv.org/abs/1309.3315v4}{Author version}, Theorem~1.1.

\bibitem{Rus82} L.~Russo, \href{https://doi.org/10.1007/BF00537230}{\emph{An approximate zero-one law}},
Z. Wahrscheinlichkeitstheorie verw. Gebiete \textbf{61} (1982), 129--139.

\bibitem{HSSZ09} B.~Hanke, R.~Sanyal, C.~Schultz, and G.~M.~Ziegler.
\href{https://doi.org/10.1016/j.jcta.2008.06.009}{\emph{Combinatorial Stokes formulas via minimal resolutions}}.
Journal of Combinatorial Theory, Series A \textbf{116} (2009), 404--420.
Corollary~5.10 and Theorem~5.14.

\bibitem{tucker} T.~Prescott and F.~E.~Su.
\href{https://doi.org/10.1016/j.jcta.2004.12.005}{\emph{A constructive proof of Ky Fan's generalization of Tucker's lemma}}.
Journal of Combinatorial Theory, Series A \textbf{111} (2005), 257--265.
Theorem~2.

\bibitem{Dold} A.~Dold.
\href{https://doi.org/10.1090/conm/019/711043}{\emph{Simple proofs of some Borsuk--Ulam results}}.
In \emph{Proceedings of the Northwestern Homotopy Theory Conference},
Contemporary Mathematics \textbf{19} (1983), 65--69.

\end{thebibliography}
\end{document}